\documentclass[11pt,letterpaper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Parallel Device-Independent Cryptography in General Operator Algebras, Part II},
  pdfsubject={Full-Range CHSH Expansion and Gaussian Dispersion},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfkeywords={randomness expansion, device-independent key distribution, CHSH, von Neumann algebras}
}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\E}{\mathcal E}
\newcommand{\M}{\mathcal M}
\newcommand{\N}{\mathcal N}
\newcommand{\F}{\mathbb F}
\newcommand{\Ex}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dif}{\mathop{}\!\mathrm{d}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\rank}[1]{\lvert #1\rangle\langle #1\rvert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\bits}{\log_2}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\secname}[1]{Section~\ref{#1}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\prop}[1]{Proposition~\ref{#1}}
\newcommand{\Kc}{{K_{\rm code}}}
\newcommand{\Kg}{{K_{\rm grid}}}
\newcommand{\Kl}{{K_{\log}}}
\newcommand{\Do}{{D_{\rm omit}}}
\newcommand{\Ht}{{H_{\rm test}}}
\newcommand{\msq}{{m_{\square}}}
\newcommand{\mgr}{{m_{\rm grp}}}
\newcommand{\Ut}{{U_{\rm tilt}}}
\newcommand{\Uv}{{U_{\rm var}}}
\newcommand{\phit}{{p_{00,\ne}}}
\newcommand{\Em}{{E_{\rm mat}}}
\newcommand{\Es}{{E_{\rm short}}}
\newcommand{\Et}{{E_{\rm test}}}

\title{Parallel Device-Independent Cryptography\\
in General Operator Algebras, Part II\\[.5em]
\large Full-Range CHSH Expansion and Gaussian Dispersion}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove that every fixed CHSH violation permits positive linear net randomness expansion
in a single parallel experiment, even when all questions become public. Each device
receives its entire question word before returning any answers. The security bound holds
for commuting word measurements and normal side information, including type~III algebras.
Independent honest plays attain the rate when their mean loss lies strictly below the test
threshold. We use balanced question codes, an ordered overlap estimate and analytic
continuation to bound the entropy that remains after disclosure.

For the symmetric uniform six-line square with agreed erasures we determine the sharp
gross length at fixed positive limiting error. We require attainment with probability
tending to one on the ideal product experiment with exactly $a_0=\floor{\lambda n}$ fixed
active cells, $0<\lambda\le1$. There the mean count is $5a_0/6$ and the variance on the
$\sqrt n$ scale tends to $17\lambda/36$. A quadratic resolvent bound limits the test loss
to $O(\ln^5 n)$. The security proof allows device-selected masks with at least $a_0$
active cells and charges predictable outputs on low-count passes by their full
probability. The key converse allows all answers and interactive public discussion. The
expansion converse uses only shared readings as private input, and the controller uses a
sublinear public tape.

We obtain positive key rates at $2.8\%$ relative CHSH flips and at positive logical noise
on fixed grids. We also exhibit violating sources for which the complete classical answers
have zero key capacity after question disclosure. These include a biased square with
full-line answers and loss $11/192<1/16$.
\end{abstract}

\noindent\textit{Keywords.} Parallel Bell tests, randomness expansion, device-independent
quantum key distribution, commuting operators, second-order asymptotics.

\clearpage
\tableofcontents
\clearpage

\section{What a violation certifies}\label{sec:intro}

Each port sees its whole question word before answering. Every local input can affect
every output, including the erasure mask. A trusted controller seeking randomness
expansion pays to sample the questions and may lose privacy by disclosing them. For
device-independent quantum key distribution (DIQKD), two laboratories instead receive
separate answers and communicate over an authenticated public channel. Both experiments
publish the questions after the single isolated collection. We use the model of
Part~I~\cite{zen:25858541}. The table below identifies the shared arguments. We prove all
security estimates used here.

\subsection{Main results}

\paragraph{Expansion.}
Fix a finite loss game with positive dyadic Alice law and independent fair binary Bob law.
For each threshold $0\le p<v$ below the classical minimum $v$, \thm{thm:expansion}
preserves these one-cell laws and tests only the empirical loss. On passage, with
vanishing security error,
\[
 \lim_{n\to\infty}\frac{\text{accepted output bits}-\text{full tape length}}{n}
      =\frac{3}{16D}>0 .
\]
For CHSH~\cite{CHSH} choose $(4-S)/8<p<1/4$ at any fixed attainable $S>2$. The tape length
is linear. The game and gap determine $D$, so the gain need not be uniform as
$S\downarrow2$. Corollary~\ref{cor:weight} handles other reference laws by reweighting.

\paragraph{Dispersion.}
With uniform six-line labels each active cell contributes zero, one or two shared bits.
The devices may agree on any active set of size at least $a_0=\floor{\lambda n}$,
$0<\lambda\le1$. At limiting error $\eps\in(0,1)$ the sharp gross length of
\thm{thm:gauss} is
\begin{equation}\label{eq:headline}
 \frac{5a_0}{6}
    +\sqrt{\frac{17\lambda n}{36}}\,\Phi^{-1}(\eps)+o(\sqrt n).
\end{equation}
Here $\Phi$ is the standard normal distribution function. Attainment must tend to one on
the ideal product with exactly $a_0$ fixed active cells, whose count variance is
$17a_0/36$. For arbitrary devices we bound the joint probability of mask agreement,
eligibility and a low count. This pays for known outputs on low-count passes.

The key converse allows all answers and public interaction. The achieving protocol uses
public matrices. Expansion uses only shared readings as private input. Subtract $s_n=o(n)$
from \eqref{eq:headline} for this controller's net length. Since $s_n/\sqrt n\to\infty$,
net optimality over samplers remains open.

\paragraph{Key.}
At biased-square loss $11/192<1/16$ a source can have zero key capacity even from complete
lines after disclosure. \thm{thm:product} gives the sharp joint error under conditional
independence. These examples, including CHSH and the uniform square, leave open other
behaviors at the same score, hidden questions and residual quantum systems. Positive CHSH
key follows from $f(S)>2h_2(Q)$ with $Q$ the $00$ error, including a realization at
$2.8\%$ relative flips (Corollary~\ref{cor:28}). Side $64$ tolerates every pattern of up
to $\floor{2^{-192}n}$ wrong intersections (\thm{thm:64}), a positive but impractically
small radius.

\subsection{Overview of the proofs}

The code spends $k$ bits on Alice's question. Charging another $k$ bits for its disclosure
would exhaust the gain in Bob's answer. Start with outside tests independent of Alice's
index. At nearly complementary Bob words, a common passing Alice answer restricts this
index to a short list. Averaging the Alice contraction between two fixed vectors gains the
entire list fraction. A Walsh series transfers the estimate from an interval to
independence. Bob's unconditional marginal then provides a spectral cutoff common to every
index. Replacing a cyclic vector removes the compression, so a short public seed suffices
for extraction. Only the three-column extension needs a polynomial estimate for the loss.

In a grid a single flip must preserve every other reading. Its squared cost is linear in
the failure mass. Controlling the second moment of each normalized increment by the
negative of its mean and a remainder keeps this cost quadratic through the iteration. The
entropy loss then lies below the count fluctuations. A four-copy limit controls the joint
lower tail for device-selected masks.

For CHSH the privacy curve has nonzero slope. We tilt the test by the score and count
compatible raw words to restore unused questions. For aligned CHSH, a public sample of
size $t$ can instead give fluctuations of order $n/\sqrt t$ (Appendix~\ref{sec:sample}).

\subsection{Relation to earlier work}

Our protocols use two Bell tests, CHSH and the Mermin--Peres
square~\cite{CHSH,Mermin,Peres}. The CHSH entropy curve appears in the collective-attack
analysis of Pironio et al.~\cite{Pironio}. Sequential security proofs and entropy
accumulation~\cite{VV,DFR} apply to protocols with fresh inputs. Miller and Shi~\cite{MS}
develop robust spot checking, and Arnon-Friedman, Renner and Vidick~\cite[Section~6]{AFR}
account for sampling costs in expansion. Here even the first answer may depend on the last
local input. The code preserves one-cell laws while correlating positions within each
port.

Jain, Miller and Shi~\cite[Fig.~1]{JMS} announce a subset of square questions for
tensor-product devices. Vidick~\cite{Vidick} adds a third player guessing a shared bit.
Kundu and Tan~\cite[Lemma~38(ii)]{KT} use local unitaries in anchored repetition. Jain and
Kundu~\cite{JK} bound leakage via a direct product theorem. Our reconstruction uses full
local commutants and controls squared errors with both words public.

Goel~\cite[Theorem~1.1]{Goel} bounds the probability of exceeding the commuting win value
$v_{\rm co}<1$ by $\delta>0$ in independent repetitions by $\exp(-c_G\delta^3 n)$ for a
fixed game $G$. Our coded test uses the classical loss threshold and needs privacy even on
certain passage.

Marwah and Dupuis~\cite[Protocol~1 and Sections~7--8]{MD} use anchoring, a third Bob
setting, random subset selection and partial disclosure. Our two-setting protocol
publishes even unused questions, charging a compatibility list. Sandfuchs and
Renner~\cite[Section~2, Theorem~2.1]{SR} sample one round per block in a sequence of
channels. Here the random candidate is selected after unrestricted word measurements.
Ko\ss mann et al.~\cite[Theorems~5.4 and~7.3, Section~8]{Koss} study commuting dilations,
entropy bounds and asymptotic key rates including independent copies. Our reconstruction
controls filtered histories of a single word. These preprints and the recent extraction
results below serve only for comparison.

For the square, Coudron and Natarajan~\cite{CN} prove parallel rigidity, Zhen et
al.~\cite{Zhen} treat collective attacks and Cervero-Mart\'in and Tomamichel~\cite{CM} use
monogamy games. Our synchronous predicate~\cite{KPS} is applied with reused labels and
public masks.

Intrinsic conditional information~\cite{MW} underlies processing after disclosure in
Farkas et al.~\cite{Farkas} and the two-way bounds of {\L}ukanowski et
al.~\cite[Section~2.4]{Lukanowski}. In particular, our uniform-CHSH realization in
\thm{thm:squarezero} falls within the two-setting zero-key visibility range of
{\L}ukanowski et al.~\cite[Appendix~D.2, Table~1]{Lukanowski}. Specifying four correlators can certify perfect key at arbitrarily
small CHSH violations~\cite[Proposition~4]{WBC}.

For interactive discussion we adapt conditional-independence testing~\cite{TW,HTW}.
Hayashi, Tyagi and Watanabe~\cite[Theorems~3 and~9]{HTW} give second-order asymptotics for
classical i.i.d.\ Markov sources. Here cells share labels and the public record may
determine the target.

Khatri et al.~\cite{Khatri} study collective attacks. Shen, Gao and Cheng~\cite{SGC} and
Regula and Tomamichel~\cite[Corollary~24]{RT} analyze trace-distance extraction. For
interactive discussion we reuse the spectral test of our sequential
work~\cite[Q14--Q16]{zen:25858854}. Appendix~\ref{sec:sample} adds the arbitrary-word
population tilt, a public sampling experiment, a local alternative and the comparison at
prescribed attainment. Calibration for a known product is separate.

Part~I, version 2.1.0~\cite{zen:25858541}, already gives parallel key and expansion protocols
with public questions. The following comparisons specify the overlap. Traces here concern
only auxiliary spaces or explicit finite-dimensional realizations.

\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{.41\linewidth}p{.55\linewidth}@{}}
\hline
\textbf{Part I} & \textbf{Use and extension in Part II}\\
\hline
Bessel hashing, the modular bit estimate and the $C=4$ design &
\lem{lem:bit} restates the estimate. \lem{lem:hash} charges excess
linearly and allows messages. \prop{prop:short} varies $C$.\\[.4em]
Product information budget, local moves and weighted reconstruction &
\lem{lem:budget} restates the budget. \lem{lem:move} strengthens norm
control to the squared cost $4R\ln(\Do/R)/M$ in \prop{prop:reconstruct}.\\[.4em]
A single intersection flip and smoothing &
\lem{lem:flip} retains all other readings with a prescribed mask.
\lem{lem:res} propagates the squared error.\\[.4em]
Grid expansion charging $4Nk$ question bits and counting
faulty grids &
\thm{thm:gauss} treats agreed erasures with the tape
in \eqref{eq:tape}. At side 64, \thm{thm:64} counts individual
wrong intersections with $4Nk$ question bits.\\[.4em]
Positive parallel two-setting CHSH key rates with public
questions &
\thm{thm:chshkey} uses one candidate per group and the
condition $f(S)>2h_2(Q)$. Corollary~\ref{cor:28} covers
$2.8\%$ relative flips.\\
\hline
\end{tabular}
\end{center}

\section{The experiment and its error criterion}\label{sec:model}

\subsection{One parallel collection}

The two ports and the outside system are described by $\A,\B,\E$, mutually commuting von
Neumann algebras on a Hilbert space with common identity. The preparation is a normal
state $\varphi$ on the algebra they generate. A finite classical control, independent of
the preparation, specifies the questions $x,y$. Each port sees its entire local word
before performing one finite positive operator-valued measurement (POVM). For outcomes
$u,z$ the outside block is the normal functional on $\E$ given by
\[
 T\longmapsto \pi(x,y)\varphi(A^x_u B^y_z T).
\]
Here $\pi$ is the question law. A fixed local map replaces invalid symbols by legal
defaults. Whenever erasure flags are allowed, they form part of the answers and are tested
explicitly. Undetected trials remain in the data. The ports exchange no messages and
receive no feedback. The devices remain isolated after collection. We use product
preparations across cells only in specified honest benchmarks or examples.

Question labels can be functions of longer random tapes. All generated question bits can
be disclosed after collection. Each public draw uses fresh independent randomness and a
law determined by the preceding public history. This history records the draws, messages,
stopping and acceptance flags and announced length. In expansion the controller reserves
and charges the entire tape at the outset. It uses the bits at the prescribed times and
discloses even those unused on abort or a low count. In DIQKD the laboratories have
independent private tapes and public randomness carries no rate charge. The public channel
is authenticated and supplies no initial shared secret. For almost surely finite
discussion, truncate by abort at a finite depth. At each fixed strategy the omitted
probability tends to zero. Pass to this limit in uniform bounds before taking the supremum
over strategies.

\paragraph{Transcript factorization.}\label{par:rect}
Fix the initial public data. For private inputs $x,y$ and a terminal transcript $j$ the
weight is
\begin{equation}\label{eq:rect}
 \Prob(j\mid x,y)=c_j a_{xj} b_{yj},\qquad
 \sum_{j\ {\rm retained}}c_j a_{xj}b_{yj}\le1 .
\end{equation}
Along a fixed path each message constrains only the sender's input and tape. Include
stopping, acceptance and length. Multiply the public draw probabilities at their
respective histories to get $c_j$. Integrating consistency separately over the independent
private tapes gives $a_{xj},b_{yj}$, each splittable by final key. Complete undefined
paths by abort. Disjoint leaves give the inequality even for hypothetical unequal inputs.
Thus product inputs retain product form up to a scalar at every record. Auxiliary words
and exposure orders require no further device calls.

\subsection{Distance with the passing mass retained}

At an accepted public record $j$, the announced length is $\ell(j)$ and the outside
functional $\rho_{j,u,v}$ corresponds to final keys $u,v$. With
$\rho_j=\sum_{u,v}\rho_{j,u,v}$, the error is
\begin{equation}\label{eq:error}
 e=\frac12\sum_{j,u,v}
   \norm{\rho_{j,u,v}
      -\ind_{\{u=v\}}2^{-\ell(j)}\rho_j}.
\end{equation}
For expansion the sum has a single key index and the indicator is replaced by one. The
ideal experiment reproduces the actual abort branch. We use the predual norm on normal
functionals (the canonical Haagerup $L^1$ norm). For a Hermitian functional, taking a
phased real part reduces tests to self-adjoint contractions. On equal-mass differences
$X\mapsto(I+X)/2$ identifies half the norm with the supremum over effects. Norms add over
classical direct sums. Normal channels contract distance by pulling tests back.

By linearity of the ideal replacement, an exceptional positive subarray contributes at
most its mass, even when selected using private data. We never divide by the passing
probability. Both the correctness error on passing and the marginal secrecy error are
bounded by \eqref{eq:error}. Copying Alice's key first shows that the joint error is at
most their sum. At fixed positive error a protocol may therefore produce completely
predictable outputs on some low-probability records. We identify these branches
explicitly.

For a length target, possibly a function of specified public observations,
\emph{attainment} means acceptance at that length or longer. A sharp limiting error $p$
means that some protocols satisfying the stipulated honest attainment condition have
$\limsup_n\sup_{\mathcal D}e_n(\mathcal D)\le p$, whereas every such sequence has
$\liminf_n\sup_{\mathcal D}e_n(\mathcal D)\ge p$. The supremum allows different devices at
each size. All limits are along the stated block lengths. Unless otherwise specified, we
round lengths down. We replace negative lengths by zero. At length zero we omit
extraction. Each asymptotic construction starts once its divisibility, design and
parameter conditions hold. We use $\ln$ for the natural logarithm and $\bits$ for
logarithms in bits. The binary entropy
\[
 h_2(q)=-q\bits q-(1-q)\bits(1-q)
\]
is defined by continuity at the endpoints. Inner products are linear in the second
variable.

\subsection{Representations and domination}

Take the normal cyclic (GNS) representation of the preparation and weak closures. For a
finite local POVM $(D_i)$, the column $V=(D_i^{1/2})_i$ satisfies $V^*V=I$, so
\[
 \begin{pmatrix}0&V^*\\ V&I-VV^*\end{pmatrix}
\]
is a self-adjoint unitary. Conjugate the coordinate projections by it, assigning the
initial summand to one outcome. Compression gives $D_i$. Pad all local alternatives to use
the same initial summand. Separate private registers and cross-port commutation give the
correct product compressions. We now have a unit vector $\xi$ and projective answer
partitions. Only readings of a single partition must be compatible.

\begin{lemma}[Dominated forms]\label{lem:forms}
Let $\omega$ be a vector functional with vector $\Omega$ on a represented von Neumann
algebra $\M$. For $0\le f\le\omega$ there is a positive contraction $C\in\M'$ with
$f(X)=\ip{\Omega}{XC\Omega}$. A family summing to at most $\omega$ admits such
contractions summing to at most $I$.
\end{lemma}
\begin{proof}
Domination and Cauchy--Schwarz bound $(X\Omega,Y\Omega)\mapsto f(X^*Y)$ by
$\norm{X\Omega}\norm{Y\Omega}$, so it defines a positive contraction on the cyclic
subspace. Moving left multipliers across the form proves commutation. Forms add, and
extension by zero on the reducing complement preserves the order and commutation.
\end{proof}

We will also use the normal Jordan decomposition. For a Hermitian normal functional $h$,
its positive mass $h_+(I)$ is the supremum of $h(F)$ over effects. The support projection
of $h_+$ attains it, and on the complementary corner $h$ is nonpositive. This does not
imply monotonicity under arbitrary compression. For example, in the vector state of
$(3/5,4/5)$ take $X$ to project onto its orthogonal complement and $Q$ onto the first
coordinate. Then $\sigma(X)=0$ but $\sigma(QXQ)=144/625$. This is the obstruction in
\secname{sec:corner}.

\section{Extraction on a normal side algebra}\label{sec:extract}

Berta, Furrer and Scholz~\cite[Proposition~21]{BFS} treat privacy amplification on von
Neumann algebras. We give two bounds for subnormalized arrays. Public matrices keep the
excess cost linear. A short seed preserves net expansion.

\subsection{Tests, messages and exact collisions}

We work in a finite direct sum of outside algebras. The $a_x$ are positive normal
functionals of total mass at most one, and $\sigma$ is a positive normal reference with
$\sigma(I)\le1$. The direct sum may include questions and prior public data. Throughout,
an $s$-bit message has at most $2^s$ distinguishable values at fixed prior data, including
any visible length. Fixed-width encoding suffices. Allowing all lengths from zero through
$s$ without a code gives $2^{s+1}-1$ values.

The test bound $(\Ht,\delta)$, with $\Ht$ in nats, requires for all effects $F_x$
\begin{equation}\label{eq:test}
 \sum_x\sigma(F_x)\le e^{\Ht}
 \quad\Longrightarrow\quad
 \sum_x a_x(F_x)\le\delta .
\end{equation}
We cap each probability bound $\delta$ at one, so $0\le\delta\le1$. The same implication
holds for any further positive restriction of the $a_x$. For $D=e^{-\Ht}\sigma$ we obtain
the excess bound
\begin{equation}\label{eq:excess}
 \sum_x(a_x-D)_+(I)\le\delta .
\end{equation}
Indeed, choose the positive support projections of $a_x-D$. Positive total excess implies
$e^{-\Ht}\sum_x\sigma(F_x)<\sum_xa_x(F_x)\le1$, so \eqref{eq:test} applies. Zero excess
needs no estimate.

\begin{lemma}[Hashing with a public message]\label{lem:hash}
Suppose the positive normal pieces satisfy $\sum_j a_{x,j}\le a_x$ with at most $J$
possible messages $j$ at fixed prior public data. A fresh public function $h$ to $K$ bins
satisfying $\Prob\{h(x)=h(x')\}=1/K$ for $x\ne x'$ gives error at most
\begin{equation}\label{eq:hash}
 \delta+\sqrt{KJ e^{-\Ht}}
\end{equation}
for the retained array, with $j,h$ public and the actual outside marginal kept. The
message may include information from either laboratory. More generally, for vectors
$g_x+b_x$ representing the retained array including messages, suppose the summed squared
norms of these vectors and of the $b_x$ are at most one and $\delta$, respectively. If
each $g_x$ induces a functional dominated by $\lambda\omega$ for a common positive normal
$\omega$ of mass at most one, the error is at most $\delta+\sqrt{K\lambda}$.
\end{lemma}
\begin{proof}
Starting from the Jordan decomposition $a_x-D=d_x^+-d_x^-$, we take $\xi_x$ to be the
cyclic vector representing $\Gamma_x=D+d_x^+=a_x+d_x^-$. Both $D$ and the $a_{x,j}$ are
represented by commutant contractions $Q_x,C_{x,j}$ as in \lem{lem:forms}, with $\sum_j
C_{x,j}\le I$. We use the vectors
\[
 \chi_x=Q_x^{1/2}\xi_x,\qquad
 g_{x,j}=C_{x,j}^{1/2}\chi_x,\qquad
 b_{x,j}=C_{x,j}^{1/2}(\xi_x-\chi_x).
\]
The direct sums over the message index give vectors $g_x,b_x$. The actual array is
represented by $g_x+b_x$. The scalar inequality $(1-\sqrt u)^2\le1-u$ on $[0,1]$ and
\eqref{eq:excess} imply
\[
 \sum_x\norm{b_x}^2\le\delta,\qquad
 \sum_x\norm{g_x+b_x}^2\le1 .
\]
Each good vector functional is dominated by $Je^{-\Ht}$ times $\sigma$ tensored with the
uniform message law. Indeed, we can apply $C_{x,j}\le I$ to $X^{1/2}\chi_x$ for $X\ge0$
without assuming that $C_{x,j}$ commutes with $Q_x$.

For self-adjoint contractive tests $B_{h,i}$ on the enlarged side algebra, we define the
centered operators
\[
 T_x=\Ex_h\sum_{i=1}^K
  \big(\ind_{\{h(x)=i\}}-1/K\big) B_{h,i}.
\]
In the scalar space with the law of $h$ and counting measure on $i$, the centered columns
have Gram matrix $(1-1/K)I$. Bessel's inequality applied to the vector-valued function
$B_{h,i}v$ gives $\sum_x T_x^*T_x\le K I$ (zero for $K=1$). Thus in the vector version
$\sum_x\norm{T_xg_x}^2\le K\lambda$ by evaluating the operator inequality against
$\omega$. The term quadratic in $b$ costs at most its mass $\delta$. Pairing $T_xg_x$ with
$g_x+b_x$ and with $b_x$ costs at most $(1+\sqrt\delta)\sqrt{K\lambda}/2$ in half norm.
Taking $\lambda=Je^{-\Ht}$ gives \eqref{eq:hash}.
\end{proof}

A fresh uniform binary matrix on an injective encoding has the exact collision law since
each row pairs fairly with any nonzero difference. Copying a common hash preserves
distance.

For $J=1$ the good array gives $f_x\le e^{-\Ht}\sigma$, of mass
$P\le(1+\sqrt\delta)^2\le4$, within half sum norm $3\sqrt\delta/2$ of the retained array.
Indeed, the distance of vector functionals on common blocks is bounded by
\begin{equation}\label{eq:vector}
 \tfrac12(\norm v+\norm w)\norm{v-w},
\end{equation}
by expansion and Cauchy--Schwarz. Apply this with $v=g+b$, $w=g$. Changing the real and
ideal arrays together costs at most $3\sqrt\delta$.

\subsection{One bit with approximate collisions}

\begin{lemma}[Modular estimate]\label{lem:bit}
Let $f_x,\sigma$ be positive normal functionals with $\sigma(I)\le1$,
$f_x\le\Lambda\sigma$ and $\sum_x f_x(I)=P$. Take $\Lambda\ge0$ and collision slack
$\alpha\ge0$. If a fresh public bit hash has distinct-input collision probabilities at
most $1/2+\alpha$, its half sum norm error is at most
\begin{equation}\label{eq:bit}
 \frac12\sqrt{2P(\Lambda+\alpha P)} .
\end{equation}
\end{lemma}
\begin{proof}
The zero case is immediate. Otherwise we restrict to the support of $f=\sum_x f_x$. By
Cauchy--Schwarz each $f_x$ factors through this compression, which preserves the norms of
all linear combinations of these functionals. In the cyclic representation of the faithful
restriction of $f$, the cyclic vector $\Omega$ is separating and satisfies
$\norm\Omega^2=P$. We have $f_x(X)=\ip{\Omega}{XH_x\Omega}$ for a commutant POVM by
\lem{lem:forms}.

The Tomita commutation theorem~\cite{Takesaki} applies in this representation. For the
modular conjugation $\mathcal J$ and modular operator $\Delta$ we have $\mathcal
J\Omega=\Omega$, $\mathcal J\M'\mathcal J=\M$ and $\Delta^{1/2}Y\Omega=\mathcal JY\Omega$
for self-adjoint $Y\in\M$. We write $B_x=\mathcal JH_x\mathcal J$ and, for real $c_x$,
$B_c=\sum_x c_x B_x$. For any self-adjoint contraction $X$,
\[
 \sum_x c_x f_x(X)
   =\ip{\Delta^{1/4}X\Omega}{\Delta^{1/4}B_c\Omega}.
\]
The half-power identity justifies the domains and the equality. The first squared norm is
at most $P$ by Cauchy--Schwarz and antiunitarity. The second is $\sum_{x,y}c_x c_y
f_x(B_y)$. All entries $f_x(B_y)$ are nonnegative, their sum is $P$ and their diagonal sum
is at most $\Lambda$, since $\sum_x B_x=I$ in the corner.

For bin $i$ the centered coefficients are $c_x=\ind_{\{h(x)=i\}}-1/2$. Summing $c_xc_y$
over bins and averaging over $h$ gives the collision probability minus $1/2$. This is
bounded above by $\alpha$ off the diagonal and by one on it. Cauchy--Schwarz over the two
bins and the public hash gives \eqref{eq:bit}.
\end{proof}

\subsection{A short public random tape}

We use the Trevisan hybrid~\cite{Trevisan,DPVR}, a weak design~\cite{RRV} and polynomial
hashing~\cite[Section~IV, Theorem~10]{TSSR} with one coefficient per input bit.

We encode the raw alphabet injectively in $n_0$ bits, padding as needed. For integers
$r_h\ge1$ and $d=2r_h$, the $d$ fair seed bits select independent uniform $u,v$ in
$\F_{2^{r_h}}$. For a fixed nonzero binary linear form $L$, the output bit is
\[
 L\left(v\sum_{j=1}^{n_0}x_j u^{j-1}\right).
\]
The roots of $X^{2^{r_h}}-X$ in a splitting field form the required field. They are
distinct by the derivative test and closed under the field operations. We work in a fixed
basis. A nonzero difference polynomial has at most $n_0-1$ roots. Away from the roots the
output difference is fair over $v$, so we may take $\alpha=n_0 2^{-r_h}$.

For each integer $C\ge2$ we use a $d$ by $Cd$ array of bits. There exist sets
$S_1,\dots,S_\ell$ meeting each row once and satisfying
\begin{equation}\label{eq:design}
 \sum_{i<j}2^{|S_i\cap S_j|}
 \le (j-1)(1+1/(Cd))^d
 \le (j-1)\min\{e^{1/C},C/(C-1)\}.
\end{equation}
With the preceding sets fixed, row independence gives the indicated expectation for a
random next set. Minimizing the conditional expectation row by row, with deterministic tie
breaking, gives the first inequality. The exponential series gives the remaining bounds.
The seed consists of $Cd^2$ independent public bits. The positions in $S_j$ specify the
bit hash for output $j$.

\begin{proposition}[Extraction with a short tape]\label{prop:short}
Suppose the passing array is within half sum norm $\eta$ of a positive normal array of
total mass at most four, dominated per input by $\Lambda\sigma$ for $\Lambda\ge0$ and a
positive normal reference $\sigma$ with $\sigma(I)\le1$. For $\ell\ge1$ let
$w=\floor{(\ell-1)\min\{e^{1/C},C/(C-1)\}}$. The above procedure has error at most
\begin{equation}\label{eq:short}
 2\eta+\ell\sqrt{2\big(2^w\Lambda+4n_0 2^{-r_h}\big)} .
\end{equation}
In particular \eqref{eq:test} permits $\Lambda=e^{-\Ht}$ and $2\eta=3\sqrt\delta$.
\end{proposition}
\begin{proof}
Switch to the comparison array once. Replace bits $j=\ell,\ldots,1$ by independent fair
bits. Fix the complement of $S_j$ and append, for each $i<j$, its bit table over $S_i\cap
S_j$. These tables depend only on the input and fixed bits and occupy at most $w$ bits by
\eqref{eq:design}. A uniform table reference costs $2^w$ in domination. The current $d$
bits remain independent. Use \lem{lem:bit} with $P\le4$, then recover the earlier outputs
from these bits and the tables and discard the tables. These channels contract distance.
Later bits are already ideal. Sum the costs, keeping the full tape, and return to the
original array on the ideal side. The two switches cost $2\eta$.
\end{proof}

For the short tape a message must be deterministic given the raw input and public data,
after fixing independent message randomness. Adjoin it to both arrays and use a uniform
reference on its alphabet. This multiplies $\Lambda$ by at most $2^s$. Average over the
fixed randomness afterwards.

\subsection{Hybrid and error budgets}\label{sec:hybrid}
For $\ell>0$ take $K=2^\ell$ bins and $J\le2^s$ message values. With $w$ from
\prop{prop:short}, write
\begin{equation}\label{eq:budgets}
\begin{aligned}
 \Em(\ell,s;\Ht,\delta)&=\delta+\exp\big(((\ell+s)\ln2-\Ht)/2\big),\\
 \Es(\ell,s;\eta,\Lambda)&=2\eta+\ell\sqrt{2(2^{w+s}\Lambda+4n_0 2^{-r_h})},\\
 \Et(\ell,s;\Ht,\delta)&=\Es(\ell,s;3\sqrt\delta/2,e^{-\Ht}).
\end{aligned}
\end{equation}
The table records the physical order and the information-theoretic comparisons.
\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{.24\linewidth}p{.47\linewidth}p{.24\linewidth}@{}}
\hline
\textbf{Step} & \textbf{Data and order} & \textbf{Charge}\\ \hline
Collection & Reserve the expansion tape. Collect once and publish
questions, including tape representatives as prescribed. &
Question variation $\Delta_Q$ costs $2\Delta_Q$.\\
Passing pieces & Keep abort unchanged. Separate false passes,
disagreement and allowed low counts. & Excluded passing mass $p_{\rm exc}$.\\
Full record & Use Bob's whole answer in \prop{prop:corner}, the mask
reference in \thm{thm:grid} or the list in \lem{lem:restore}. &
One bound per piece, before message costs.\\
Reconciliation & Fix the candidate before fresh verification.
Count sampled answers, syndrome and tag. & $s$ payload bits.
Correct comparison flags are fixed.\\
Matrix key & Draw a fresh matrix after selection. Keep the seed
and actual side marginal. Copy on agreement. & $\Em$, linear in $\delta$.\\
Short tape & Switch arrays once. Replace bits from $\ell$ down to one
as in \prop{prop:short}. Return on the ideal side. &
$\Es$ or $\Et$. Charge $C(2r_h)^2$ seed bits.\\
\hline
\end{tabular}
\end{center}
Sum $E_b$ over disjoint public pieces needing separate cutoffs and average over
independent tapes. By \eqref{eq:error},
\begin{equation}\label{eq:total}
 e\le\min\{1,\,2\Delta_Q+p_{\rm exc}+\textstyle\sum_b E_b\}.
\end{equation}
Appending representatives by a common conditional law is a channel. Question variation
enters once per experiment. Omit extraction at zero length. The complete bounds are in
\secname{sec:corner}, \eqref{eq:griderrors}, \eqref{eq:noiseerrors}, \eqref{eq:chsherrors}
and \eqref{eq:sampleerrors}. Honest abort is separate.

\section{Balanced questions for binary Bob inputs}\label{sec:code}

Alice's alphabet $\mathcal X$ has $m$ letters with probabilities $q_j>0$ sharing a
power-of-two denominator $L_0$. Bob receives an independent fair bit. The two answer
alphabets have sizes $a,b$. For a loss $L(j,y,u,z)$ in $[0,1]$, the minimum local loss is
\begin{equation}\label{eq:v}
 v=\min_{z_0,z_1}\sum_j q_j\min_u
       \frac{L(j,0,u,z_0)+L(j,1,u,z_1)}{2}.
\end{equation}
For fixed Bob answers Alice minimizes separately per letter. Randomization cannot improve
this minimum. The word laws are independent across ports. Given shared randomness and the
local letters at a cell, averaging over each port's other labels therefore yields a local
strategy there, even with dependence within words.

\begin{theorem}[Expansion at every fixed gap]\label{thm:expansion}
For $0\le p<v$ the protocol below has error tending to zero uniformly over commuting word
strategies. It accepts exactly when empirical loss is at most $p$. Each cell has the
specified question law. For independent honest plays of a fixed behavior with mean loss
strictly below $p$, attainment tends to one. The limiting net rate on passage is
$3/(16D)>0$ bits per cell.
\end{theorem}

The full tape is charged even on abort. Honest abort $o(1)$ and output $O(n)$ give the
same limiting expected gain, with no guarantee for devices forcing abort. The strict
honest premise is empty at $p=0$ or whenever loss below $p$ is impossible. For real loss
tables implementation needs an effective comparison or the strict-gap rounding in
Corollary~\ref{cor:weight}.

We retain the following parameter choice for rational $0<g\le1/64$ with $p\le v-4g$.
\begin{align*}
 V&=\max\{2,mb^2\},\qquad U=\max\{2,mab\},\\
 P_0&=\ceil{16/g},\qquad
 Q=\left\lceil\frac{2P_0(2+\ceil{\bits V})+8}{g^2}\right\rceil,\\
 h&=16\big[4+2Q\ceil{\bits U}+P_0(2+\ceil{\bits V})\big],\\
 D&=L_0\,2^{2h+12}(h+m+1).
\end{align*}
The binary argument needs only $m^2 2^{-h}\le g^2/2$ for the list, $h>1$ for decay and the
indicated $D$ for balance. We keep $P_0,Q,R,d$ to compare the smoothed test and to specify
the three-column variant. Only $t$ varies, through positive multiples of 16. Set
\begin{equation}\label{eq:codepars}
 \begin{gathered}
 k=ht,\quad \Kc=2^k,\quad \beta=2^{-h},\quad J=t/16,\\
 n=Dt,\qquad R=Qt,\qquad d=P_0t,\qquad \ell=k+t/4 .
 \end{gathered}
\end{equation}

The controller samples a uniform $k$-bit index $x$ and sends the corresponding length-$n$
codeword $c_x$ to Alice. Bob receives $J$ independent fair bits, each repeated throughout
its own consecutive block of $n/J$ cells. We denote the short word by
$y=(Y_1,\ldots,Y_J)$. In the cell losses we use $y_i=Y_{\ceil{iJ/n}}$ for $1\le i\le n$,
with the same convention for primed words.

After the empirical test extract $\ell$ bits on success from Bob's whole answer by
\prop{prop:short} with the parameters of \secname{sec:corner}. Disclose $x,y$, the decision and
the extractor tape. The code and design are fixed by finite search, without an efficiency
claim.

\subsection{Exact balancing and short lists}

\begin{lemma}[Balanced code]\label{lem:code}
For all sufficiently large $t$ there is a $\Kc$ by $n$ array with letter frequencies $q$
in every row and every column such that, writing $r_x(i,j)=\ind_{\{c_x(i)=j\}}-q_j$, we
have
\begin{equation}\label{eq:bal}
 \left|\frac1n\sum_i r_x(i,j)r_{x'}(i,j)\right|\le\beta
 \qquad(x\ne x',\ j\in\mathcal X).
\end{equation}
\end{lemma}
\begin{proof}
We partition the columns into groups of $L_0$. Within each group the rows are cyclic
shifts of a word with counts $L_0 q_j$. Each indexed shift occurs $\Kc/L_0$ times. We
permute this multiset uniformly, independently across groups. For large $t$ the required
divisibility holds. Both row and column frequencies are then exact. At any coordinate two
distinct rows sample without replacement, so the mean centered product has modulus at most
$1/(\Kc-1)\le\beta/2$. Each group average lies in $[-1,1]$. By a union bound the
probability that \eqref{eq:bal} fails is at most
\[
 2m\Kc^2\exp\big(-n\beta^2/(8L_0)\big)<1 .
\]
Here $n\beta^2/(8L_0)=512t(h+m+1)$. The probability estimate uses Hoeffding's
inequality~\cite{Hoeffding} for independent bounded variables. For a variable of range
length $b_i$, the second derivative of its log moment generating function is the tilted
variance, bounded by $b_i^2/4$. Integrating twice and optimizing gives the inequality. We
may use the lexicographically first array satisfying the constraints.
\end{proof}

Column balance gives the prescribed marginal. For fixed $x$, the conditional expectation
of the honest average loss given $x,y$ is an average of $J$ bounded independent functions
of the block bits. By row balance its expectation over $y$ is the single-cell mean $\mu$.
For $\mu<p$, splitting the gap equally between fluctuations of the conditional mean and of
the independent outcomes at fixed questions bounds honest failure by
\begin{equation}\label{eq:honestcode}
 e^{-J(p-\mu)^2/2}+e^{-n(p-\mu)^2/2}.
\end{equation}
A mean alone gives no such conclusion for correlated outcomes.

For coefficients $l_i(j)\in[0,1]$ we define the correlation
\begin{equation}\label{eq:corr}
 C_x=-\frac1n\sum_{i,j}r_x(i,j)l_i(j).
\end{equation}
It is the difference of a mean under $q$ and a mean under $c_x$, hence lies in $[-1,1]$.

\begin{lemma}[Short list]\label{lem:list}
At most $L_*=\ceil{2m^2/g^2}$ indices have $C_x\ge g$.
\end{lemma}
\begin{proof}
Under the real inner product $n^{-1}\sum_{i,j}$ on arrays, $l$ and each $r_x$ have squared
norm at most $m$. Distinct centered rows have inner products of modulus at most $m\beta$.
If there are $s$ indices on the list, pairing the sum of their centered rows with $l$ and
applying Cauchy--Schwarz gives
\[
 (sg)^2\le m\big(sm+s(s-1)m\beta\big).
\]
Our parameters satisfy $m^2\beta\le g^2/2$ since $h\ge\bits(2m^2/g^2)$. Rearranging gives
the claim, including the empty list.
\end{proof}

\section{Ordered pairs and the Walsh series}\label{sec:trees}

We first consider effects $F_z^y\in\E$ independent of $x$ such that
\begin{equation}\label{eq:small}
 \sum_z F_z^y\le M I,\qquad M=\Kc2^t .
\end{equation}
These effects need not form a joint measurement. We show that the average passing mass
tested by any such family tends to zero.

\subsection{The empirical cutoff}
For $e=e(x,y,u,z)=n^{-1}\sum_i L(c_x(i),y_i,u_i,z_i)$ put
\[
 \widehat G(e)=\ind_{\{e\le p\}},\qquad
 \widehat V_{xy}=\sum_{u,z}\widehat G(e)A^x_u B^y_z F_z^y\xi .
\]
The joint projections are orthogonal and commute with the side effects. Thus the operator
on $\xi$ is a positive contraction, and the tested passing mass equals
$\Ex_{x,y}\ip{\xi}{\widehat V_{xy}}$.

We call $y,y'$ far if at least $(1-g/2)J$ block bits differ. For fixed answers $z,w$ we
define
\[
 l_i(j)=\min_{u_0}
  \frac{L(j,y_i,u_0,z_i)+L(j,y'_i,u_0,w_i)}{2}.
\]
When the bits differ, the $q$-mean is at least $v$ by \eqref{eq:v}. For a far pair the
overall mean is therefore at least $v-g/2$ since all blocks have equal size. If one Alice
answer passes both tests, the row mean of $l$ is at most $p$. Thus $C_x(z,w)\ge
v-g/2-p\ge7g/2\ge g$.

We omit question superscripts on Bob's operators and the side effects, using primes for
the second alternative. We define
\[
 D_x(z,w)=\sum_u \widehat G(e(x,y,u,z))\widehat G(e(x,y',u,w))A^x_u .
\]
The average overlap $\Ex_x\ip{\widehat V_{xy}}{\widehat V_{xy'}}$ is
\begin{equation}\label{eq:pair}
 \Ex_x\sum_{z,w}
   \ip{F_z B_z\xi}{D_x(z,w) F'_w B'_w\xi}.
\end{equation}
In forming this product we use the common partition on Alice's side only. Bob's two
measurements retain their order.

\begin{lemma}[Ordered support bound]\label{lem:small}
In \eqref{eq:pair} replace $D_x$ by $a_x(z,w)D_x$ with $\abs{a_x(z,w)}\le A_0$, supported
for each $z,w$ on at most $s$ indices $x$. For any contractions $D_x(z,w)\in\A$ the
absolute value of the resulting sum is at most
\begin{equation}\label{eq:smallpair}
 A_0(s/\Kc)\sqrt M .
\end{equation}
In particular, uniformly over \eqref{eq:small} and far pairs,
\begin{equation}\label{eq:hardfar}
 \left|\Ex_x\ip{\widehat V_{xy}}{\widehat V_{xy'}}\right|
 \le\rho_{2,t}=L_*\sqrt M/\Kc=L_*2^{-(h-1)t/2}.
\end{equation}
\end{lemma}
\begin{proof}
Move $F_z$ to the right, then insert $B'_w$ on the left since it fixes the right vector.
The sum is $\sum_{z,w}\ip{p_{zw}}{\bar D_{zw}q_{zw}}$, where
\[
 p_{zw}=B'_wB_z\xi,\qquad q_{zw}=F_zF'_wB'_w\xi,\qquad
 \bar D_{zw}=\Kc^{-1}\sum_x a_x(z,w)D_x(z,w).
\]
Both vectors are independent of $x$, hence $\norm{\bar D_{zw}}\le A_0s/\Kc$ is available
before Cauchy--Schwarz. The partitions give $\sum_{z,w}\norm{p_{zw}}^2=1$. Keeping the
displayed order and using $\sum_z F_z^2\le MI$ between the two $F'_w$ factors gives
\[
 \sum_{z,w}\norm{q_{zw}}^2\le M\sum_w\norm{F'_w B'_w\xi}^2\le M .
\]
This proves \eqref{eq:smallpair}. Capping $s$ at $\Kc$ gives the earlier bound
$A_0\sqrt{Ms/\Kc}$ for every $s$ since $\min\{1,s/\Kc\}\le\sqrt{s/\Kc}$. For nonzero
$D_x$ in \eqref{eq:pair} one answer in Alice's partition passes both tests. Apply
\lem{lem:list} with $s\le L_*$ and $A_0=1$.
\end{proof}

\subsection{Continuation inside the disk}

A single complementary word cannot suffice. The polynomial $(1+s)/2$ vanishes at $-1$ but
equals $1/2$ at independence. We use an interval of negative correlations.

\begin{lemma}[Disk estimate]\label{lem:disk}
Let $I_0\subset(-1,1)$ be a closed interval of length $w>0$, and $a_0=\max_{s\in I_0}|s|$.
For a polynomial $f$ with sum of absolute coefficients at most one and $\sup_{I_0}|f|\le
r$,
\begin{equation}\label{eq:disk}
 |f(0)|\le a_0^b+2r(4e/w)^{b-1}\qquad(b=2,3,\ldots).
\end{equation}
Write $\mathcal B_{I_0}(r)$ for the infimum of these bounds and one. It tends to zero as
$r\downarrow0$.
\end{lemma}
\begin{proof}
Interpolate at $b$ equally spaced nodes $z_j\in I_0$. Each Lagrange numerator factor has
modulus at most two on the disk, so summing reciprocal denominators gives the following
bound on the interpolant $L$
\[
 r\left(\frac{2(b-1)}w\right)^{b-1}
       \sum_{j=0}^{b-1}\frac1{j!(b-1-j)!}
 \le r(4e/w)^{b-1},
\]
using $\ln((b-1)!)\ge\int_1^{b-1}\ln x\,\dif x$. Divide $f-L$ by
$\prod_j[(s-z_j)/(1-z_js)]$.
Zeros cancel, and the divisor has unit boundary modulus. The maximum modulus principle
bounds the quotient by $1+\sup|L|$. At zero the divisor has modulus at most $a_0^b$.
Adding $L(0)$ gives \eqref{eq:disk}. Take $b$ large before $r\downarrow0$, or a
sufficiently small multiple of $\ln(1/r)$ for exponential decay.
\end{proof}

In the direct sum over $x$ with normalized counting measure, we write $v_y=(\widehat
V_{xy})_x$. Starting with a uniform $y$, we retain each block bit $Y_j$ independently with
probability $(1+s)/2$ and flip it otherwise to form $y'$. Walsh orthogonality gives
\begin{equation}\label{eq:walsh}
 f(s)=\Ex\ip{v_y}{v_{y'}}
   =\sum_{A\subseteq\{1,\ldots,J\}}s^{|A|}
       \left\|\Ex_y(-1)^{\sum_{j\in A}Y_j}v_y\right\|^2 .
\end{equation}
Indeed, conditional averaging multiplies the character of $A$ by $s^{|A|}$. The
coefficients are nonnegative and sum to at most one by Parseval. On $I_0=[-1+g/4,-1+g/2]$
the expected retained fraction is at most $g/4$. Hoeffding bounds the miss probability by
$e^{-Jg^2/8}$. Thus by \eqref{eq:hardfar} and unit norms,
\[
 \sup_{I_0}|f|\le r_t=\rho_{2,t}+e^{-Jg^2/8}.
\]
At $s=0$ the words are independent, so $f(0)=\norm{\Ex_y v_y}^2$. Combining \lem{lem:disk}
with Cauchy--Schwarz against the constant vector $(\xi)_x$ gives, for every family
satisfying \eqref{eq:small},
\begin{equation}\label{eq:indep}
 \Ex_{x,y}\sum_{u,z\ \mathrm{passing}}\ip{\xi}{A_u^x B_z^y F_z^y\xi}
 \le \delta_{2,t}=\sqrt{\mathcal B_{I_0}(r_t)}\longrightarrow0 .
\end{equation}
Only block bits enter the Walsh characters. Neither the auxiliary words nor the coupling
in \eqref{eq:walsh} consume protocol randomness.

\section{Making both input words public}\label{sec:corner}

Let $\rho_z^{xy}$ be the passing outside piece at fixed $x,y$ with Bob answer $z$,
$\beta_z^y$ its unconditional counterpart and $\sigma$ the initial outside state. Summing
Alice's partition gives
\begin{equation}\label{eq:marg}
 0\le\rho_z^{xy}\le\beta_z^y,\qquad \sum_z\beta_z^y=\sigma .
\end{equation}
Keeping the whole answer lets us choose a cutoff common to every $x$.

\begin{proposition}[Removal of outcome-dependent corners]\label{prop:corner}
Suppose \eqref{eq:marg} holds and $\Ex_{x,y}\sum_z\rho_z^{xy}(F_z^y)\le\delta_t$ for all
effects independent of $x$ with $\sum_z F_z^y\le MI$, $M=\Kc2^t$. On adjoining the actual
public $x,y$ to the outside system, the passing array is within half sum norm
\begin{equation}\label{eq:corner}
 \eta_t=\sqrt{\delta_t+2\sqrt{M_0/M}}+6/\sqrt t,
       \qquad M_0=\Kc2^{t/2},
\end{equation}
of an array of total mass at most four dominated per $z$ by $\Lambda=2^{-k-3t/8}$ times
the public law tensored with $\sigma$.
\end{proposition}
\begin{proof}
For each $y$ we define
\[
 f_y(a)=\sum_z(\beta_z^y-a\sigma)_+(I)
\]
and let $P_z(a)$ support the positive part. The sum lies in $[0,1]$. Testing $f_y(a/2)$ on
the same projections gives
\[
 (a/2)\sum_z\sigma(P_z(a))\le f_y(a/2)-f_y(a).
\]
The right side telescopes over $a=2^i/M_0$, $1\le i\le t/8$. Hence some $a_y$ in this
range satisfies, with $P_z=P_z(a_y)$,
\begin{equation}\label{eq:tel}
 a_y\sum_z\sigma(P_z)\le16/t,\qquad
 a_y\le\Lambda,\qquad \sum_z\sigma(P_z)\le M_0 .
\end{equation}
The last assertion also follows from $a_y\sigma(P_z)\le\beta_z^y(P_z)$. The choice depends
on $y$ alone.

We set $S=\sum_zP_z$ and $C=(I+S/M)^{-1/2}$ at this $y$. The effects $F_z^y=CP_zC$ sum to
at most $MI$. Since $(1-(1+s)^{-1/2})^2\le s$ for $s\ge0$, we have $\sigma((I-C)^2)\le
M_0/M$. In the decomposition $P_z-CP_zC=(I-C)P_z+CP_z(I-C)$ we apply Cauchy--Schwarz under
$\rho_z^{xy}$ and sum over the outcomes. Each term contributes at most $\sqrt{M_0/M}$
because $\sum_z\rho_z^{xy}\le\sigma$. Applying the assumed uniform test bound to these
effects gives
\[
 \Ex_{x,y}\sum_z\rho_z^{xy}(P_z)\le\alpha_t
    :=\delta_t+2\sqrt{M_0/M}.
\]

Compression by $Q_z=I-P_z$ gives $T_z^{xy}(X)=\rho_z^{xy}(Q_z X Q_z)$. In vector
representations of the passing functionals, the mean squared distance incurred by this
projection is at most $\alpha_t$. Both arrays have norm at most one, so \eqref{eq:vector}
bounds their half sum norm distance by $\sqrt{\alpha_t}$. For $X\ge0$ the support property
on the complementary corner gives
\begin{equation}\label{eq:cornerdom}
 T_z^{xy}(X)\le a_y\sigma(Q_z X Q_z).
\end{equation}
As the example in \secname{sec:model} shows, we cannot simply discard $Q_z$.

In the cyclic representation of $\sigma$ with vector $\Omega$, we apply \lem{lem:forms} to
$T_z^{xy}/a_y$ and $Q_z\Omega$. This gives a commutant contraction $H_z^{xy}$. Writing
$H=H_z^{xy}$, we replace the vector
\[
 \sqrt{a_y}\,H^{1/2}Q_z\Omega
       \quad\text{by}\quad
 \sqrt{a_y}\,H^{1/2}\Omega .
\]
The first vector represents $T_z^{xy}$ by \eqref{eq:cornerdom}. The second induces a
functional dominated by $a_y\sigma$. The sum over $z$ of the squared changes is at most
$a_y\sum_z\sigma(P_z)\le16/t$ for every $x,y$. The new array thus has norm at most
$1+4/\sqrt t\le2$, so \eqref{eq:vector} bounds the distance by $6/\sqrt t$. Weighting the
blocks by the actual question probabilities gives the required joint reference without any
tracial assumption.
\end{proof}

\paragraph{Extraction for two or three alternatives.}\label{par:codedcost}
Use $\delta_t=\delta_{\nu,t}$ for $\nu=2,3$ respectively, starting with \eqref{eq:indep}
for $\nu=2$. Encode the full answer in $n_0=n\max\{1,\ceil{\bits b}\}$ bits and use
$r_h=\ceil{8\bits(n_0+1)}$ and $C=32(h+1)+1$ in \prop{prop:short}. The resulting table
length satisfies
\[
 w\le \ell C/(C-1)\le k+t/4+t/32.
\]
Thus \prop{prop:corner} and \eqref{eq:budgets} give
\[
 e\le\Es(\ell,0;\eta_t,2^{-k-3t/8})
 \le 2\eta_t+\ell\sqrt{2(2^{-3t/32}+4n_0 2^{-r_h})}.
\]
If $\delta_{\nu,t}\to0$, this vanishes since $\ell=O(n)$ and $n_0 2^{-r_h}\le
n_0/(n_0+1)^8$. The corner cost includes $6/\sqrt t$. The tape has $k+(\nu-1)J+C(2r_h)^2$
bits, of which the last term is $O(\ln^2 n)$. Subtracting from $\ell$ and dividing by $Dt$
gives $(1/4-(\nu-1)/16)/D$ in the limit. With \eqref{eq:honestcode} this completes
\thm{thm:expansion}.

For uniform CHSH the players lose if $u\oplus z\ne xy$. By parity, every deterministic
table fails at least one equation, and one failure suffices. Thus $v=1/4$. The Pauli
settings $Z,X$ against $(Z+X)/\sqrt2,(Z-X)/\sqrt2$ on a Bell pair attain $S=2\sqrt2$.
Mixing with independent noise realizes all intermediate violations. For any fixed
violating mean there is a threshold strictly above the corresponding loss and below $1/4$.
The same soundness estimate covers correlated error patterns that pass the empirical test.

\begin{corollary}[General reference question laws]\label{cor:weight}
Let $\mu$ be any fixed law on a finite Alice alphabet and two Bob questions. Let
$L\in[0,1]$ have classical minimum $v_\mu$ under this law. Every fixed behavior of mean
loss strictly below $v_\mu$ under $\mu$ gives positive linear net expansion with a
weighted empirical test.
\end{corollary}
\begin{proof}
For a positive dyadic law $q$ on Alice's alphabet we use the code of \secname{sec:code}
and a fair bit for Bob. The rescaled loss is given by
\[
 C_\mu=\max_{j,y}\frac{2\mu(j,y)}{q_j},\qquad
 L'(j,y,u,z)=\frac{2\mu(j,y)}{C_\mu q_j}L(j,y,u,z).
\]
This loss lies in $[0,1]$. For every behavior its single-cell expectation under the
sampling law equals the original expectation under $\mu$ divided by $C_\mu$. The identity
holds for every deterministic table, so the local minimum becomes $v_\mu/C_\mu$. A
threshold strictly between the two rescaled means therefore satisfies the hypotheses of
\thm{thm:expansion}. Zero reference weights give zero loss entries. The physical law stays
$q_j/2$. With a fixed strict gap, we may also round the finitely many loss entries to
rationals with an error of less than one quarter of that gap after rescaling.
\end{proof}

\section{Public discussion and zero key capacity}\label{sec:product}

A controller may use either answer. Separate laboratories need a private agreement, which
can fail even for violating sources.

\subsection{An exact product-source converse}

\begin{theorem}[Conditional independence after disclosure]\label{thm:product}
Suppose that after publication of the questions a channel on the outside system produces a
classical variable $E$ such that the complete private views are independent conditional on
$E$ and the initial public data. Write $P$ for the probability of passage with fixed key
alphabet size $K$, $e_{\mathrm{cor}}$ for the unconditional mass of unequal keys there,
and $d_A$ for the marginal secrecy distance of Alice's key on that branch. Then
\begin{equation}\label{eq:prod}
 d_A+e_{\mathrm{cor}}\ge P(1-1/K).
\end{equation}
For the joint error \eqref{eq:error}, putting $a=\floor{\sqrt K}$, the sharp bound is
\begin{equation}\label{eq:prodjoint}
 e\ge P\left[1-\frac aK-
                \left(1-\frac a{\sqrt K}\right)^2\right].
\end{equation}
The bounds hold for arbitrary interactive public discussion. For variable public lengths
the corresponding contributions can be summed over lengths.
\end{theorem}
\begin{proof}
Processing the outside system contracts both distances. Given its classical output $E$ and
the initial public data, \eqref{eq:rect} preserves the product form of the complete views,
including private coins. We integrate the next inequalities against the actual joint mass
of each record and outside value.

At a fixed passing transcript and outside value, the two key laws $p_i,q_i$ give agreement
probability $\sum_i p_iq_i$. This is at most $\max_i p_i$, which exceeds $1/K$ by at most
the marginal distance from uniform. Integration gives \eqref{eq:prod}, with equality for a
fixed common key.

For the joint error, the overlap with the uniform diagonal is
$\sum_i\min(p_iq_i,1/K)$. With $r_i=(p_i+q_i)/2$ and $s_i=\min(r_i,1/\sqrt K)$, this is at
most $\sum_i s_i^2$ and $\sum_i s_i\le1$. Moving mass from a smaller positive coordinate
to a larger one until the latter reaches its cap or the former vanishes increases the sum
of squares. At the maximum, $a$ coordinates reach the cap and one further coordinate
carries the remainder $1-a/\sqrt K$ if it is positive. Both laboratories can realize this
same law by independent local random choices, ignoring the source. Finite fair tapes can
approximate arbitrary real probabilities. This proves sharpness of \eqref{eq:prodjoint},
also for $K=1$ (zero error).
\end{proof}

For $K=2^\ell$ with even $\ell$, \eqref{eq:prodjoint} reads $e\ge P(1-2^{-\ell/2})$. In
particular a diverging length attained with probability tending to one forces error
tending to one. Even a single bit cannot have vanishing error at a passing probability
bounded away from zero. If an independent shared secret with at most $2^s$ values is
supplied, conditioning also on that secret gives one most likely Alice key for each
possible secret value. At a fixed transcript and outside value this is a list of at most
$2^s$ keys. Its total Alice probability bounds agreement by averaging the conditional
maxima. In \eqref{eq:prod} one may therefore replace $1/K$ by $2^s/K$ when $K>2^s$.

\subsection{Square signs, readings and the ideal line law}

We index rows and columns by $1,2,3$. Alice returns a row of three signs with product
$+1$. Bob returns a column. The prescribed products for the three columns are $+1,+1,-1$,
respectively. The players lose if the signs disagree at the intersection. The row and
column are independent with common law $\pi_*=(1/2,1/4,1/4)$. The products of all nine
signs computed by rows and by columns have opposite signs. Every deterministic pair of
tables therefore disagrees somewhere. If Alice returns only positive signs and Bob's sole
negative sign is at the bottom of column three, the only disagreement has weight $1/16$.
Thus the minimum local loss is $1/16$.

With $X,Z$ the swap and diagonal Pauli matrices and $Y=iXZ$, the observables for the ideal
strategy form the array
\begin{equation}\label{eq:pauli}
 \begin{pmatrix}
 X\otimes I&I\otimes X&X\otimes X\\
 I\otimes Z&Z\otimes I&Z\otimes Z\\
 X\otimes Z&Z\otimes X&Y\otimes Y
 \end{pmatrix}.
\end{equation}

For arbitrary line choices, encode $+1$ by zero. The table gives the shared reading in one
active cell, its bit count $r_i$, the number of supported answer pairs and the log
likelihood in bits relative to independent uniform answers for the ideal experiment.
\begin{equation}\label{eq:linelaw}
 \begin{array}{lcccc}
 \text{line pair}&\text{reading}&r_i&\text{support}&\log_2\text{ ratio}\\ \hline
 \text{opposite orientations}&\text{intersection}&1&8&1\\
 \text{identical lines}&\text{first two signs}&2&4&2\\
 \text{distinct parallel lines}&\text{empty}&0&16&0
 \end{array}
\end{equation}
\begin{lemma}\label{lem:pauli}
On a maximally entangled pair of local dimension four let Alice measure the specified line
and Bob the transpose of his line. For each question pair the two legal answers have
uniform marginals. Their joint law is uniform on the $2^{4-r_i}$ pairs satisfying the
$r_i$ required equalities. The log likelihood in bits relative to independent answers is
$r_i$ on this support.
\end{lemma}
\begin{proof}
Pauli multiplication with $XZ=-ZX$ gives commuting reflections within each line, row
products $I$ and column products $I,I,-I$. For a legal sign word $s$ and line
$L=(L_1,L_2,L_3)$ the projection is
\[
 \Pi_s^L=\tfrac14(I+s_1L_1+s_2L_2+s_3L_3)
\]
by multiplication of the first two spectral projections. This projection has trace one.
The nine nonidentity entries of \eqref{eq:pauli} are pairwise orthogonal for the matrix
trace. The entangled vector assigns probability $\tr(\Pi_s^L\Pi_t^{L'})/4$ to the answer
pair. For disjoint lines this is $1/16$. For intersecting lines it is $1/8$ on matching
signs and zero otherwise. For identical lines orthogonality gives $1/4$ on identical
answers. The claims about the marginals and likelihood follow.
\end{proof}

\subsection{Violating examples}

\begin{theorem}[Violating sources with zero secret-key capacity]\label{thm:squarezero}
For each $0<q\le3/11$ there is a quantum realization of the biased square of loss
\[
 p(q)=1/16-q/48
\]
to which \thm{thm:product} applies after every public input pair. At $q=1/4$ the loss is
$11/192$. There are also such realizations for uniform CHSH at loss $1/4-q/12$, and for
the uniform square at loss $(1-q)/9$ for $0<q\le1/10$. These conclusions hold for
repetition with public questions including repeated grid labels.
\end{theorem}
\begin{proof}
The first row and first column contain only positive signs. For $i=2,3$ Alice returns
$(+1,a,a)$, and for $j=2,3$ Bob returns $(+1,b,b)$ and $(+1,b,-b)$, respectively. In the
lower right block, with $u=i-2$ and $v=j-2$, agreement requires $ab=(-1)^{uv}$. Outside
this block at least one complete answer is fixed and the intersection always matches.

With probability $q$ the devices produce fair signs with correlation $(2/3)(-1)^{uv}$. The
CHSH settings at the end of \secname{sec:corner} give magnitude $1/\sqrt2$, so an
independent sign reversal at one port with probability $(1-2\sqrt2/3)/2$ realizes this
law. With probability $1-q$ the devices use a shared deterministic CHSH table drawn
uniformly among those that fail exactly one equation. Reversing the target of the failed
equation gives a sign matrix of product $+1$, which factors into a row sign and a column
sign. The two simultaneous sign choices for each failed equation give eight tables. The
outside classical register records the table in this branch and a single symbol in the
quantum branch. The preparation is independent of the questions.

At each input in this block the loss is $q/6+(1-q)/4=1/4-q/12$. The block has weight
$1/4$. For a published input pair in the block, the outside channel pools the quantum
symbol with mass $2q/3$ from the two tables that fail the corresponding equation. A
randomized split takes equal mass from each table. The available mass is $(1-q)/4\ge2q/3$.
The matching and mismatching masses in the pooled class are
\[
 5q/6,\qquad q/6+2q/3=5q/6 .
\]
Each parity splits equally between its two sign pairs, so the conditional law is uniform
on all four pairs. The channel leaves every remaining table value in a separate class.
Each class has a product law, and conversion to full lines preserves this property.
Outside the block one fixed answer suffices. At $q=1/4$ the available mass $3/16$ exceeds
the required $1/6$, and the overall loss is below the local loss by $1/192$. Omitting the
embedding gives a binary realization within the public-setting zero-key range of
{\L}ukanowski et al.~\cite[Appendix~D.2, (149)--(150) and Table~1]{Lukanowski}. Indeed the
signed correlation is $1/2+q/6$, so their visibility satisfies
\[
 V=\sqrt2(1/2+q/6)\le6\sqrt2/11<3(2\sqrt2-1)/7.
\]
Here the pooling also handles complete line answers and yields the finite-$K$ comparison
\eqref{eq:prodjoint}.

For uniform square questions we mix an ideal realization of weight $q$ with deterministic
tables having a single uniformly located fault and total weight $1-q$. By the ideal line
law proved in \lem{lem:pauli}, the ideal answers at a given input are uniform on the eight
compatible pairs. To count the tables we impose even parity on Alice's three rows and
reverse the prescribed parity of the faulty column. In bit notation the XOR of the row
parities then equals that of the column parities. The upper left two-by-two block is free,
and the parity conditions determine the remaining entries. Complementing the faulty entry
for Bob gives 16 tables per fault. For a specified row and column pair consistent with the
fault, the complementary two-by-two subarray has four parity conditions with one
redundancy, leaving one free bit. Thus the conditional law is uniform on the eight pairs
of the prescribed intersection parity.

At any public input the faulty mass $(1-q)/9$ is at least $q$ for $q\le1/10$. Pooling a
proportional share of total mass $q$ from these mismatches with the ideal component gives
a uniform product law on all sixteen legal pairs. Each remaining class is deterministic.

For repetitions we use independent copies of each preparation. Conditional on the complete
question words, the outside channels can act independently in each cell. The two
laboratories' conditional laws therefore factor even when labels are reused. This step
uses independence of the copies, since one-cell factorization alone need not extend to
words. The conclusion follows from \thm{thm:product}.
\end{proof}

The outside channel can depend on the published questions. It gives no input-independent
local explanation. For a threshold between the displayed loss and the local minimum, the
independent bounded grid fractions concentrate at the displayed mean as the number of
grids grows, even with growing side. Keeping preparation labels inside the source
preserves the observed law. Completeness for all such laws includes this one, though
additional statistics may exclude it.

These realizations also work on type~III factors. Represent the labels diagonally and
tensor each matrix factor with a separate unused type~III factor in a normal state. Extend
the measurements by identities and retain the classical channel.

\subsection{An information bound for interactive protocols}

For initial public data $C$ let $\mathsf P$ denote the finite classical law and $\mathsf
Q$ the law with the same $C$ and conditionally independent private marginals. On the
support of $\mathsf P$ write $\imath=\bits(\dif\mathsf P/\dif\mathsf Q)$. Independent
private tapes and the common transitions in \eqref{eq:rect} leave this ratio unchanged. We
apply conditional-independence testing~\cite{TW,HTW}.

\begin{lemma}[Public discussion bound]\label{lem:interactive}
For a length target $\ell$ determined by $C$, let $A$ be attainment. For each $u>0$,
\begin{equation}\label{eq:interactive}
 e\ge \mathsf P(A,\ \imath\le\ell-u)-2\cdot2^{-u/2}.
\end{equation}
\end{lemma}
\begin{proof}
We discard the outside system and condition on $C$. Under $\mathsf Q$ the two private
views remain independent at each transcript by \eqref{eq:rect}. At an eligible transcript
with $K$ possible keys, we exclude each key whose conditional probability for Bob under
$\mathsf Q$ exceeds $1/(\gamma K)$. At most a fraction $\gamma$ of the keys is excluded.
The test accepts equal eligible keys outside this set. Its ideal expectation is at least
$(1-\gamma)\mathsf P(A\mid C)$, whereas under $\mathsf Q$ its expectation is at most
$2^{-\ell}/\gamma$. On $\imath\le\ell-u$ the contribution under $\mathsf P$ is therefore
at most $2^{-u}/\gamma$. The remaining real contribution is at most $\mathsf
P(A,\imath>\ell-u\mid C)$. Subtracting the two real contributions from the ideal bound,
choosing $\gamma=2^{-u/2}$ and averaging over $C$ gives the claim.
\end{proof}

\section{Three columns and the order of the tests}\label{sec:three}

If Bob's answers to two distinct columns are fixed, Alice can always copy the two
intersections and complete each row by parity. The third distinct column forces a loss. We
extend the expansion argument to this case for an abelian outside algebra and identify
where the norm estimate uses commutativity.

\subsection{Smoothing and comparison with the binary estimate}
Use the parameters of \secname{sec:code} for the relevant alphabet. With empirical loss
$e=e(x,y,u,z)$ define
\[
 G(e)=\Prob\{\operatorname{Bin}(R,e)\le R(v-2g)\},\qquad \tau=\exp(-g^2R/2).
\]
Each of the $R$ independent trials samples a fresh uniform position and draws a bit with
success probability equal to that loss. This tree is only a polynomial representation.
Hoeffding gives
\begin{equation}\label{eq:cut}
 e\le p\ \Longrightarrow\ G(e)\ge1-\tau,\qquad
 e>v-3g/2\ \Longrightarrow\ G(e)\le\tau .
\end{equation}
Set $H_{xy}=\sum_{u,z}G(e)A^x_u B^y_z F_z^y$ and $V_{xy}=H_{xy}\xi$. Orthogonality and
commutation give $0\le H_{xy}\le I$ and the tested mass is at most
$\Ex_{x,y}\ip{\xi}{V_{xy}}/(1-\tau)$. Truncate to good outcomes $e\le v-3g/2$. Even with
scalar multipliers of modulus at most one the operator remains contractive and changes by
at most $\tau$ on this truncation.

\begin{proposition}[Cancellation for far pairs]\label{prop:far}
Uniformly in far $y,y'$ and in \eqref{eq:small},
\begin{align}
 \left|\Ex_x\ip{V_{xy}}{V_{xy'}}\right|
 &\le \rho_t,\nonumber\\
 \rho_t&=2\tau[1+(3V)^d]+e^{-2t}\sqrt{L_*2^t}
           +U^{2R}(3V)^d\sqrt{2/\Kc}.\label{eq:far}
\end{align}
In particular $\rho_t$ decreases exponentially in $t$.
\end{proposition}
\begin{proof}
For a far binary pair, if one Alice answer gives two good outcomes then the row mean in
\eqref{eq:corr} is at most $v-3g/2$ and $C_x\ge g$. Thus \lem{lem:small} on the truncated
overlap gives $2\tau+\rho_{2,t}$ for the original overlap. Since $L_*\le2^h$, $t\ge16$ and
$h\ge16$, we have $\sqrt{L_*/\Kc}\le 2^{-h(t-1)/2}\le e^{-2t}$. Consequently
$\rho_{2,t}\le e^{-2t}\sqrt{L_*2^t}$. The other terms in \eqref{eq:far} decay because
$g^2Q/2\ge P_0(2+\ceil{\bits V})+4$ and $\bits(U^{2R}(3V)^d)\le ht/16$. Using the smoothed
vectors in \eqref{eq:walsh} would therefore give $\sqrt{\mathcal
B_{I_0}(\rho_t+e^{-Jg^2/8})}/(1-\tau)$ for the tested mass. The empirical cutoff avoids
this loss.
\end{proof}

\subsection{Three loss factors}

\begin{proposition}\label{prop:three}
For the biased square with classical outside information, every fixed threshold $p<1/16$,
$p\ge0$, admits vanishing-error net expansion of limiting rate $1/(8D)>0$ with the
modified code below. The two measuring ports can be noncommutative.
\end{proposition}
\begin{proof}
We use the parameters of \secname{sec:code} with $v=1/16$, $m=3$, $a=b=4$, $V=mb^3$ and
$2Q$ in the definition of $h$ replaced by $3Q$. Two fair bits encode $1,1,2,3$ in each of
Bob's blocks. The full code symbols become public. A triple $y,y',y''$ is far if at least
a fraction $3/4-g/2$ of its blocks have three distinct columns.

For fixed Bob answers $z,w,r$, the quantity $l_i(j)$ at each cell is the minimum, over a
single Alice answer, of the average of the three losses. When the columns are distinct
they have the wrong row parity on an odd number of rows. At least one such row has
probability at least $1/4$ and forces a loss on one of the three columns. For a far triple
the overall average of $l_i$ is therefore at least $(3/4-g/2)/12\ge v-g/2$. Three good
outcomes with a common Alice answer therefore imply $C_x(z,w,r)\ge g$.

Use the smoothed $H$ above at both endpoints. In the middle take $G_{xy'}$, the same
operator with each side effect replaced by $I$. We have $H_{xy'}\le G_{xy'}\le I$. The
pairing of interest is
\[
 \Ex_x\ip{H_{xy}\xi}{G_{xy'}H_{xy''}\xi}.
\]
Truncating the three factors changes the pairing by at most $3\tau$ by telescoping. After
truncation its summands are
\[
 \ip{B'_w B_z\xi}
    {D_x(z,w,r) F_z F''_r B'_w B''_r\xi}
\]
with $D_x$ the product of the three cutoffs in Alice's partition. Commuting endpoints let
us move $F''_r$ to the first vector, retaining $F_z$ on the second. The two squared sums
before $D_x$ are at most $M$ each. Sum first over $r$ on the left and $z$ on the right
using \eqref{eq:small}, then use the two Bob partitions. Both vectors are independent of
$x$. The list thus gives only $ML_*/\Kc=L_*2^t$. To offset this factor use
\[
 P(c)=\sum_{s=t}^d\binom ds c^s(1-c)^{d-s}.
\]
At negative arguments we use only the polynomial identity. The lowest degree is $t$, and
the absolute values of the coefficients sum to at most $\sum_s\binom ds 2^{d-s}=3^d$. For
$g\le c\le1$,
\begin{equation}\label{eq:poly}
 |1-P(c)|\le e^{-dg/8}\le e^{-2t}.
\end{equation}
Indeed the mean $dc$ is at least $16t$. For a binomial variable $X$ of mean $\mu$,
Markov's inequality on $2^{-X}$ bounds $\Prob(X\le\mu/2)$ by $\exp[-(1-\ln 2)\mu/2]\le
e^{-\mu/8}$. Insert $1=(1-P(C_x))+P(C_x)$ on the truncated support. By the preceding bound
and \eqref{eq:poly} the first term costs at most $e^{-2t}L_*2^t$.

\emph{Correlation moments.} For arbitrary Hilbert vectors $v_x$ of norm at most one, fixed
letters $j_1,\ldots,j_s$ and independent uniform positions $i_1,\ldots,i_s$ sampled with
replacement,
\begin{equation}\label{eq:moment}
 \Ex_{i_1,\ldots,i_s}
 \left\|\frac1{\Kc}\sum_x v_x\prod_{\nu=1}^s r_x(i_\nu,j_\nu)\right\|^2
       \le \Kc^{-1}+\beta^s .
\end{equation}
Indeed, expanding the square gives at most $1/\Kc$ on the diagonal. Each off-diagonal
product of $s$ averages is bounded in modulus by $\beta^s$ by \eqref{eq:bal}. The vectors
may depend on the code but must be independent of these sampled positions.

\emph{Factorization.} In $P(C_x)$ write $C_x^s$ as the mean of products at $s$ independent
positions. Expanding $l_i(j)$ by the three Bob symbols gives at most $V^s$ terms per
sample,
\[
 (-1)^s\prod_{\nu=1}^s r_x(i_\nu,j_\nu)\ b_1(z)b_2(w)b_3(r).
\]
Absorb $l$ in one indicator product. Each multiplier $b_i$ has modulus at most one and
enters its own measurement sum. Telescoping restores the smooth factors at cost $3\tau$
per term, at most $3\tau(3V)^d$ in total.

For each restored $G$ use a fresh sample of $R$ positions, independent of the other two
samples and the correlation sample. Sum over their triples $(c_x(i),u_i,z_i)$, at most
$U^R$ assignments per factor. The coefficient is the terminal probability given these
triples and Bob's questions. Indicators split by port and inconsistent repeats vanish.
Alice's three indicators on one partition give a contraction $A_x$ independent of the $s$
positions. Bob's ordered product is independent of $x$ and contractive by orthogonality in
each factor such as $\sum_z b_1(z)B_z F_z$. It can depend on the $s$ positions, so move it
across the pairing and bound its norm first. The remaining bound is
\[
 \left\|\frac1{\Kc}\sum_x
   \Big(\prod_{\nu=1}^s r_x(i_\nu,j_\nu)\Big)A_x\xi\right\|.
\]
Its mean is at most $\sqrt{2/\Kc}$ by \eqref{eq:moment} and $\beta^s\le\beta^t=1/\Kc$.
Summing over assignments and coefficients bounds the absolute far pairing by
\begin{equation}\label{eq:triplefar}
 \rho_{3,t}=3\tau[1+(3V)^d]+e^{-2t}L_*2^t+U^{3R}(3V)^d\sqrt{2/\Kc}.
\end{equation}
This decays exponentially by the $Q$ bound with $V=mb^3$,
$\bits(U^{3R}(3V)^d)\le ht/16$ and $\ln2<2$.

Independently per block take a uniform column permutation with probability $3/4$ and
$(1,1,1)$ otherwise. Split every $1$ independently between its two codes with equal
probability. Each symbol is now uniform on four codes. Refresh the first and last
independently from their marginals with probabilities $1-s,1-u$. For $s,u\in
I_3=[1-g/8,1-g/16]$ resampling costs at most $(1-s)+(1-u)\le g/4$ in expected distinct
fraction. The remaining gap $g/4$ gives miss probability at most $e^{-Jg^2/8}$ by
Hoeffding.

Fix $u$ and project the first vector function on each block onto constants or their
orthogonal complement. Refresh multiplies the component for nonconstant subset $A$ by
$s^{|A|}$. Pair it in the normalized sum over $x$ with the conditional mean of the middle
operator times the last vector given the original first word. Both functions have $L^2$
norm at most one. Cauchy--Schwarz over orthogonal components bounds the absolute
coefficient sum by one. By \lem{lem:disk} the pairing at $s=0$ is bounded in modulus by
$\mathcal B_{I_3}(\rho_{3,t}+e^{-Jg^2/8})$ uniformly in $u$. At $s=0$ move the middle
operator to the first vector and condition on the original last word. Its subset
projections give the same unit norm bounds and coefficient estimate in $u$. Apply the disk
estimate again. At $s=u=0$ the three words are independent. With bars denoting marginal
averages at fixed $x$, the pairing satisfies
\[
 \Ex_x\ip{\overline H_x\xi}{\overline G_x\overline H_x\xi}
 \ge\Ex_x\ip{\xi}{\overline H_x^3\xi}
 \ge\big(\Ex_x\ip{\xi}{\overline H_x\xi}\big)^3 .
\]
The last step applies scalar Jensen to the spectral measure and then to the average over
$x$. By \eqref{eq:cut} the tested mass is at most
\[
 \delta_{3,t}=
 \frac{\{\mathcal B_{I_3}(\mathcal B_{I_3}(\rho_{3,t}+e^{-Jg^2/8}))\}^{1/3}}{1-\tau}
 \longrightarrow0 .
\]
Summing Alice's partition still gives \eqref{eq:marg}. The calculation in
\secname{sec:corner} with $\nu=3$ gives $(1/4-2/16)/D=1/(8D)$. The two-bit block symbols
are independent with the required marginals, so the two deviations in
\eqref{eq:honestcode} apply for $\mu<p$. The ideal line strategy passes surely even at
$p=0$.
\end{proof}

\subsection{A mutually unbiased basis obstruction}

\begin{proposition}\label{prop:mub}
For the unweighted triple operator pairing with trivial Alice factor and noncommuting
endpoint tests, the sum of absolute values can be $\sqrt d$ in local dimension $d=2^r$
even when both families sum to $I$. The signed sum in this example is one and reversing
the endpoint tests changes it to $1/d$.
\end{proposition}
\begin{proof}
Bob and the outside system share the maximally entangled vector
$\xi=d^{-1/2}\sum_i\ket{i}\ket{i}$. Bob's rank-one projections $P_z,Q_w,R_s$ come from
tensor powers of the $Z,X,Y$ eigenbases. Any two of these bases have overlap modulus
$d^{-1/2}$ by the qubit overlaps and the tensor product rule. The endpoint effects are
$P_z^{\mathsf T},R_s^{\mathsf T}$. With trivial Alice factor the summand is
\begin{align*}
 \ip{\xi}{(P_zQ_wR_s\otimes P_z^{\mathsf T}R_s^{\mathsf T})\xi}
   &=d^{-1}\tr(P_zQ_wR_s R_s P_z)\\
   &=d^{-1}\tr(P_zQ_wR_s).
\end{align*}
The first equality follows by expanding $\xi$ in its defining basis. Each modulus is
$d^{-5/2}$ by the three overlaps. There are $d^3$ terms and their signed sum is one by the
partitions. Reversing the tests and summing over $w$ first gives
$d^{-1}\sum_{z,s}\tr(P_zR_sP_zR_s)=1/d$.
\end{proof}

This rules out a dimension-free absolute-sum estimate of the form used in
\prop{prop:three}. It does not determine the signed residual on good triples or the
expansion rate for three columns against a general quantum outside system.

\section{Reconstructing one coordinate in mean square}\label{sec:reconstruct}

A coordinate may be a grid or one candidate. We reconstruct it from a filtered history
with a squared distance bound, avoiding a second square root.

\subsection{An information budget}

We denote homogeneous Araki relative entropy by $D_0(\alpha\Vert\beta)$. For positive
masses $u,v$ it is given by
\[
 uD(\alpha/u\Vert\beta/v)+u\ln(u/v).
\]
Zero first mass contributes zero, and failure of the usual support condition gives
infinity. For the extension from faithful states see Araki~\cite{Araki} and
\cite[Theorems~3.6--3.8]{ArakiII}. For monotonicity~\cite{Uhlmann} under arbitrary
measurements and forgetting registers we use the general Schwarz-map theorem, beyond the
subalgebras listed in \cite[Theorem~3.8(2)]{ArakiII}. Specifically,
Hiai~\cite[Proposition~2.3 and Theorem~4.1]{Hiai} with $f(x)=x\ln x$ gives this
monotonicity, the direct-sum rule, joint convexity, lower semicontinuity and order in the
second argument. Scaling then gives $D(\phi\Vert\omega)\le\ln c$ for states $\phi\le
c\omega$.

For a finite ensemble $\tau=\sum_b w_b\tau_b$ we need the following form of Donald's
identity (compare \cite{Donald} and \cite[Proposition~5.23]{OP}).
\begin{equation}\label{eq:donald}
 \sum_b w_b D(\tau_b\Vert\omega)
 =D(\tau\Vert\omega)+\sum_b w_bD(\tau_b\Vert\tau).
\end{equation}
Here is a derivation for the dominated pairs used below. Discard zero weights. First take
faithful states with the displayed divergences finite. Write $U_{ab}(t)=(Da:Db)_t$ for the
Connes cocycle. The chain rule and the spectral formula~\cite[Propositions~9.6(3)
and~12.11]{HiaiVN} give
\[
 U_{\omega\tau_b}=U_{\omega\tau}U_{\tau\tau_b},\qquad
 \left.\frac{d}{dt}\phi(U_{\psi\phi}(t))\right|_{0}=-iD(\phi\Vert\psi).
\]
Indeed the expectation is the characteristic function of $\ln\Delta_{\psi,\phi}$ in the
standard vector of $\phi$. Its positive part is integrable by the first moment of
$\Delta_{\psi,\phi}$, its negative part by finite divergence. For $X=U_{\omega\tau}-I$ and
$Y_b=U_{\tau\tau_b}-I$, Cauchy--Schwarz gives
\[
 \left|\sum_b w_b\tau_b(XY_b)\right|^2
 \le \tau(XX^*)\sum_b w_b\tau_b(Y_b^*Y_b)=o(t^2).
\]
Each factor is $o(|t|)$ by unitarity and the purely imaginary derivative. Differentiate
the averaged chain rule to obtain \eqref{eq:donald}. For $\tau_b\le c_b\omega$ compress to
the support of $\omega$ and replace each $\tau_b$ by $(1-\eta)\tau_b+\eta\omega$,
including the corresponding mixture. Joint convexity bounds each divergence by $1-\eta$
times its original value. Lower semicontinuity gives the reverse limit inequality as
$\eta\downarrow0$. This proves the identity also on the full commutant without an
injectivity assumption.

\begin{lemma}\label{lem:budget}
Let $p$ be a finite product law on $z=(z_1,\ldots,z_M)$ and $0\le a_z\le p(z)\sigma$
normal functionals. Write $a=\sum_z a_z$, $a_{i,b}=\sum_{z_i=b}a_z$, $r=a(I)$ and
$d=\sigma(I)$. Then
\begin{equation}\label{eq:budget}
 \sum_{i,b}D_0(a_{i,b}\Vert p_i(b)a)\le r\ln(d/r)
\end{equation}
with zero right hand side for $r=0$.
\end{lemma}
\begin{proof}
If $r=0$ every block vanishes, even for $d=0$. Otherwise normalize the joint classical and
outside array by $r$. By domination its divergence from $p\otimes\sigma/d$ is at most
$\ln(d/r)$. We denote its classical law by $w$ and its conditional states by $\tau_z$. By
the direct-sum rule and \eqref{eq:donald}, subtracting $D(a/r\Vert\sigma/d)$ leaves the
expression
\[
 D(w\Vert p)+\sum_z w(z)D(\tau_z\Vert a/r).
\]
For each prefix $s$ we denote the conditional mean state by $\tau_s$. The classical chain
rule expresses the first term as the sum over $i$ of the mean divergence of $w(\cdot\mid
s)$ from $p_i$ for $s=z_{<i}$. The difference between successive prefix averages of
$D(\tau_s\Vert a/r)$ is the mean of $\sum_b w(b\mid s)D(\tau_{sb}\Vert\tau_s)$ by
\eqref{eq:donald}. The two contributions at level $i$ sum to the divergence of the array
with blocks $w(sb)\tau_{sb}$ relative to the array $w(s)p_i(b)\tau_s$. Forgetting $s$ can
only decrease the divergence and gives precisely the $i$th sum in \eqref{eq:budget}
divided by $r$. Summing over coordinates and rescaling proves the claim.
\end{proof}

\subsection{A local change of vector}

\begin{lemma}\label{lem:move}
Let $\M$ be a local von Neumann algebra and $\N=\M'$ its full commutant. Vectors $v,w$
induce restrictions $\alpha,\beta$ to $\N$. With a two-dimensional private register a
unitary over $\M$ can achieve
\begin{equation}\label{eq:move}
 \norm{U(v,0)-(w,0)}^2
 \le D_0(\alpha\Vert\beta)-\alpha(I)+\beta(I).
\end{equation}
\end{lemma}
\begin{proof}
For $\Omega_0=\left(\begin{smallmatrix}0&I\\I&0\end{smallmatrix}\right)$ in $M_2(\N)$ we
first prove the identity
\begin{align}
 \sup_{T\in\M,\ \norm T\le1}2\operatorname{Re}\ip w{Tv}
 &=\inf_{\operatorname{diag}(X,Y)\ge\Omega_0}
                   \{\alpha(X)+\beta(Y)\}\nonumber\\
 &=\inf_{X>0}\{\alpha(X)+\beta(X^{-1})\}.\label{eq:transition}
\end{align}
The last infimum runs over boundedly invertible positive elements. The second equality
follows from the Schur complement after an arbitrarily small diagonal regularization. For
the upper bound on the supremum we apply Cauchy--Schwarz with $X^{1/2}$ and $X^{-1/2}$,
both of which commute with $T$.

For the reverse inequality, we denote the first infimum by $b$. The functional
$\alpha\oplus\beta$ on the self-adjoint diagonals extends to their real span with
$\Omega_0$ by assigning the value $b$ to $\Omega_0$. Positivity follows from the
definition of $b$ and the diagonal unitary that sends $\Omega_0$ to $-\Omega_0$. A
norm-preserving real Hahn--Banach extension to the self-adjoint part remains positive
since its norm equals its value at the identity. Its complexification defines an
off-diagonal pairing on $Av,Bw$ for $A,B\in\N$ by evaluation on the matrix with $(2,1)$
entry $B^*A$ and all other entries zero. Positivity bounds the modulus by
$\norm{Av}\norm{Bw}$. The pairing thus represents a contraction from $\overline{\N v}$ to
$\overline{\N w}$. Moving a left multiplier through the pairing proves intertwining. Both
subspaces reduce $\N$, so extension by zero gives $T\in\N'=\M$ with $2\operatorname{Re}\ip
w{Tv}=b$.

This contraction admits the unitary dilation
\[
 \begin{pmatrix}
  T&(I-TT^*)^{1/2}\\
  (I-T^*T)^{1/2}&-T^*
 \end{pmatrix}.
\]
The off-diagonal terms cancel by the intertwining identity for polynomials in $T^*T$ and
$TT^*$ and uniform approximation.

On the spectral partition of a finite-spectrum $X$, the scalar costs are $u
x+v'/x\ge2\sqrt{uv'}$, where $u,v'$ are the two masses on a cell. The deficit relative to
the sum of the two masses is bounded by
\[
 (\sqrt u-\sqrt{v'})^2\le u\ln(u/v')-u+v'.
\]
For positive masses the inequality follows from $\ln t\le t-1$ at $t=\sqrt{v'/u}$, and the
endpoint cases follow by limits. Monotonicity under the partition bounds the sum of the
right-hand sides by the right-hand side of \eqref{eq:move}. Uniform approximation of a
general $X$ and its inverse on common partitions now gives the claim by
\eqref{eq:transition}. Indeed, the squared distance for the displayed unitary equals the
sum of the masses minus the maximal pairing.
\end{proof}

\subsection{Filtered parallel histories}

Fix the exposed questions, indices and independent choices. Represent remaining product
laws by square-root superpositions in private registers. Each port contains its register's
full matrix algebra and controls its projections diagonally. For a compatible history $h$
write
\[
 v_h=W_h^{1/2} A_h B_h\xi,\qquad \varrho_h=\norm{v_h}^2,
\]
where $\xi$ includes these registers, $A_h,B_h$ are coarse answer projections and $W_h$ is
a positive outside weight fixed before choosing the next coordinate. Write $R=\sum_h
\varrho_h$ and let $d_h^P$ be the mass with port $P$'s projection omitted. Sums include
all scalar history weights.

\begin{proposition}[Reconstruction]\label{prop:reconstruct}
Suppose $\sum_h d_h^P\le\Do$ for each port. Choose uniformly among $M$ remaining
independent pairs of coordinates, with independent questions across ports. Let
$v_{h,i,x,y}$ denote the vector obtained by fixing the two questions at $i$ before the
controlled projections. There is a legal local strategy on $v_h$ with vectors
$u_{h,i,x,y}$ after the local moves and before reading the answers, such that
\begin{equation}\label{eq:rec}
 \Delta^2=\sum_h\Ex_{i,x,y}
     \norm{u_{h,i,x,y}-v_{h,i,x,y}}^2
       \le\frac{4R\ln(\Do/R)}{M}.
\end{equation}
Both arrays have squared norm $R$. At $R=0$ the bound is zero. Decode for the requested
local questions. Common refinement is isometric, preserves the true statistics and changes
a pairing of norm at most $B$ between the two arrays by at most $2B\sqrt R\,\Delta$.
Square roots of the corresponding failure masses differ by at most $\Delta$.
\end{proposition}
\begin{proof}
Omit one port's projection and restrict to its full commutant, which acts trivially on
that port's question register. At each local word $z$ this gives $p(z)\sigma_h$ with
$\sigma_h(I)=d_h^P$. Restoring the commuting projection decreases positive pairings,
giving $a_z\le p(z)\sigma_h$. Since the controls are diagonal and the commutant ignores
this register, summing these pieces gives the coherent vector's restriction, also with one
letter fixed.

Apply \lem{lem:move} from the fixed-letter vector to the parent, weighting both by the
letter probability, then take the adjoint. The mass corrections cancel in the sum over
letters. By \lem{lem:budget} the coordinate sum of mean squared costs is at most
$\varrho_h\ln(d_h^P/\varrho_h)$ per port. Dropping unused independent coordinates of
processed groups only decreases this sum. Jensen with weights $\varrho_h/R$ and uniform
averaging over the $M$ choices give $R\ln(\Do/R)/M$ per port. Zero-mass histories have
zero cost on average.

We denote the moves by $U_x,V_y$, suppressing the history and index. The moves commute
across ports. To compare $u=U_xV_yv_h$ with the true vector we insert the intermediate
vector $U_x v_{h,i,y}$, where only Bob's letter is fixed. Since $U_x$ leaves Bob's labels
unchanged, orthogonality in that register gives
\[
 \Ex_y\norm{U_x v_{h,i,y}-v_{h,i,x,y}}^2
        =\norm{U_x v_h-v_{h,i,x}}^2 .
\]
The other difference involves only Bob's move. The squared triangle inequality now gives
\eqref{eq:rec}.

Each port reads its controlled partition for that coordinate, decoding with the requested
label even if a move altered the internal label. For a line keep the two free signs and
recompute the third by parity. This coarse graining is legal on the common starting vector
and fixes the true readings, which refine the history in the same partitions. For common
refinement $v\mapsto(P_a v)_a$, $\sum_a P_a=I$ gives the isometry. Expand the difference
of pairings and apply Cauchy--Schwarz to obtain $2B\sqrt R\,\Delta$. Projecting onto
failures and taking the reverse triangle inequality gives the square-root estimate.
\end{proof}

\subsection{Averaging partially specified words}\label{sec:prefix}
\begin{lemma}[Weighted prefixes]\label{lem:prefix}
Let $\mu_i$ be positive weights on a nonempty finite support and $c_i=\sum_d\mu_i(d)$. For
a partial word $p$ on $L$ slots form $C_p$ from effects $F$ plus $\epsilon I$,
$0<\epsilon<1$. Sum unspecified letters with weights $\mu_i$. Independently redraw
specified letters with probability $\theta\in(0,1)$ from $\mu_i/c_i$. If $C^0_{p,d}$ fixes
the next letter without redraw, then
\begin{equation}\label{eq:prefix}
 \begin{aligned}
 C_{p,d}&=(1-\theta)C^0_{p,d}+\theta C_p/c_i,\qquad
 \sum_d\mu_i(d) C_{p,d}=C_p,\\
 (\theta/c_i)C_p&\le C_{p,d}\le C_p/\mu_i(d).
 \end{aligned}
\end{equation}
The regularization adds $\epsilon\prod_i c_i$ times the identity at the root. Each leaf
dominates $(1-\theta)^L F$.
\end{lemma}
\begin{proof}
Summation gives $\sum_d\mu_i(d)C^0_{p,d}=C_p$. Substitute in the redraw rule and use
positivity for both bounds. The constant perturbation factors across slots. The no-redraw
event alone gives the leaf bound.
\end{proof}

For uniform exposure order the inputs to \prop{prop:reconstruct} at depth $j$ are
\[
\begin{array}{lcccc}
 & c_i & \Do & M & R\\ \hline
 \text{grid} &1&1&N-j&\text{mass weighted by }W(H_p)\\
 \text{CHSH} &5/4&e^{\Ut}&D(\mgr-j)&\Psi_j
\end{array}
\]
The grid charges small mass additively. CHSH also accumulates score factors.

\section{The square grid and simultaneous bit flips}\label{sec:grid}

In each of $N$ independent question grids with $\msq=k^2$ cells ($n=N\msq$), Alice gets
one label $x_c$ per grid row, Bob one $y_d$ per grid column. All labels are initially
independent. Each port returns its specified line per cell. The first two signs determine
the third by parity. Repeated labels allow different answers.

We use three question laws. In the \emph{column game} Alice uses rows and Bob columns with
the law $\pi_*$ of \secname{sec:product}. In the \emph{mixed game} Alice keeps that law
and Bob chooses row or column with a fair bit and then an index with law $\pi_*$. In the
\emph{symmetric game} both ports choose uniformly from all six lines. The first two laws
cost $4Nk$ and $5Nk$ fair bits using the map $00,01,10,11\mapsto1,1,2,3$. We give the
finite-tape implementation of the third in \secname{sec:gauss}.

In the synchronous game~\cite[Definition~4.2]{KPS} agreement is required on every common
sign. On identical lines the first two suffice.

When the ports report masks, both full masks become public and must agree. The all-active
version requires no mask report. Read each active cell according to \eqref{eq:linelaw}.
Inactive cells contribute zero. For questions $q$ and agreed mask $g$ concatenate the
$r(q,g)$ bits in fixed order, padding with public zero slots as needed. A controller
compares directly, laboratories by public hash. The outside may know the mask. Neither the
mask nor agreement must be independent of the questions.

\subsection{Stability with every other reading present}

We now treat a whole grid as a single play with a \emph{prescribed} set of active cells.
The measurements need not report this mask. We always read the answers at the prescribed
positions, regardless of the reported mask.

\begin{lemma}[Whole-grid comparison]\label{lem:flip}
For a starting vector $\psi$ of squared norm $r_0$, let $g_0$ be the unnormalized mass of
at least one failed comparison in the grid. At questions $q$ let $M_z^q$ be Alice's
projection for the entire reading $z$. There is a common enlargement of the array
$(M_z^q\psi)_{q,z}$ by isometries preserving its outside pairings and a comparison array
of squared distance at most
\begin{equation}\label{eq:flip}
 2^{20}\msq^2 g_0
\end{equation}
from it, using the question probabilities in the squared norm. At each $q,z$ the
comparison induces $2^{-r(q)}$ times the starting outside functional on the allowed
readings.
\end{lemma}
\begin{proof}
By homogeneity we may assume $r_0=1$. To flip a possible slot at cell $(c,d)$, we hold all
questions except $x_c,y_d$ fixed. For each allowed completion $i,j$ we denote the grid
failure probability by $e_{ij}$ and set $h=2\sqrt{\sum_{i,j}e_{ij}}$. For the product of
any subset of simultaneously compared signs, the two reflections differ on $\psi$ by at
most $h$ in norm, since the signs can disagree only on grid failure. Under each of the
three laws, every allowed completion has probability at least $1/36$. The mean of $h^2$
over the fixed labels is therefore at most $144g_0$.

\emph{Local sign calculation.} When Alice receives rows, write $A_{ij}$ for the $j$th
entry at the cell when her row is $i$, and $B_{ij}$ for the $i$th entry when Bob receives
column $j$. These reflections agree on $\psi$ within $h$. A suffix of $l$ Alice letters
can be transferred in reverse order to Bob at cost $lh$ by working from the right and
commuting across ports. A relation between two signed unitaries with error $z$ on $\psi$
therefore has error at most $z+2lh$ before such a suffix. When the suffix is a
simultaneous product of actual comparisons, copying the entire product costs only $h$ each
way.

Any two Alice entries in different rows and columns anticommute on $\psi$ within $15h$. By
permuting rows and columns we may place the two entries at $B,C$ in the array
\[
 \begin{array}{ccc}
 A&B&E\\ C&D&F\\ G&H&I_0
 \end{array}.
\]
The row identities hold exactly, and the column signs satisfy $s_1s_2s_3=-1$. Moving a
bottom entry to Bob and back expresses it as the product of the other two Alice entries in
its column times the column sign, at cost at most $3h$. In $I_0=GH$ we replace $H$ by $s_2
BD$, then $G$ by $s_1 AC$ before $BD$. The two costs are $3h$ and $7h$. The alternative
expression $s_3 EF=s_3 ABCD$ costs $3h$. We cancel $A$ on the left and move the suffix $D$
at cost $2h$. The opposite signs in the two expressions give $\norm{(CB+BC)\psi}\le15h$.
Two entries in the same column commute within $4h$ by copying both orders to Bob's
corresponding column.

When Alice receives a column, we transpose the array for this calculation and vary her
label among columns. In each new row of negative parity we reverse the sign of one entry
on both copies. All new rows then have positive parity and the product of the new column
signs is negative. These sign changes preserve the commutator and anticommutator norms.
Matching lines use the same first two free signs. This proves the cell relations for both
orientations.

\emph{Retaining the other readings.} To flip a single intersection bit while retaining the
other readings, we choose a different row $i'$ and a different column $j'$ in the local
notation. For either bit of a matching line we again choose a different row $i'$ but take
$j'$ to be the column of the \emph{other} free sign. With consistent signs we write
$T=A_{i'j'}$ and $T'=B_{i'j'}$. Thus $T$ approximately anticommutes with the target and,
in the two-bit case, approximately commutes with the other free sign.

A parity $P$ of the actual bits factors into the product at this cell, the product $R$ off
grid row $c$ and the product $Q$ in grid row $c$ outside grid column $d$. All three belong
to one Alice measurement. Changing $x_c$ to $i'$ gives a product $R'$ commuting with $T$.
Each of $R,R'$ agrees on $\psi$ within $h$ with the same Bob product. Substitution before
$T$ costs $4h$ including the suffix, and after $T$ it costs $2h$. Thus the commutator cost
for $R$ is at most $6h$. Changing $y_d$ to column $j'$ leaves $Q$ unchanged. Bob can read
his copies of $Q$ and $T$ from the same measurement. Copying both orders costs at most
$4h$.

Moving through the cell costs at most $15h+4h+2h$, including a possible one-sign suffix.
The suffix $RQ$ costs another $2h$, and moving through $R$ before $Q$ costs an additional
$2h$. Hence, if $l$ indicates whether the parity includes the target,
\begin{equation}\label{eq:flippar}
 \norm{(PT-(-1)^l TP)\psi}\le40h .
\end{equation}
The constant cost here applies only to simultaneous suffixes. A cost proportional to
suffix length would change the final dependence on $\msq$.

We now pass from the parity estimates to the full reading. At fixed $q$ we write
$M_z=M_z^q$ and denote by $e$ the mask with a single bit at the target. The parity indexed
by a subset $S$ expands as $\sum_z(-1)^{S\cdot z}M_z$. Parseval's identity over $S$
applied to \eqref{eq:flippar} gives
\[
 \sum_z\norm{(M_z T-T M_{z\oplus e})\psi}^2\le(40h)^2.
\]
Replacing $M_z T\psi$ by $T'M_z\psi$ costs at most $h$ in this direct sum, since $T'$
commutes with Alice's projections and the $M_z$ partition the identity. Multiplication by
$T'$ now compares the original array with the bit permutation followed by $T'T$, a unitary
commuting with the outside algebra. For an absent slot we use the identity. The mean
squared cost for each possible slot is at most $41^2\cdot144g_0$.

We implement an arbitrary XOR mask by composing the fixed moves for at most $2\msq$ slots.
Telescoping the product of isometries bounds its distance on the original array by the sum
of the individual distances on that same array. We take the direct sum over a uniform mask
on all $2\msq$ slots, ignoring absent slots, and repeat the original array with the same
square-root weights. At fixed questions, permutation averaging gives the required uniform
outside functionals for the transformed array. The squared cost is at most $(2\msq)^2
41^2\cdot144g_0\le2^{20}\msq^2g_0$. Rescaling gives the claim for general $r_0$, with zero
mass immediate.
\end{proof}

\section{A quadratic resolvent estimate}\label{sec:res}

We need a second moment estimate uniform in the condition number of the parent to preserve
the squared cost of grid comparison.

\begin{lemma}[Second moment of a normalized increment]\label{lem:res}
Let $H=\Ex J$ for a finite distribution of bounded, positive, boundedly invertible
operators on a Hilbert space. Suppose $e^{-B}H\le J\le e^B H$, $B\ge1$ and
$0<a\le1/(32B)$. Define
\[
 Z_J=H^{-a/2}J^aH^{-a/2}-I,\qquad G=-\Ex Z_J .
\]
Then $G\ge0$, $\norm{Z_J}\le2aB$, and
\begin{equation}\label{eq:res}
 \Ex Z_J^2\le256aB\,G+8a^2 e^{-8B}I .
\end{equation}
\end{lemma}
\begin{proof}
We write $R_X=(X+tI)^{-1}$, $E_J=J-H$ and $c_a=\sin(\pi a)/\pi\le a$. The scalar beta
integral and functional calculus give
\[
 X^a=c_a\int_0^\infty t^{a-1}X(X+tI)^{-1}\dif t .
\]
Inversion reverses order and is operator convex, as follows from the variational identity
$\ip v{X^{-1}v}=\sup_w(2\operatorname{Re}\ip v w-\ip w{Xw})$. Thus the power is operator
monotone and operator concave. Concavity gives $G\ge0$, while $e^{-aB}I\le I+Z_J\le
e^{aB}I$ gives the norm bound. Two applications of the resolvent identity yield
\begin{align}
 J^a-H^a&=c_a\int_0^\infty t^a R_J E_J R_H\dif t,\nonumber\\
 G&=c_a\int_0^\infty t^a
 \Ex\!\left[H^{-a/2}R_H E_J R_J E_J R_H H^{-a/2}\right]\dif t.
 \label{eq:jensen}
\end{align}
The linear term cancels since $\Ex E_J=0$. Both integrals converge in norm for the fixed
positive invertible operators under consideration.

For a fixed $v$ we pair $Z_Jv$ with arbitrary vectors $u_J$ satisfying
$\Ex\norm{u_J}^2=1$. In the first integral we split $u_J$ using the spectral projection of
$H$ onto $H\ge te^{-L}$ and its complement, where $L=16B$. The two components, which
depend on $t$, are denoted by $u_J^+$ and $u_J^-$.

For the first component we apply Cauchy--Schwarz with the positive square root of $R_J$ on
each side of the pairing. We integrate against $c_at^a\dif t$ and average over $J$. The
squared factor on the right is exactly $\ip v{Gv}$ by \eqref{eq:jensen}. For the squared
factor on the left we use $R_J\le(e^{-B}H+tI)^{-1}$. At a spectral value $\lambda$ of $H$
the substitution $s=t/\lambda$ gives the bound
\[
 c_a\int_0^{e^L}\frac{s^a}{e^{-B}+s}\dif s
   \le 4a(L+B).
\]
Indeed $s^a\le e^{aL}\le e^{1/2}$ and the remaining integral equals $\ln(1+e^{L+B})$.
Spectral integration gives the same bound for continuous spectrum.

For the complementary component we use the relative perturbation $A=H^{-1/2}E_JH^{-1/2}$,
which satisfies $\norm A\le e^B$. The resolvent identity
\[
 H^{1/2}R_J=
   (I-H^{1/2}R_JH^{1/2}A)H^{1/2}R_H
\]
introduces a factor of at most $1+e^{2B}$ since $H^{1/2}R_JH^{1/2}\le e^B I$. Substituting
$E_J=H^{1/2}AH^{1/2}$ in the pairing bounds the modulus of the integrand by
\[
 (1+e^{2B})e^B
 \norm{H^{1/2}R_H H^{-a/2}u_J^-}
 \norm{H^{1/2}R_H H^{-a/2}v}.
\]
After averaging, the integrals of the two squared norms are bounded, respectively, by
\begin{align*}
 c_a\int_{e^L}^\infty\frac{s^a}{(1+s)^2}\dif s
     &\le2a e^{-(1-a)L},\\
 c_a\int_0^\infty\frac{s^a}{(1+s)^2}\dif s\,\norm v^2
     &=a\norm v^2 .
\end{align*}
Integration by parts in the power integral gives the equality. Thus the contribution of
the second component is at most
\[
 2\sqrt2\,a e^{3B-(1-a)L/2}\norm v
       \le2a e^{-4B}\norm v .
\]
Here $aL/2\le1/4$ and $B\ge1$.

We add the two bounds, square the sum using $(x+y)^2\le2x^2+2y^2$ and take the supremum
over the $u_J$. The squared dual norm is $\Ex\norm{Z_Jv}^2$. Since $8(L+B)\le256 B$, this
proves \eqref{eq:res}.
\end{proof}

\subsection{A bounded potential}

For the iteration over the tree we use the functions
\begin{equation}\label{eq:potential}
 P(H)=H^a(I+H^a)^{-1},\qquad W(H)=H^a(I+H^a)^{-2}.
\end{equation}
Then $P$ is increasing, $P\ge W$ and $0<W\le I/4$. For $d\ge0$,
\begin{equation}\label{eq:increment}
 W(H)^{-1/2}[P(e^{-d}J)-P(H)]W(H)^{-1/2}
 \le e^{-ad}(I+Z_J)-I .
\end{equation}
Indeed, for $U=I+H^a$ and $V=I+e^{-ad}J^a$ we have
\[
 U^{-1}-V^{-1}
 =U^{-1}(V-U)U^{-1}
   -U^{-1}(V-U)V^{-1}(V-U)U^{-1}.
\]
The subtracted term is positive, and $W(H)^{-1/2}U^{-1}=H^{-a/2}$. The bound follows by
congruence, with no commutation assumption on parent and child.

\begin{corollary}[Quadratic perturbation]\label{cor:perturb}
Suppose an ideal vector array $u$ of squared norm $R$ has pairings for the children equal
to their averaging law times the corresponding parent functionals. Let $Z$ act blockwise
as $Z_J$. For another array $w$ of squared norm $R$,
\begin{equation}\label{eq:perturb}
 \ip w{Zw}\le258aB\norm{w-u}^2+12a e^{-4B}R .
\end{equation}
The assertion allows direct sums of different parents with the same $a,B$.
\end{corollary}
\begin{proof}
The ideal pairings give $G_*=-\ip u{Zu}\ge0$. By \lem{lem:res} these same pairings imply
$\norm{Zu}^2\le256aB G_*+8a^2e^{-8B}R$. With $d_0=\norm{w-u}$, expansion around $u$ bounds
the quadratic term by $2aB d_0^2$, and
\[
 -G_*+2d_0\sqrt{256aB G_*}\le256aB d_0^2 .
\]
The remaining cross term is bounded by $2d_0\sqrt8\,a e^{-4B}\sqrt R\le12a e^{-4B}R$. Thus
the Jensen gap absorbs the linear perturbation up to the stated remainder.
\end{proof}

\section{Entropy at the observed count}\label{sec:entropy}

Project the initial question superposition onto both reports of mask $g$. Its restriction
$\sigma_g$ to $\E$ includes mask agreement averaged over questions before comparing
readings. Thus $\sum_g\sigma_g(I)\le1$. Ignoring fixed cells in the readings leaves this
reference unchanged.

Let $\rho_{g,q,z}$ include the actual question probabilities, both reports of $g$ and
agreement on the $r(q,g)$ remaining active bits $z$. Write $\pi$ for the original product
question law.

\begin{theorem}[Grid test with public questions and masks]\label{thm:grid}
For $b,\beta\ge1$ define
\begin{align}
 \theta&=e^{-b},\quad B=16\msq+b,\quad \Kg=2^{24}\msq^2,\quad
        a=(2^{14}\Kg B)^{-1},\nonumber\\
 d_M&=\min\{B,\ 2048B\Kg\beta/M+16e^{-4B}\},
                  \qquad 1\le M\le N,\nonumber\\
 T&=-N\ln(1-\theta)+\sum_{M=1}^N d_M+\beta/a,\qquad
 \delta=2(N+1)e^{-\beta} .\label{eq:params}
\end{align}
For every family of effects $F_{g,q,z}$ we have
\begin{equation}\label{eq:gridtest}
 \begin{split}
 \sum_{g,q,z}\pi(q)2^{-r(q,g)}\sigma_g(F_{g,q,z})&\le e^{-T}\\
 \quad\Longrightarrow\quad
 \sum_{g,q,z}\rho_{g,q,z}(F_{g,q,z})&\le\delta .
 \end{split}
\end{equation}
Consequently the part with $r(q,g)\ge R_0$ satisfies \eqref{eq:test} with reference blocks
$\pi(q)\sigma_g$ and $\Ht=R_0\ln 2-T$.
\end{theorem}

The actual law given a reported mask can differ from $\pi$. The product reference
nevertheless permits summing all agreed masks without paying their number.

\begin{proof}
At each prescribed mask $g$ use \lem{lem:prefix} with $L=N$. A grid letter consists of the
original question labels and the entire reading drawn uniformly given those labels and the
mask. This law factors across grids, with $c_i=1$. The smallest positive weight is at
least $2^{-5k-2\msq}$ for the column and mixed laws, and at least $6^{-2k}2^{-2\msq}$ for
the symmetric law. Their negative logarithms are at most $16\msq$. Hence \eqref{eq:prefix}
puts each child between $e^{-B}C_p$ and $e^B C_p$. Redundant fair bits for a label can be
appended by conditional sampling since the ports see only the labels.

\paragraph{Potential and omitted masses.}
We expose the grids in uniformly random order. At depth $j$, there are $M=N-j$ grids left,
and we define
\[
 H_p=\exp\left[-N\ln(1-\theta)+\sum_{i=1}^{M}d_i\right]C_p .
\]
Define $\Psi_j$ by pairing the actual surviving prefixes with $P(H_p)$ from
\eqref{eq:potential}, summing over masks and averaging over orders and exposed questions.
At fixed exposed questions the prefix vector is $A_pB_p\xi$. Each port projects on the
same full mask and the same readings so far. Before these projections the unexposed
registers retain their coherent product state.

Replacing $P$ by $W$ gives the mass $R$. At fixed exposed indices and questions, each port
alone distinguishes masks and, given the mask, all exposed readings. Its surviving
projections are orthogonal, so omitting the other projection leaves mass at most one by
$W\le I$. This holds even when the masks depend on the full question words. Thus
\prop{prop:reconstruct} applies with $\Do=1$ and gives
\begin{equation}\label{eq:gridrec}
 \Delta^2\le4R\ln(1/R)/M .
\end{equation}

\paragraph{A single transition.}
Scale each child $C$ by the \emph{parent} scalar to obtain $J$. Then $\Ex J=H_p$ under the
comparison law and the child is $e^{-d_M}J$. Write $g_v$ for next-grid failure mass on the
true $W(H_p)^{1/2}$-weighted array. At new questions $q=(x,y)$ decode both arrays by
\prop{prop:reconstruct}, retaining the history's prescribed active set regardless of any
new mask report. The true vector already imposes that mask.

Set $L_q=U_xV_y$ including the private registers. For a controlled reading projection
$M_z^q$ conjugate back to the common starting vector,
\[
 L_q^*M_z^q u_{h,i,x,y}=(L_q^*M_z^q L_q)v_h .
\]
On Alice's full partition $V_y$ cancels, and on Bob's $U_x$ cancels. Hence each
measurement depends only on its own question even though the comparison uses both. Refine
both arrays and apply $L_q^*$ blockwise, extended by identities. The true block becomes
$L_q^*M_z^q v_{h,i,x,y}$. Unitarity and commutation with $\E$ preserve distance and
outside pairings. Thus \lem{lem:flip} applies on $v_h$.

The failure estimate of \prop{prop:reconstruct} on the conjugated projections bounds
reconstructed failure by $(\sqrt{g_v}+\Delta)^2$. In these coordinates, the true array
after refinement by Alice's reading and before deletion of failures is $w$. We apply the
same isometric enlargement to $w$ as in \lem{lem:flip}. For the resulting ideal array $u$,
\begin{align}
 \norm w^2=\norm u^2&=R,\nonumber\\
 \norm{w-u}^2
 &\le 2\Delta^2+2^{21}\msq^2(\sqrt{g_v}+\Delta)^2
 \le \Kg(g_v+\Delta^2).\label{eq:wugrid}
\end{align}
At each history and question local unitaries preserve the filtered outside marginal. The
ideal uniform string thus gives the child law times this marginal as required in
Corollary~\ref{cor:perturb}.

On passing children \eqref{eq:increment} bounds the increment. On failure only the
negative parent cost remains. After the same congruence it is at most $-I$ since $P\ge W$.
As $I+Z\ge I/2$, summing gives
\begin{equation}\label{eq:stepgrid}
 \Psi_{j+1}-\Psi_j
 \le e^{-ad_M}\big[R+\ip w{Zw}-g_v/2\big]-R .
\end{equation}
Here the $Z$ pairing uses only Alice's refinement. Bob's further refinement commutes with
the child test and preserves that pairing. Deleting failures then subtracts at least
$e^{-ad_M}/2$ per unit of failed weighted mass.

By \eqref{eq:perturb} and \eqref{eq:wugrid}, failures contribute at most $258aB\Kg g_v$.
The subtraction absorbs this term since $258aB\Kg<1/2$. When $R\ge e^{-\beta}$, the
remaining contribution divided by $R$ is at most
\[
 4\cdot258aB\Kg\beta/M+12a e^{-4B}.
\]
By $1+x\le e^x$ this gives a nonpositive increment for the second choice in the minimum
defining $d_M$. If $d_M=B$, the child operator is at most the parent, so monotonicity
alone suffices. When $R<e^{-\beta}$, \eqref{eq:stepgrid} and $\norm Z\le2aB$ give an
increase at most $e^{-\beta}$. We incur this error only once per depth, since the
potential already averages over the order.

\paragraph{Root and leaves.}
At the root we use $P(H)\le H^a$ and apply scalar Jensen's inequality to the spectral
measures across all masks, placing any missing mass at zero. Under the premise of
\eqref{eq:gridtest},
\[
 \Psi_0\le
   \big[e^{T-\beta/a}(e^{-T}+\epsilon)\big]^a.
\]
At each leaf the term with no replacements ensures $H_p\ge F$. By monotonicity and
$P(F)\ge F/2$ for effects, the leaf potential is at least half the actual tested mass.
Summing the increments and letting $\epsilon$ decrease to zero proves \eqref{eq:gridtest}.
For $r\ge R_0$ we set the tests to zero off this event and use $2^{-r}\le2^{-R_0}$ in the
premise. Padding is injective on legitimate words for fixed $g,q$.
\end{proof}

\subsection{A logarithmic choice of grid area}

For the symmetric experiment we choose
\begin{equation}\label{eq:slow}
 k=\ceil{\sqrt{\ln(N+2)}},\qquad n=Nk^2,\qquad
 b=\beta=16\ln(n+2).
\end{equation}
Then $\msq=O(\ln n)$, $\Kg=O(\ln^2 n)$, $B=O(\ln n)$ and $\beta/a=O(\ln^4 n)$. Without
using the cap in $d_M$,
\begin{align*}
 T&\le 2Ne^{-b}+2048B\Kg\beta(1+\ln N)
          +16Ne^{-4B}+\beta/a\\
  &=O(\ln^5 n)=o(\sqrt n),\qquad
 \delta=O(n^{-15}).
\end{align*}
The question cost is sublinear whenever $k\to\infty$. For other grid sizes,
$b=\beta=\ln^2(n+2)$ gives $T=O((\msq+\ln^2(n+2))\msq^2\ln^3(n+2)+1)$ and error decreasing
faster than any inverse polynomial.

\section{Gaussian dispersion for the symmetric six-line game}\label{sec:gauss}

We study the symmetric game with \eqref{eq:slow}. For fixed $0<\lambda\le1$ we set
$a_0=\floor{\lambda n}$. The protocol requires equal masks of size at least $a_0$. In the
calibrated honest experiment, exactly $a_0$ positions, anywhere in the grids, are active.
Both devices know these positions, which are fixed in advance. They use independent ideal
line measurements there and deterministic defaults elsewhere. Larger agreed masks also
pass on exact agreement.

\begin{theorem}[Sharp gross length for the symmetric game]\label{thm:gauss}
For each real $z$ set
\begin{equation}\label{eq:gausslen}
 \ell=\max\{0,\floor{5a_0/6+z\sqrt n}\}.
\end{equation}
Require attainment with probability $1-o(1)$ at the calibrated honest experiment. The
sharp limiting worst-case error is
\begin{equation}\label{eq:gausslim}
 \Phi\left(\frac z{\sqrt{17\lambda/36}}\right)
\end{equation}
in both of the following comparisons.
\begin{enumerate}
\item For key distribution both questions and masks are
disclosed. The laboratories may use all answers, independent private tapes and arbitrary
authenticated public discussion.
\item For expansion the controller uses the shared readings
and public data, including the entire random tape, as the inputs to output generation. The
other answer symbols supply no additional private input. The length in \eqref{eq:gausslen}
is gross. The achieving protocol uses $s_n=o(n)$ public bits as given in \eqref{eq:tape}.
\end{enumerate}
Soundness includes arbitrary mask selection by the devices. For the fixed honest
comparison the limit is independent of the placement of its $a_0$ active cells.
\end{theorem}

The conditional mean at either port is constant under uniform labels. \secname{sec:mixed}
shows how changing the law can change the target.

\subsection{Mean and variance under label reuse}

For a single active cell, conditional on either one of its labels, the shared-bit count
$r_i$ has law
\begin{equation}\label{eq:law}
 \Prob(r_i=1)=1/2,\quad
 \Prob(r_i=2)=1/6,\quad
 \Prob(r_i=0)=1/3 .
\end{equation}
The first two moments are $5/6,7/6$, giving variance $17/36$. Distinct cells share at most
one label. Conditional on it their other labels are independent, and the means are
constant. Thus all cross covariances vanish and for each fixed mask $g$ of size $a_g$,
\begin{equation}\label{eq:countmean}
 \Ex r(q,g)=5a_g/6,\qquad \Var r(q,g)=17a_g/36 .
\end{equation}
Joint independence need not hold since a rectangle uses just four labels.

For independent full words with laws $\pi_A,\pi_B$ let $K(x,y)$ act from $L^2(\pi_B)$ to
$L^2(\pi_A)$ by $(Kf)(x)=\Ex_y K(x,y) f(y)$.

\begin{lemma}[Mask selection]\label{lem:kernel}
For a family of eligible masks $\mathcal G$ let $L_g(x,y)$ be indicator kernels and
$p_g=\Ex L_g$. Then
\begin{align}
 &\Prob\{\text{equal masks }g\in\mathcal G,\ L_g=1\}\nonumber\\
 &\hspace{2em}\le \max_{g\in\mathcal G} p_g+
             \max_{g\in\mathcal G}\norm{L_g-p_g}_{\op} .\label{eq:kernel}
\end{align}
For $K=L_g-p_g$ the fourth power of its operator norm is bounded by
\begin{equation}\label{eq:four}
 \Ex K(x,y)K(x',y)K(x',y')K(x,y')
\end{equation}
with independent copies of the two words.
\end{lemma}
\begin{proof}
We write the mask projections as $A_g^x,B_g^y$. At a given question pair the probability
that both ports report the mask is $\ip{A_g^x\xi}{B_g^y\xi}$. Hence the constant terms in
the kernels contribute at most $\max p_g$. The sum of the remaining pairings is bounded by
the largest centered operator norm times
\[
 \left(\sum_g\Ex_x\norm{A_g^x\xi}^2\right)^{1/2}
 \left(\sum_g\Ex_y\norm{B_g^y\xi}^2\right)^{1/2}\le1 .
\]
Expansion in an orthonormal basis gives the same operator norm for Hilbert-valued
functions. For the second claim we expand the finite-dimensional trace $\tr((KK^*)^2)$,
the sum of the fourth powers of the singular values.
\end{proof}

\paragraph{Four-copy limit.}\label{par:fourclt}
Consider a fixed mask and a sum of uniformly bounded cell functions centered conditional
on either label, divided by $\sqrt n$. Suppose grids are independent, row and column
labels independent, $\msq=o(\sqrt n)$, and the scaled variance tends to $V>0$. Form the
four copies in \eqref{eq:four}. Any two distinct summands across these sums share at most
one label, counting copy indices, even at the same cell. Conditioning on that label gives
zero covariance. The covariance matrix thus tends to $V I_4$. For any fixed linear
combination the independent grid terms are bounded by $O(\msq/\sqrt n)=o(1)$. Their third
absolute moments sum to at most this bound times the total variance. Taylor expansion of
each characteristic function therefore gives a product tending to $\exp(-t^2 V\|a\|^2/2)$
for coefficient vector $a$ (the largest term variance also tends to zero). This proves
joint convergence to independent normals. For a convergent finite threshold the four
indicators converge jointly since boundary hyperplanes have zero limiting mass. Their
centered product has expectation tending to zero, so \eqref{eq:four} controls the centered
kernel norm.

\begin{lemma}[Uniform lower tail]\label{lem:tail}
Put $v=\ceil{n^{5/12}}$ and $L_g=\ind_{\{r(q,g)<\ell+3v\}}$. Under the original uniform
label law,
\begin{align*}
 \limsup_n\max_{a_g\ge a_0}p_g
     &\le\Phi(z/\sqrt{17\lambda/36}),\\
 \max_{a_g\ge a_0}\norm{L_g-p_g}_{\op}&\longrightarrow0 .
\end{align*}
\end{lemma}
\begin{proof}
Use the four-copy limit with $r_i-5/6$ on active cells. By \eqref{eq:law} either
conditional mean vanishes, and the covariance matrix is $(17a_g/(36n))I_4$ by
\eqref{eq:countmean}. Every sequence of eligible masks admits a subsequence along which
$(a_g-a_0)/\sqrt n$ has a limit $t\in[0,\infty]$. For finite $t$ we have
$a_g/n\to\lambda$. The centered threshold tends to $z-5t/6$, since $v=o(\sqrt n)$. The
one-dimensional limit gives $p_g\to\Phi((z-5t/6)/\sqrt{17\lambda/36})$ and the four-copy
limit gives $\norm{L_g-p_g}_{\op}\to0$. For $t=\infty$, Chebyshev gives $p_g\to0$ and
$\norm{L_g-p_g}_{\op}\le\norm{L_g-p_g}_{\rm HS} \le\sqrt{p_g}$. Applying these conclusions
to maximizing sequences for the two quantities separately proves uniformity.
\end{proof}

Thus \lem{lem:kernel} bounds one joint event, even if each port uses all its labels and
outcomes to select the mask.

\subsection{Attaining the bound}

After disclosure check mask equality and size. The laboratories test readings padded to
$2n$ slots with a fresh uniform $v$-row binary matrix. Alice sends her tag and Bob
publishes the comparison bit. The controller compares directly. Abort on failure. On
passage return a fixed $\ell$-bit string if $r<\ell+3v$, preserving honest attainment at
the cost of this branch's full mass. Otherwise extract $\ell$ bits.

Let $L_{\rm low}$ denote the right side of \eqref{eq:kernel} for \lem{lem:tail}, and
$\Delta_6$ the joint question variation (zero for exact sampling). Use
$H_*=(\ell+3v)\ln2-T$ from \thm{thm:grid}. The key protocol spends $2nv$ public bits on
verification and $2n\ell$ on a fresh extraction matrix on high-count passage. A false
match costs $2^{-v}$. On true agreement the flag is fixed and only $v$ tag bits count. The
controller uses $n_0=2n$, $r_h=\ceil{\bits^2(2n+2)}$, $d=2r_h$, $C=\ceil{n^{2/3}}$, where
$\bits^2 x=(\bits x)^2$. By \eqref{eq:total},
\begin{equation}\label{eq:griderrors}
 \begin{aligned}
 e_{\rm key}&\le2\Delta_6+L_{\rm low}+2^{-v}+\delta
                  +\exp((T-2v\ln2)/2),\\
 e_{\rm exp}&\le2\Delta_6+L_{\rm low}+\Et(\ell,0;H_*,\delta).
 \end{aligned}
\end{equation}
Indeed $w\le\ell+O(n^{1/3})=\ell+o(v)$, $T=o(v)$, and both $\ell^2 n_0 2^{-r_h}$ and
$\delta$ vanish. Thus only $L_{\rm low}$ can persist, with coefficient one. Exact honest
readings with sufficient agreed activity always pass.

\paragraph{Paying for the questions.}
We approximate the uniform law on six labels by a deterministic map of fair bits. For each
port we draw
\[
 b_Q=\ceil{Nk\bits 6}+\ceil{\bits^2(n+2)}
\]
bits, reduce the resulting uniform integer modulo $6^{Nk}$, and write the residue in base
six. Each word probability differs from uniform by at most $2^{-b_Q}$. The total variation
for both words together is $\Delta_6\le2^{-\ceil{\bits^2(n+2)}}$. Under either law, given
a word append a uniform representative among its preimages. The devices see only labels,
so \eqref{eq:total} applies even with every tape bit public. For expansion
\begin{equation}\label{eq:tape}
 s_n=2b_Q+Cd^2
   =O\big(n/k+n^{2/3}\bits^4(n+2)\big)=o(n).
\end{equation}
The devices supply the masks. The protocol uses no extra controller randomness to
designate active positions.

\subsection{Matching lower bounds on error}

At any fixed honest mask of size $a_0$, \lem{lem:pauli} gives information density
$\imath=r(q,g)$ for the full answers. Inactive defaults contribute zero. Include
questions, representatives and mask in the initial public data. Take $u\to\infty$,
$u=o(\sqrt n)$. By \lem{lem:interactive} the key error is at least $\Prob\{r\le\ell-u\}$
less nonattainment and $2\cdot2^{-u/2}$. The normal limit of \lem{lem:tail} at $a_g=a_0$
gives \eqref{eq:gausslim}, also under vanishing question variation.

For expansion fix questions, mask and entire tape. At each accepted record the output has
support at most $2^r$ from the common reading. On attainment and $r\le\ell-u$ test that
support after truncating longer outputs to $\ell$ while keeping the public length. This
gives at least $1-2^{-u}$ times the mass there, hence the same limit. The benchmark is
itself admissible, completing \thm{thm:gauss}. The two unshared bits in an
opposite-orientation answer pair lie outside this controller comparison.

For a fixed cap $\eps\in(0,1)$, continuity and strict increase of $\Phi$ give
\eqref{eq:headline} by taking successively closer offsets from below on sufficiently late
blocks. The converse excludes any larger limiting coefficient, also along subsequences. At
$z=0$ the limiting error is $1/2$. For this implementation subtract \eqref{eq:tape} from
\eqref{eq:headline} to get net length. Already $2Nk\bits 6/\sqrt n\to\infty$. At vanishing
error one can take $\ell=\floor{5a_0/6-n^{3/4}}$ and abort on low counts. Chebyshev bounds
the low probability at any fixed eligible mask by $O(n^{-1/2})$. The centered kernel norm
is then $O(n^{-1/4})$ by the Hilbert--Schmidt bound, giving vanishing failure and error.

\subsection{How the activity model changes dispersion}\label{sec:mixed}

For comparison we return to the mixed game with $k=1$. We write $p=(1/2,1/4,1/4)$ and
denote the count in one active cell by $r(x,y)$. Its probabilities for counts $1,2,0$ are
$1/2,3/16,5/16$. In particular it has mean $7/8$ and second moment $5/4$. We compare two
flag rules for this law alone, with $0<\lambda\le1$. In both experiments the questions and
both full mask reports become public after collection. The laboratories may use all
answers and authenticated public discussion.

\begin{proposition}\label{prop:mixed}
In the external experiment a trusted source supplies the public mask to both ports before
play, independently of the questions and preparation. Its entries are independent
Bernoulli$(\lambda)$ flags. Require both reports to match it. At length $\floor{7\lambda
n/8+z\sqrt n}$ the sharp all-answer key error is $\Phi(z/\sqrt{V_{\mathrm{ext}}})$, where
\[
 V_{\mathrm{ext}}=5\lambda/4-(7\lambda/8)^2 .
\]
With internally generated masks require equality and $|a_g-\lambda n|\le n^{3/4}$. Set
\begin{align*}
 A(x)&=1/2+p_x,\\
 B(y)&=\begin{cases}1&\text{for a column},\\
                    2p_j&\text{for row }j,\end{cases}\\
 D(x,y)&=r(x,y)-A(x)-B(y)+7/8 .
\end{align*}
At the public length
\[
 \ell_g=\max\left\{0,\left\lfloor\sum_{i\ \mathrm{active}}
       [A(x_i)+B(y_i)-7/8]+z\sqrt n\right\rfloor\right\}
\]
the sharp all-answer key error is $\Phi(z/\sqrt{27\lambda/64})$. Both comparisons require
attainment tending to one on the following honest sources. Externally, both ports report
the supplied mask. Internally, common independent Bernoulli$(\lambda)$ flags are part of
the preparation, independent of the questions, and both ports report them. Conditional on
the flags use independent ideal measurements on active cells and deterministic legal
defaults at both ports on inactive cells. For internal flags with $0<\lambda<1$, at fixed
length $7\lambda n/8+O(\sqrt n)$ this requirement instead forces limiting worst-case error
one.
\end{proposition}
\begin{proof}
For external flags we condition on the supplied mask, apply \thm{thm:grid} to the
corresponding strategy and then average. Before any comparison, the count is a sum of
independent variables whose first two moments are those above times $\lambda$. Use the key
bound in \eqref{eq:griderrors} with $v=\ceil{n^{1/4}}$, $b=\beta=16\ln(n+2)$, exact dyadic
questions and the unconditional low-count probability after averaging over flags. The
central limit theorem gives the stated external tail. On either honest source the inactive
answers are fixed given the public data and contribute zero information density. Thus
$\imath=r$ for all answers by \lem{lem:pauli}, so \eqref{eq:interactive} gives equality.
At $\lambda=1$ the variance is $31/64$.

For internal flags, $A,B$ are the two conditional means. Hence $D$ has zero conditional
means at both ports. Direct averaging gives $\Var A=1/64$, $\Var B=3/64$ and $\Ex
D^2=31/64-1/64-3/64=27/64$. For eligible masks the maximum with zero in $\ell_g$ is
eventually inactive since each credit is at least $3/8$. The low-count event implies
$\sum_{i\ \mathrm{active}}D(x_i,y_i)<z\sqrt n+3v$. Apply the four-copy limit of
\secname{sec:gauss} with $D(x,y)$, $\msq=1$ and $a_g/n\to\lambda$ along every eligible
mask sequence. The scaled variance tends to $27\lambda/64$. The envelope event above thus
has limiting probability $\Phi(z/\sqrt{27\lambda/64})$ and vanishing centered kernel norm
uniformly. Apply \eqref{eq:kernel} once to this event. On high counts use
\eqref{eq:griderrors} separately for each of $O(n)$ public lengths, summing only the
matrix errors $\delta+\exp((T-2v\ln2)/2)$, whose sum vanishes. The common false-tag bound
is $2^{-v}$. Under honest internal flags the size guard holds with probability tending to
one by Chebyshev. The independent flagged residuals have variance $27\lambda/64$ per cell,
hence the same normal limit. Conditional on flags and questions, $\imath=r$ gives the
matching lower bound in \eqref{eq:interactive} with $u=n^{1/4}$.

Finally for $0<\lambda<1$ change the internal honest flag probability to
$\lambda-B_0/\sqrt n$ for fixed $B_0>0$. The likelihood ratio relative to the benchmark
has second moment
\[
 \left(1+\frac{B_0^2}{n\lambda(1-\lambda)}\right)^n=O_{B_0}(1).
\]
By Cauchy--Schwarz, the failure probability still tends to zero. The mean count drops by
$7B_0\sqrt n/8$ and the variance stays $O(n)$. We apply \eqref{eq:interactive} with
$u=n^{1/4}$. As we then let $B_0$ increase, Chebyshev's inequality forces the limiting
error to one.
\end{proof}

\section{Unflagged errors on square grids}\label{sec:noise}

In the column game we cover unflagged errors by sets of ignored positions.

\begin{lemma}[Cover by ignored positions]\label{lem:cover}
Require at least $r_{\min}$ agreed active cells and at most $b_0$ unequal active
intersections, $0\le b_0\le r_{\min}$. The full padded Alice word on this event has the
test bound \eqref{eq:test}, with the reference of \thm{thm:grid} and
\begin{equation}\label{eq:cover}
 \Ht=(r_{\min}-b_0)\ln2-T,\qquad
 \delta'=\binom{n}{b_0}2^{b_0}\delta .
\end{equation}
\end{lemma}
\begin{proof}
Fix a set $S$ of $b_0$ positions to ignore in \thm{thm:grid}. At each mask and question
record group full words by their restriction. Average the effects in each class. The
summed reference budget cannot increase by positivity. At least $r_{\min}-b_0$ bits
remain, and each original effect is bounded by its class average times the class size, at
most $2^{b_0}$. This proves the bound when all errors lie in $S$. Pad any error set to
size $b_0$, allowing inactive cells. Positivity gives the sum over all such $S$ with
unchanged mask reference, including $b_0=0$ and $b_0=r_{\min}$.
\end{proof}

\begin{lemma}[Syndrome and fresh verification]\label{lem:syndrome}
Let $V\ge1$ bound the size of Bob's fixed list and let $v\ge1$ be an integer. Alice sends
a syndrome using a uniform public binary matrix with $s_1=\ceil{\bits V}+v$ rows. Bob
fixes the unique match or records failure. Only then draw an independent uniform public
$v$-row matrix for Alice's tag. Bob accepts exactly for a unique match with equal tag.
Losing a true list member and accepting a wrong candidate each cost at most $2^{-v}$ in
probability. Correct passage restricts Alice's word to the list, with payload $s_1+v$ at
fixed matrices. For binary balls,
\begin{equation}\label{eq:ball}
 \sum_{i=0}^b\binom ni\le2^{nh_2(b/n)},\qquad 0\le b\le n/2.
\end{equation}
\end{lemma}
\begin{proof}
To prove this, we assign each word the Bernoulli$(b/n)$ product mass of its difference
from the center. Every word in the ball has mass at least $2^{-nh_2(b/n)}$, even when the
radius is zero. Each competing word collides with probability $2^{-s_1}$ by the
nonzero-difference calculation of \lem{lem:hash}. Sum over the list. For a fixed wrong
candidate the fresh tag collides with probability $2^{-v}$ independently of prior data.
The pass flag is fixed on the retained piece, giving the stated alphabet bound.
\end{proof}

Put $H_b=(r_{\min}-b_0)\ln2-T$ and $\delta_b=\min\{1,\delta'\}$ in \eqref{eq:cover}. With
$b_0\le n/2$ and $V=2^{nh_2(b_0/n)}$, the random-syndrome protocol followed by a fresh
extraction matrix has
\[
 e_{\rm key}\le 2^{-v}+
 \Em(\ell,\ceil{nh_2(b_0/n)}+2v;H_b,\delta_b).
\]
Correct passage restricts \lem{lem:cover} positively. Competing syndromes enter honest
failure.

\subsection{Explicit positive noise at side 64}

\begin{theorem}[A fixed uncoded grid]\label{thm:64}
In the all-active biased column game with $k=64$ and $n=4096N$, DIQKD can produce
$\floor{n/16}$ secret bits with vanishing error. Every record with Hamming distance at
most $\floor{2^{-192}n}$ between the two intersection words is correctly reconciled and
accepted. For independent honest errors of mean bounded strictly below $2^{-192}$,
attainment tends to one. The corresponding controller protocol has gross length
$\floor{n/8}$ and question cost $n/16$ plus a public extraction tape of length $O(\ln^2
n)$.
\end{theorem}
\begin{proof}
We apply \thm{thm:grid} directly with $b=16$, $\rho=2^{-160}$, $\beta=\rho N$,
$\eta=2^{-192}$ and $b_0=\floor{\eta n}$. Require $N\ge2^{160}$ so $\beta\ge1$. Here
$\msq=4096$, $B=65552$ and $\Kg=2^{48}$. We split the sum of $d_M$ at
$\ceil{\sqrt\rho\,N}$ and use the cap on the first part. Then \eqref{eq:params} gives
\begin{equation}\label{eq:fixedloss}
 \begin{split}
 \frac{T}{N}
 &\le -\ln(1-e^{-b})+B(\sqrt\rho+1/N)\\
 &\quad+2048B\Kg\sqrt\rho+16e^{-4B}+\rho/a .
 \end{split}
\end{equation}
On the remaining part we have $\beta/M\le\sqrt\rho$. With $\sqrt\rho=2^{-80}$,
$1/N\le2^{-80}$ and $e^{-16}<2^{-22}$, the right side is bounded by
\[
 2^{-21}+2B\,2^{-80}+2048B\Kg\,2^{-80}
      +16\cdot2^{-100}+2^{-160}2^{14}\Kg B .
\]
Dividing by $4096$ gives $T/n<7.632\cdot10^{-6}<10^{-3}$. Also
\[
 \msq(\ln2)[h_2(\eta)+\eta]/\rho<0.000129<1/2
\]
by the rational entropy bounds in \secname{sec:key}. The weaker $1/2$ bound also follows
from $h_2(x)\le x\bits(e/x)$ since $-(1-x)\ln(1-x)\le x$. Thus \eqref{eq:cover} gives
$\delta'\le2(N+1)e^{-\rho N/2}$ and $H_b\ge(3n/16)\ln2$ at $r_{\min}=n$.

For reconciliation we fix once and for all a binary matrix with $s=\ceil{n/64}$ rows whose
kernel contains no nonzero word of weight at most $2b_0$. For a uniform matrix the
expected number of such words is at most
\[
 2^{-s}\sum_{i\le2b_0}\binom ni
      \le 2^{-s+nh_2(2^{-191})}<1 .
\]
Thus we can choose the matrix deterministically, by enumeration if needed. Alice sends the
syndrome of her word $W$. Bob searches within radius $b_0$ of his word. The difference of
two distinct matches would be a forbidden kernel word. Thus every word within the radius
is recovered uniquely. If Bob finds no match, he records failure and waits for the
verification value.

After Bob has fixed the candidate, Alice chooses a uniform $u$ in the field of $2^{r_v}$
elements, with $r_v=\ceil{3\bits(n+1)}$, and sends $u$ and the evaluation $\sum_{i=1}^n
W_i u^{i-1}$. Bob publishes a pass bit for a matching candidate and otherwise aborts. A
wrong candidate passes with probability at most $n2^{-r_v}$ by root counting. Within the
radius, passage is certain and $u$ is independent. For fixed $u$ the syndrome and
evaluation cost $s+r_v$ bits. On passage the laboratories publish a fresh extraction tape.
A controller instead checks the distance directly. Take $n_0=n$, $C=4$ and
$r_h=\ceil{8\bits(n+1)}$ in \eqref{eq:budgets}. Then
\begin{equation}\label{eq:noiseerrors}
\begin{aligned}
 e_{\rm key}&\le n2^{-r_v}+\Et(\floor{n/16},s+r_v;H_b,\delta_b),\\
 e_{\rm exp}&\le\Et(\floor{n/8},0;H_b,\delta_b).
\end{aligned}
\end{equation}
Indeed the messages are deterministic given $u,W$ and the matrix. For key the exponent
left in bits is at least $3n/16-\ceil{n/64}-r_v-4\floor{n/16}/3\ge n/16$ eventually. For
expansion $w\le n/6<3n/16$. Thus both errors vanish. The controller pays $4Nk=n/16$
question bits and $O(\ln^2 n)$ extraction bits. Hoeffding gives attainment under the
independent honest error assumption.
\end{proof}

\subsection{Other growth and noise regimes}

First, take $k=\ceil{\ln(N+2)}$, $b=\ln^2(n+2)$ and $r_{\min}=\floor{\lambda n}$ for fixed
$\lambda>0$ at most one. For either $b_0=0$ or $b_0=\floor{n/\ln^{12}(n+2)}$ we set
$\beta=b+3b_0\ln(n+2)$. Since $\msq=O(\ln^2 n)$, $B=O(\ln^2 n)$ and $\Kg=O(\ln^4 n)$, the
harmonic sum in \eqref{eq:params} gives
\[
 T=O(\ln^9(n+2)+n/\ln^4(n+2)).
\]
The cover costs at most $(2n)^{b_0}$, so $\delta'$ decreases faster than any inverse
polynomial. With $C=\ceil{\bits(n+2)}$, $r_h=\ceil{\bits^2(n+2)}$ and
$\ell=\floor{r_{\min}-4n/C}$ the table length is at most $(1+2/C)\ell$ for large $n$. Thus
$H_b-w\ln2$ grows at least as a positive constant times $n/C$. Equation \eqref{eq:short}
gives vanishing error with total tape $4Nk+C(2r_h)^2=o(n)$. The net rate tends to
$\lambda$. The unflagged error fraction here tends to zero.

Second, for fixed $k\ge32$ we take $b_0=\floor{\eta n}$ and allow no erasures. For any
positive target loss per cell, however small, we first choose $b$ large and then $\rho$
small in \eqref{eq:fixedloss}. With $\beta=\rho N$ we take $\eta>0$ small enough that
$\msq\ln2\,[h_2(\eta)+\eta]<\rho/2$. Then $\delta'$ vanishes exponentially. With $C$
increasing logarithmically, gross expansion and key rates can be made arbitrarily close to
one as the allowed noise decreases. The key protocol uses the random syndrome above and an
arbitrarily small fixed positive fraction of tag rows. The question cost for expansion is
$4/k$ per cell. For example, $k=32$, $b=16$, $\rho=2^{-160}$ and $\eta=2^{-200}$ give
$\Kg=2^{44}$, $B=16400$, $T/n<4.778\cdot10^{-7}$ and
$\msq\ln2\,[h_2(\eta)+\eta]/\rho<1.307\cdot10^{-7}$. For example $v=\ceil{n/100}$ in
\lem{lem:syndrome} leaves both gross lengths $\floor{0.9n}$ feasible.

At a fixed error fraction the log cover cost in \eqref{eq:cover} is linear, and one error
can invalidate a whole grid. Appendix~\ref{sec:coding} treats physical faults at different
locations.

\section{CHSH privacy against question-dependent tests}\label{sec:chsh}

We return to two settings and one bit at each port. With independent uniform questions
$x,y$ and answers $u,z$, we write
\[
 s=4(-1)^{u+z+xy},\qquad S=\Ex s,\qquad
 Q=\Prob(u\ne z\mid 00).
\]
Our raw bit is Alice's bit at $00$. We use the functions
\begin{align}
 F(c)&=1-h_2((1+c)/2),\quad 0\le c\le1,\nonumber\\
 f(S)&=F\big(\sqrt{S^2/4-1}\big),\qquad 2\le S\le2\sqrt2,\label{eq:privacy}\\
 g(S)&=F\big((S-2+\sqrt{S^2-4})/2\big),
                  \qquad 2\le S\le5/2.\nonumber
\end{align}
Here $g$ denotes the aligned privacy curve. For either $h=f$ or $h=g$, we use the tangent
at an interior point $S_0$ to define
\begin{equation}\label{eq:affine}
 G_0=(\ln2)h(S_0),\quad L=(\ln2)h'(S_0),\quad
 l(s)=\frac{G_0+L(s-S_0)}4 .
\end{equation}
We may replace the score by $s'=s+b_{xy}$ for any fixed question-dependent shifts of
uniform mean zero. This freedom will allow us to reduce the sampling variance.

\begin{lemma}[One-play logarithmic inequality]\label{lem:log}
Let $d$ take five values, the two $00$ letters carrying Alice's bit and the other three
question pairs without a bit. For positive boundedly invertible outside tests $J_d$ set
$J=\sum_d J_d/4$. Under any legal play, with $\phit=\Prob(00,u\ne z)$,
\begin{equation}\label{eq:log}
 \Ex[\ln J_d-\ln J+l(s')I]\le \Kl\sqrt{\phit},
 \qquad \Kl=\begin{cases}0&h=f,\\6L&h=g.\end{cases}
\end{equation}
The expectation pairs each operator with the actual outside functional of the question and
answer record.
\end{lemma}
\begin{proof}
\emph{Two-vector claim.} If the conditional $00$ outside pieces admit vector
representatives $u_0,u_1$ of total squared norm one with $\ip{u_0}{u_1}=c/2\ge0$, then
$\Ex[\ln J_d-\ln J]\le-(\ln2)F(c)/4$. To prove this, in a doubled space set
$e_0=(u_0,u_1)$, $e_1=(u_1,u_0)$ and $R=(\rank{e_0}+\rank{e_1})/2$. We double the tests,
keeping the given bit order on the first copy and reversing it on the second. The nonkey
tests are identical on both copies. We write $\widetilde J_d$ for the doubled tests. The
two key letters have matrices $R_d=\rank{e_i}/8$ and the other letters have $R_d=R/4$.
Their sum is $R$. The pairings reproduce the original expectations because the
unconditioned outside state is independent of the questions.

For finite-dimensional tests we set $D_d=\widetilde J_d/4$. The log-sum inequality gives
\[
 \sum_d\tr R_d(\ln R_d-\ln D_d)
   \ge\tr R\left(\ln R-\ln\sum_dD_d\right).
\]
This follows by normalizing both total traces and applying monotonicity of relative
entropy under erasure of the classical label. The eigenvalues of $R$ on its support are
$(1\pm c)/2$, with any zero omitted. Hence
\[
 \sum_d\tr R_d\ln R_d-\tr R\ln R+\ln4
    =-\tfrac14(\ln2)F(c).
\]
This is an upper bound on the expected log difference in \eqref{eq:log}. For general tests
compress to the span of $e_0,e_1$ and their images under words of length at most $j$ in
the doubled tests. Pairings of polynomials of degree at most $j$ are unchanged, including
for the parent. All spectra remain in a common compact subinterval of $(0,\infty)$.
Uniform approximation of $\ln$ proves the claim for these pairings without compressing the
physical strategy.

\paragraph{Two reflections at each port.}
We denote the projective answer reflections by $Z,A_1$ and $Z',B_1$. The half
anticommutator $(ZA_1+A_1Z)/2$ is central in the algebra generated by Alice's pair, and
likewise at Bob's port. Both central contractions commute with the opposite port and the
outside. We partition each spectrum into its endpoints and arbitrarily fine interior
intervals. The joint projections decompose all relevant pairings into mixtures. At an
endpoint one pair agrees up to sign, so $S\le2$ and orthogonal copies give $c=0$.

In the interior we subtract the central coefficient times the first reflection from the
second. The square of the difference is one minus the squared central coefficient and has
full support here. Taking the sign of the difference at each port gives reflections $X,X'$
anticommuting with $Z,Z'$ respectively. Freezing the coefficients on a cell gives
\[
 A_1=d Z+\sqrt{1-d^2}X,\qquad
 B_1=e Z'+\sqrt{1-e^2}X'
\]
up to operator norm errors tending uniformly to zero with the partition mesh, by
continuity of the scalar functions. We work on each normalized cell and take the limit
afterwards.

For any Bob reflection $V$ in the generated algebra, we can use $c=|\ip{\psi}{XV\psi}|$.
Indeed, $XV$ exchanges the $Z$ sectors, so its cross pairing between $\psi_0,\psi_1$ has
modulus at least $c/2$. Multiplying $XV$ by a scalar of suitable phase and modulus at most
one gives a contraction $T$ with $\ip{\psi_0}{T\psi_1}=c/2$. We can therefore use the
representatives
\[
 (\psi_0,0),\qquad (T\psi_1,(I-T^*T)^{1/2}\psi_1).
\]
They preserve both outside functionals since $T$ commutes with the outside.

\paragraph{The ordinary curve.}
After freezing, Bob's sum and difference take the form $Z'+B_1=2\cos t\,U$, $Z'-B_1=2\sin
t\,V$ for anticommuting reflections $U,V$. We now write $z,x$ for the real vectors of
correlations of $Z,X$ with $(U,V)$. Every real unit combination of $U,V$ is a reflection.
Thus $\norm z\le1$, and the maximizing combination gives the overlap parameter $c=\norm
x$. The CHSH expression satisfies
\[
 \frac S2=\cos t\,z_1+
      \sin t\big(d z_2+\sqrt{1-d^2}x_2\big)
   \le\sqrt{z_1^2+z_2^2+x_2^2}\le\sqrt{1+c^2}.
\]

\paragraph{The aligned curve.}
On this cell we set $q=\Prob(u\ne z\mid00)$ and take $c=|\ip{\psi}{XX'\psi}|$. Then
$\norm{(Z-Z')\psi}=2\sqrt q$ and $\ip{\psi}{ZZ'\psi}=1-2q$. Each mixed correlation of a
$Z$ with the opposite $X$ has modulus at most $2\sqrt q$, by switching the $Z$ to the
other port and using anticommutation in the real part. Expanding the four terms gives
\begin{align*}
 S&\le1+d+e-de+c\sqrt{1-d^2}\sqrt{1-e^2}+12\sqrt q\\
  &\le 2+c^2/(1+c)+12\sqrt q .
\end{align*}
For the first inequality, the coefficient of $ZZ'$ has modulus at most two, as does each
of the two mixed coefficients. For the second, we set $v=\sqrt{(1-d)(1-e)}$.
Cauchy--Schwarz gives $\sqrt{(1+d)(1+e)}\le2-v$. Maximizing $2-v^2+cv(2-v)$ gives the
claimed bound.

\paragraph{A common tangent bound.}
Both curves in \eqref{eq:privacy} are increasing and convex. Indeed
\[
 \frac{\dif}{\dif y}\big[(\ln2)F(\sqrt y)\big]
       =\frac12\int_0^1\frac{\dif u}{1-yu^2}.
\]
The argument $y=S^2/4-1$ is convex. For the other curve the inverse relation is
$S=2+c^2/(1+c)$, with $\dif(c^2)/\dif S=2(1+c)^2/(2+c)$ increasing in $c$. We evaluate the
supporting tangent at the corresponding bound $2\sqrt{1+c^2}$ or $2+c^2/(1+c)$. In the
aligned case the extra term is $12L\sqrt q/4$. We average over cells using Jensen's
inequality and $\Ex q=4\phit$, then let the mesh tend to zero. The question shift has mean
zero on every legal starting state. This proves \eqref{eq:log}.
\end{proof}

\section{A tilted test on a random part of the word}\label{sec:tilt}

We partition the indices of $n=D\mgr$ independent uniform question pairs into $\mgr$ fixed
groups of size $D$. After collection we choose one candidate uniformly and independently
in each group. We write $I$ for the selected set, $S_I$ for the candidate mean of $s'$ and
$W$ for the string of Alice's candidate $00$ bits in index order. Only for the proof we
retain the choices and candidate questions and average out unused questions. The reduced
reference is the product of this public law and the initial outside state. The protocol in
\secname{sec:key} publishes both words before selection.

For $h=f$ retain $S_I\ge s_0$. For $h=g$ also require exact agreement on candidate $00$
bits. The cutoff $s_0$ may differ from the tangent point $S_0$ in \eqref{eq:affine}.

\begin{theorem}[Tilted word estimate]\label{thm:tilt}
Choose $\theta\in(0,1)$, $\beta\ge1$, $a\in(0,1)$, and set
\begin{align*}
 b&=\max\{\ln(4D),\ln(5/(4\theta))\},\\
 A_0&=\max |l(s')|,\qquad B=1+b+A_0,\\
 \Ut&=\ln2+a\mgr\big(\ln(5/4)+A_0\big)+\ind_{\{h=f\}}\mgr\ln2,\\
 d_j&=2\sqrt{(\Ut+\beta)/(Dj)},\qquad 1\le j\le \mgr,\\
 p_j&=(2B+\Kl)d_j+a(2eB^2+\Kl^2),\qquad P=\sum_{j=1}^{\mgr} p_j .
\end{align*}
Use the constant $\Kl$ of \lem{lem:log}. If $aB\le1/2$ and $\Ht\ge0$, the retained array
has the reduced test bound \eqref{eq:test} with
\begin{equation}\label{eq:tilt}
 \Ht=\mgr l(s_0)+\mgr\ln(1-\theta)-P-2\beta/a,\quad
 \delta=(1+3\mgr)e^{-\beta}.
\end{equation}
\end{theorem}

\begin{proof}
Use \lem{lem:prefix} with $L=\mgr$ on effects satisfying \eqref{eq:test}. Each of $5D$
letters specifies an index $i$ and a letter $d$ from \lem{lem:log}. Since we sum over raw
bits but average over questions and indices, each weight is $1/(4D)$, so $c_i=5/4$. Redraw
is uniform and contributes $(4\theta/5)C_p$. Thus for any next group
\begin{equation}\label{eq:five}
 C_p=\sum_{i,d}C_{p,i,d}/(4D),\qquad
 e^{-b}C_p\le C_{p,i,d}\le e^b C_p .
\end{equation}

Expose groups in uniform order. For $\Psi_j$ average true prefix pairings with
$e^{a\sum_{\rm exposed}l(s')}C_p^a$ over orders, choices and questions, requiring
agreement so far for $h=g$. Spectral Jensen bounds the root by
$(e^{\Ht}+\epsilon(5/4)^{\mgr})^a$. At a passing leaf, \eqref{eq:prefix}, power
monotonicity, $F^a\ge F$ and the positive slope give the lower bound
\[
 \exp\big(a\mgr[l(s_0)+\ln(1-\theta)]\big)F .
\]

\paragraph{Controlling the omitted mass.}
For fixed questions, $l_-,l_+$ are the two values of $l(s')$. Each scalar factor has the
expansion
\[
 e^{a l_-}+(e^{a l_+}-e^{a l_-})\ind_{\{\text{CHSH win}\}} .
\]
Both coefficients are nonnegative. In the second term we record both answers with their
winning XOR. The first term imposes no extra constraint. We always record Alice's $00$ bit
and, for $g$, the matching Bob bit. For fixed choices in the expansion, these histories
give compatible coarse local projections. At a checked position either answer determines
the other. At an unchecked $00$ there may be two Alice bits when using $f$, and only one
completion for $g$ given the other bit.

We use $C_p^{a/2}$ in the history vector of \prop{prop:reconstruct}. The scalar weights
from the expansion remain outside the squared norms. The total mass is $R=\Psi_j$. We have
$C_p\le2(5/4)^{\mgr-j}I$. At fixed questions the scalar weights sum to at most $e^{a\mgr
A_0}$, and the multiplicity after omitting a projection is at most $2^{\mgr}$ for $f$ and
one for $g$. Thus either omitted mass is at most $e^{\Ut}$. Indeed, the answer projections
retained at the opposite port are orthogonal for distinct retained answers. All unused
questions, including those in processed groups, stay in the private registers. A uniform
remaining group and a uniform member of it give $M=D(\mgr-j)$ equiprobable candidates.
Taking $\Do=e^{\Ut}$ in \eqref{eq:rec} gives, for $R\ge e^{-\beta}$,
\begin{equation}\label{eq:tiltrec}
 \Delta\le d_{\mgr-j}\sqrt R .
\end{equation}
The reconstructed starting vector precedes both new question bits.

\paragraph{Analytic bound for a transition.}
For positive boundedly invertible $X,Y$ satisfying $e^{-B}X\le Y\le e^B X$, we use the
entire operator function
\[
 D(z)=X^{-z/2}Y^z X^{-z/2}.
\]
For $|\operatorname{Re}z|\le1$, $\norm{D(z)}\le e^{B|\operatorname{Re}z|}$. For
$r=\operatorname{Re}z$ we remove the outer unitary factors and split $Y^r$ into equal
powers. This places the unitary $Y^{i\operatorname{Im}z}$ between two adjoint factors
whose common squared norm is bounded by $\norm{X^{-r/2}Y^r X^{-r/2}}$. Power monotonicity
gives the claim, after inversion if $r<0$. The derivative at zero is $\ln Y-\ln X$.
Cauchy's estimate on the circle of radius $1/B$ bounds the Taylor remainder at $a$ by
$e\sum_{j\ge2}(aB)^j\le2e a^2B^2$. With $X=C_p$, $Y=e^{l(s')}C_{p,i,d}$ the normalized
child increment $D(a)-I$ is therefore at most
\begin{equation}\label{eq:strip}
 a[\ln C_{p,i,d}-\ln C_p+l(s')I]+2e a^2 B^2 I .
\end{equation}
This congruence compares powers without interchanging the operators. The bracket has norm
at most $B$ by monotonicity of the logarithm, which also follows from its resolvent
integral. For $g$ we first include all children and then subtract the failed $00$
children. Their normalized powers dominate $e^{-aB}I\ge I/2$.

\paragraph{Averaging the logarithm.}
For each selected index $i$ first apply \lem{lem:log} to the reconstructed strategy with
$J_i=\sum_d C_{p,i,d}/4$. Only then average $i$ within the group. The starting outside
marginal is independent of $i$. Since $\Ex_i J_i=C_p$ by \eqref{eq:five}, $\ln J_i-\ln
C_p$ has nonpositive operator mean by log concavity (integrate the negative inverse
resolvent).

We write $m_v$ for the true weighted mismatch mass of the new $00$ letter. By
\prop{prop:reconstruct} the reconstructed square root of this mass is at most
$\sqrt{m_v}+\Delta$. For unnormalized vectors the right side of \eqref{eq:log} scales as
the square root of the product of mass and mismatch mass. Cauchy--Schwarz and the pairing
bound of \prop{prop:reconstruct} therefore bound the increase of the potential by
\[
 2e a^2B^2R+a(2B+\Kl)\sqrt R\,\Delta+
         a\Kl\sqrt{R m_v}-\ind_{\{h=g\}}m_v/2 .
\]
The last two terms together are at most $a^2 \Kl^2 R$, including when $\Kl=0$. For $R\ge
e^{-\beta}$ we use \eqref{eq:tiltrec}. For smaller masses the child bound $e^{aB}R$
suffices. In either case
\[
 \Psi_{j+1}\le e^{a p_{\mgr-j}}\Psi_j+3e^{-\beta}.
\]
Iteration compares the root with the leaves. As $\epsilon$ tends to zero the root
contributes at most $\exp(a\Ht+aP-a\mgr[l(s_0)+\ln(1-\theta)])=e^{-2\beta}$. Each additive
error is multiplied by at most one after leaf normalization because $\Ht\ge0$. This proves
\eqref{eq:tilt}.
\end{proof}

\section{Noisy key from two CHSH settings}\label{sec:key}

\subsection{Restoring the unused questions}

\begin{lemma}[One list cost]\label{lem:restore}
Further restrict the event of \thm{thm:tilt} so that at each fixed reduced public record
each candidate Bob raw word is compatible with at most $V$ Alice words. The compatibility
lists are determined by this record and Bob's word. With all questions public the test
bound holds for $0<t_0<1$ with
\begin{equation}\label{eq:restore}
 H_{\mathrm{full}}=\Ht-\ln V+2\ln t_0,\qquad
 \delta_{\mathrm{full}}=4\delta+6t_0 .
\end{equation}
The reference appends the independent unused questions.
\end{lemma}
\begin{proof}
For a fixed reduced record, $x,y$ denote the unused question words. Each full test
$F_w(x,y)$ indexed by Alice's raw word $w$ determines two spectral projections,
\[
 G_w(x)=\ind_{[t_0,\infty)}(\Ex_y F_w(x,y)),\qquad
 J_w=\ind_{[t_0/V,\infty)}(\Ex_x G_w(x)).
\]
For an effect $F$ and projection $G$ the squared triangle inequality gives
$F\le2G+2(I-G)F(I-G)$. We first use $G_w(x)$. In the compressed term we keep only Alice's
raw word. The resulting outside functional is independent of $y$ because we sum over Bob's
measurement. The average over $y$ then bounds the compression by $t_0 I$. Since Alice's
raw answers form a partition, the total cost is at most $2t_0$. The first term still
carries all the original constraints.

We next split $G_w(x)$ using $J_w$. In the new compressed term we keep Bob's raw word and
sum over the Alice words on its compatibility list, dropping all remaining constraints.
Bob's marginal is independent of $x$. Each averaged compression is at most $(t_0/V)I$, so
the total cost is at most $4t_0$. What remains is four times the constrained array tested
by $J_w$, independent of $x,y$. The spectral bounds give
\[
 J_w\le(V/t_0^2)\Ex_{x,y} F_w(x,y).
\]
Thus the full budget in \eqref{eq:restore} implies the reduced budget $e^{\Ht}$. By
positivity we can enlarge the remaining event to that of \thm{thm:tilt} and apply the
theorem.
\end{proof}

A radius-$b$ ball at a given Bob word of length $k$ has $\sum_{j\le b}\binom kj$ possible
Alice words. Each compatible word can reuse the same Bob projection, so counting $k+1$
possible distances would miss this cost. The syndrome is a separate message.

\subsection{The finite-noise protocol}

\begin{theorem}[Positive CHSH key rate]\label{thm:chshkey}
Suppose independent honest plays with uniform questions have average CHSH sum at least
$S\in(2,2\sqrt2]$ and average conditional $00$ error at most $Q<1/2$. If
\begin{equation}\label{eq:positive}
 f(S)>2h_2(Q),
\end{equation}
then for every $0<r<[f(S)-2h_2(Q)]/4$ there is a fixed finite $D$ and a protocol on
$D\mgr$ plays yielding $\floor{r\mgr}$ secret bits with honest failure and worst-case
error exponentially small in $\mgr$. The rate per physical pair is $r/D$.
\end{theorem}
\begin{proof}
We choose an interior $S_0<S$ sufficiently close to $S$ to preserve the strict rate
inequality. We use $h=f$, $s'=s$ and $s_0=S_0$ in \thm{thm:tilt}. For any sufficiently
small $\kappa>0$ we can ensure
\[
 \Ht\ge \mgr[(\ln2)f(S_0)/4-\kappa]
\]
with exponentially small $\delta$. We first choose $\theta$ small. With
$\beta=\kappa_1\mgr$, $0<\kappa_1\le1$, we have
\[
 \frac1{\mgr}\sum_{j=1}^{\mgr} d_j\le4\sqrt{\frac{\Ut+\beta}{D\mgr}} .
\]
For $a\le1$ this bound is $O(D^{-1/2})$ uniformly in $\kappa_1$. Since $B=O(1+\ln D)$ for
fixed $\theta$, we can take $D$ sufficiently large and then choose a fixed $a$ small
enough that $aB\le1/2$ and the quadratic term is small. Finally, we take $\kappa_1$ small
relative to $a\kappa$. All parameters chosen this way remain fixed as $\mgr$ grows.

After collection the parties publish both question words and select the candidates. For a
small $\gamma>0$ they require the number $N_{00}$ of candidate $00$ positions to satisfy
$|N_{00}/\mgr-1/4|\le\gamma$. We set
\[
 b_0=\floor{\mgr(Q/4+\gamma)},\qquad
 v_\gamma=(1/4+\gamma)
       h_2\left(\frac{Q/4+\gamma}{1/4+\gamma}\right).
\]
We choose $\gamma$ so that $Q/4+\gamma<(1/4-\gamma)/2$. The ball of radius $b_0$ then has
size at most $V=2^{\mgr v_\gamma}$ by \eqref{eq:ball}. Differentiation shows that the
exponent increases with both length and radius when the radius is below half the length.
As $\gamma\downarrow0$, $v_\gamma\to h_2(Q)/4$.

This list is fixed by the reduced record and Bob's word. For correct passage above the
population cutoff we can therefore apply \lem{lem:restore} with $t_0=e^{-\gamma \mgr}$
before charging messages.

Draw $u=\ceil{\gamma \mgr}$ independent uniform candidate indices with replacement.
Publish both answers at each draw and require a sample mean at least $(S+S_0)/2$. Keep
sampled raw bits in the word. Apply \lem{lem:syndrome} to the ball with $v=\ceil{\gamma
\mgr}$. Abort on any failed test. On passage use a fresh public binary matrix for
$\ell=\floor{r\mgr}$ bits.

Set $\Delta_S=S-S_0$. On any fixed record with $S_I<S_0$ the sample must deviate by at
least $\Delta_S/2$ over a range of eight. On correct passage the flags are fixed, and at
fixed sample and matrix tapes the payload costs $s_{\rm msg}=2u+\ceil{\mgr v_\gamma}+2v$
bits. Combining Hoeffding, \eqref{eq:restore} and \eqref{eq:budgets} gives
\begin{equation}\label{eq:chsherrors}
\begin{aligned}
 e\le{}&e^{-u\Delta_S^2/128}+2^{-v}+4\delta+6t_0\\
 &+\exp\!\left(\frac{(\ell+s_{\rm msg})\ln2-\Ht+\ln V-2\ln t_0}{2}\right).
\end{aligned}
\end{equation}
The two list exponents pay for restoration and for the syndrome. The numerator in the last
exponent, divided by $\mgr$, is at most
\[
 (\ln2)\big[r+2v_\gamma+4\gamma-f(S_0)/4\big]
      +\kappa+2\gamma+O(1/\mgr).
\]
The strict rate inequality makes this negative for small enough $\kappa,\gamma$. All other
error terms decay exponentially.

For independent, possibly nonidentical honest plays, candidates are independent across
groups and their means average to the full means. The count has two tails and the mismatch
count one, each at gap $\gamma$. Require the candidate mean to reach $S-\Delta_S/4$,
leaving another quarter gap for sampling. Hoeffding and the competing-syndrome bound give
\[
 \Prob(\text{honest failure})\le3e^{-2\mgr\gamma^2}
 +e^{-\mgr\Delta_S^2/512}+e^{-u\Delta_S^2/512}+2^{-v}.
\]
\end{proof}

\subsection{Parameter certificates for two settings}\label{sec:cert}
\paragraph{I. Aligned angles.}
On a Bell pair we measure along the real Pauli direction $\cos(u) Z+\sin(u) X$ at angle
$u$. The correlations are cosines of the angle differences. For the aligned choice with
angles $0,0,-\pi/3,\pi/3$ in the order $A_0,B_0,A_1,B_1$, the four signed correlations in
question order are $1,1/2,1/2,1/2$. An independent relative flip with probability $q$
multiplies all by $1-2q$, so $S=2.5(1-2q)$ and $Q=q$. At $q=0.0239$,
\[
 0.000375<f(S)-2h_2(Q)<0.000377 .
\]
The zero of the sufficient margin on this ray lies between $0.02392378754$ and
$0.02392378755$. The margin decreases in the relevant interval since $f$ and $h_2$ there
increase with their respective arguments.

For the asymptotic theorem at $q=0.0239$ we fix the parameters
\[
 \begin{gathered}
 S_0=2.380499,\quad D=2^{64},\quad r=0.00008,\qquad
 \gamma=10^{-8},\\
 \theta=2^{-24},\qquad a=2^{-40},\qquad
 \beta=\mgr2^{-64},\qquad \mgr\ge2^{64}.
 \end{gathered}
\]
The score gap is $10^{-6}$. The bounds
\[
 c=\sqrt{S_0^2/4-1}\in(0.64,0.65),\qquad
 L=\frac{S_0\operatorname{arctanh}(c)}{4c}<2
\]
give $A_0<4$, $B<64$ and $(\Ut+\beta)/\mgr<3$. The loss in nats per candidate in
\eqref{eq:tilt} is at most
\[
 2\theta+512\sqrt{3/D}+6a\,64^2+2\cdot2^{-64}/a<4.6725\cdot10^{-7}.
\]
After rounding, the margin before deducting this loss is
\[
 (\ln2)[f(S_0)/4-2v_\gamma-4\gamma-r-5/\mgr]-2\gamma
    >9.4054\cdot10^{-6}.
\]
The physical rate $r/D$ is small. The positive exponent margin gives no useful total error
bound at $\mgr=2^{64}$. Indeed, $\beta=1$ there and the two bounds are
\[
 \ln[(1+3\mgr)e^{-\beta}]\simeq44.46,\qquad
 e^{-u(S-S_0)^2/128}\simeq0.99856 .
\]
At $\mgr=2^{80}$, $\beta=65536$. The false-passage sampling bound and the second honest
sampling bound, respectively, are
\[
 e^{-u(S-S_0)^2/128}<9.60\cdot10^{-42},\qquad
 e^{-u(S-S_0)^2/512}<5.57\cdot10^{-11}.
\]
The latter uses the quarter-gap after the candidate mean test. Each number bounds just one
contribution to the error.

\paragraph{II. Nonaligned angles.}
Here we certify the strict rate condition alone. The finite parameter tuple above belongs
to case I.

\begin{corollary}[Relative flips of $2.8\%$]\label{cor:28}
Set $d=6/11$, $t=\arccos d$. Choose angles $0$ for $A_0$, $t$ for $B_1$, $2t-\pi$ for
$A_1$ and $3t-\pi$ for $B_0$. The two-input protocol certifies a positive key rate for all
independent relative flip probabilities $0\le q\le7/250$.
\end{corollary}
\begin{proof}
The signed correlations before flips are $(3d-4d^3,d,d,d)$ with $3d-4d^3=1314/1331$. At
$q=7/250$ this gives
\[
 \begin{gathered}
 S=\frac{412056}{166375},\qquad Q=\frac{11323}{332750},\\
 0.001115<f(S)-2h_2(Q)<0.001117 .
 \end{gathered}
\]
By monotonicity, \thm{thm:chshkey} also applies for every smaller $q$. Here $Q$ includes
the positive intrinsic error of the key setting. The flip probability refers to a change
in the \emph{relative} sign.
\end{proof}

\paragraph{Rational enclosures for I and II.}
Rational bounds suffice to check the decimal inequalities. After reducing the argument to
$x\in[1,2]$, we use the substitution $t=(x-1)/(x+1)$ and the estimate
\[
 0\le\ln x-2\sum_{j=0}^{95}\frac{t^{2j+1}}{2j+1}
       \le \frac{2t^{193}}{193(1-t^2)} .
\]
The bound follows by summing the tail of the integrated geometric series. The same formula
bounds $\ln2$. Integer squares locate each square root between consecutive multiples of
$10^{-22}$. The companion program computes these enclosures.

For context, on the aligned ray at $q=1/10$ the four conditional loss probabilities are
\[
 (p_{00},p_{01},p_{10},p_{11})=(1,3,3,3)/10 .
\]
Mixing the four one-failure CHSH laws with these weights and symmetrizing by a common flip
gives the full law with fair marginals. Adding independent fair answers covers the
interval up to $q=1/2$. Similarly, the uniform one-fault square tables in
\thm{thm:squarezero} give conditional loss $1/9$ on every input, with both parity classes
uniform. These examples are local. In \secname{sec:product} even nonlocal sources can have
zero key capacity after disclosure. The numerical margins above give sufficient conditions
and make no claim of optimal noise tolerance.

\section{Scope of the rates}\label{sec:scope}

The coded controller pays for every draw from the strict classical loss gap. Key also
needs agreement. Conditional independence after disclosure precludes even one private
common bit at vanishing error and nonvanishing attainment by \eqref{eq:prodjoint}. The
sufficient CHSH region leaves a gap to the zero-capacity examples.

In the symmetric square, \eqref{eq:res} puts the test loss below the fluctuations in the
number of shared signs. With nonzero privacy slope, estimating the score can change the
order of the second term (Appendix~\ref{sec:sample}). Logical disagreements and physical
faults also require separate analyses (Appendix~\ref{sec:coding}).

Two questions lie beyond these results. For three columns and a general outside algebra,
the polynomial argument still needs a signed estimate that accounts for the order of the
tests in \prop{prop:mub}. For growing uncoded grids with a fixed fraction of unflagged
logical disagreements, the covering cost in \eqref{eq:cover} can exceed the entropy
budget. Neither difficulty arises in the agreed-erasure model of \thm{thm:gauss}.

\appendix
\section{Aligned CHSH at the sampling scale}\label{sec:sample}

Take $D=1$ and $n$ independent uniform question pairs. After both words become public,
sample $t$ indices uniformly without replacement and publish both answers there. For
subsequent arbitrary finite interaction the laboratories retain only the public record and
their respective unsampled $00$ strings.

\subsection{The honest family and the two scores}

For $0<c<1$ we set $d=1/(1+c)$, $p_\pm=(1\pm c)/2$ and
$e_z=\sqrt{p_+}\ket0+(-1)^z\sqrt{p_-}\ket1$. The honest product uses copies of
\begin{equation}\label{eq:aligned}
 \begin{gathered}
 2^{-1/2}(\ket{00}e_0+\ket{11}e_1),\qquad A_0=B_0=Z,\\
 A_1=dZ+\sqrt{1-d^2}X,\qquad B_1=dZ-\sqrt{1-d^2}X .
 \end{gathered}
\end{equation}
The exterior system holds the last register. Direct multiplication gives $ZZ$ correlation
one, $XX$ correlation $c$ and vanishing mixed terms. The signed correlations $C_q$ in
question order are $1,d,d,c-d$, using $c(1-d^2)-d^2=c-d$. The raw bits are common and
fair. We write
\[
 S_0=2+\frac{c^2}{1+c},\qquad
 \Uv=\sum_q(1-C_q^2),\qquad g(S_0)=F(c).
\]
We compare the ordinary score $s$ of \secname{sec:chsh} with $s'=s-4C_q+S_0$, keeping the
\emph{benchmark} coefficients fixed. Both scores have honest mean $S_0$. We set
\begin{equation}\label{eq:samplevar}
 \tau^2=\begin{cases}16-S_0^2&\text{ordinary},\\
                       4\Uv&\text{centered},\end{cases}
 \qquad \sigma=g'(S_0)\tau/4 .
\end{equation}
These are the respective score variances and the corresponding length scale. Centering
removes the contribution of the conditional means to the variance.

Take $h=g$, $\theta=1/n$, $a=n^{-2/3}$ and $\beta=20\ln n$. On agreement at every $00$
position and population mean $S_{\rm pop}\ge s_0$, \thm{thm:tilt} gives the test bound
\begin{equation}\label{eq:pop}
 H_n(s_0)=nl(s_0)-C n^{2/3}\ln n,\qquad
 \delta_n\le4n^{-19}
\end{equation}
for a constant $C$ depending on the benchmark and for $s_0$ in a fixed small neighborhood
of $S_0$. Here $\Ut$ in the notation of \thm{thm:tilt} is $O(n^{1/3})$, $\sum_j
d_j=O(n^{2/3})$, $B=O(\ln n)$ and $naB^2=O(n^{1/3}\ln^2 n)$ for either score. For large
$n$, $aB\le1/2$ and $H_n(s_0)>0$. Since $D=1$, both question words are public in the test,
$S_{\rm pop}$ averages all $n$ scores and $W$ contains all of Alice's $00$ bits.

\begin{theorem}[Sampled length comparisons]\label{thm:sample}
Assume $t\to\infty$ and $t=o(n^{2/3}/\ln^2 n)$. Let $\widehat S$ be the chosen sample
mean.
\begin{enumerate}
\item For the observed target
\begin{equation}\label{eq:obs}
 \ell_{\mathrm{obs}}=\max\left\{0,
  \left\lfloor\frac n4[g(S_0)+g'(S_0)(\widehat S-S_0)]
                     +\frac{zn}{\sqrt t}\right\rfloor\right\}
\end{equation}
require honest attainment with probability $1-o(1)$. The sharp limiting worst-case error
is $\Phi(z/\sigma)$.
\item At fixed target
$\ell_{\mathrm{fix}}=\max\{0,\floor{n g(S_0)/4+zn/\sqrt t}\}$ require limiting lower
honest attainment probability at least $1-\alpha$ with $0<\alpha<1$. Allow arbitrary use
of the published sample. With the \emph{centered} $\sigma$ the sharp limiting worst-case
error is
\begin{equation}\label{eq:fix}
 \Phi\big(\min\{z,0\}/\sigma-\Phi^{-1}(\alpha)\big).
\end{equation}
If honest failure must vanish, the limiting worst-case error at that fixed target is one
for every finite $z$.
\end{enumerate}
\end{theorem}

\subsection{One population cutoff for each sample type}\label{sec:typecut}
Use this rule for all observed targets and for fixed targets with $z<0$. After publishing
the sample, abort if the answers disagree at any sampled $00$ position. This public check
costs no payload or seed bits and never rejects under \eqref{eq:aligned}. Require each of
the sixteen sample frequencies of question and answer pairs to be within $t^{-1/4}$ of
its benchmark value. This test has vanishing honest failure by concentration. For the
fixed target impose also the centered score guard below.

After these guards, verify the unsampled $00$ strings with a fresh uniform public binary
matrix of $v=\ceil{n^{1/4}}$ rows. Alice sends her tag and Bob announces whether it
matches his. Abort on a mismatch. On passage with $\ell>0$, both parties reinsert the
public sampled $00$ bits in index order and hash their full strings to length $\ell$
with a new independent uniform public binary matrix.

The population cutoff is used only in the proof. Let $p_{\rm cut}$ be the unconditional
probability of passing all applicable sample guards while failing
\begin{equation}\label{eq:cutoffsample}
 (\ell+2t+2v)\ln2\le H_n(S_{\rm pop}),
\end{equation}
with the affine extension in the population score. Each admitted type fixes $\ell$ and
hence a lower population cutoff $s_0\to S_0$ uniformly, by the shrinking window and
positive slope. Both length clamps are eventually inactive.

Accepted cutoff failures have mass at most $p_{\rm cut}$. For any two unequal unsampled
strings the fresh tag collides with probability $2^{-v}$, so false matches cost at most
$2^{-v}$ across all types. The remaining passes have exact agreement on the unsampled
$00$ bits and, by the public comparison, on the sampled ones. Thus they satisfy the
full agreement and score hypotheses of \eqref{eq:pop} at their type's cutoff.

Fix the sample locations and verification tape. For each admitted type apply
\eqref{eq:pop} at its cutoff \emph{before} restricting the positive array to that type
and its passing messages. The comparison flag is fixed and $2t+v$ bits cover the sampled
answers and tag. The remaining $v$ bits give $2^{-v/2}$ in \eqref{eq:budgets}. By
\eqref{eq:total} we sum over types and average over the tapes without dividing by the
passing probability, obtaining
\begin{equation}\label{eq:sampleerrors}
 e\le p_{\rm cut}+2^{-v}+(t+1)^{16}(4n^{-19}+2^{-v/2}).
\end{equation}
The type sum is $o(1)$ since $32/3<19$.

Fix any full record before sampling. For a category of frequency $p$, its indicators on
distinct draws have covariance $-p(1-p)/(n-1)$, giving sample frequency variance
$p(1-p)(n-t)/(t(n-1))$. If any population frequency misses its benchmark by more than
$2t^{-1/4}$, the frequency guard passes with probability $O(t^{-1/2})$ uniformly by
Chebyshev's inequality. For every remaining sequence,
\begin{equation}\label{eq:sampleclt}
 \sqrt t(\widehat S-S_{\mathrm{pop}})
       \ \Longrightarrow\ \mathcal N(0,\tau^2).
\end{equation}
Compare ordered categories to independent draws from the empirical law $p$. After $j$
draws with counts $N_j$, the next law differs from $p$ by $(jp-N_j)/(n-j)$. By $\ln x\le
x-1$ its divergence is at most the sum of squared differences divided by the corresponding
positive $p_i$. The variance formula bounds the expectation by $16j/(n-j)^2$. Thus the
chain rule gives $O(t^2/(n-t)^2)$ and Pinsker gives vanishing variation even when
independent indices often repeat. The independent scores are uniformly bounded with
variance tending to $\tau^2$. Hence \eqref{eq:sampleclt} follows by the characteristic
function calculation for the four-copy limit in \secname{sec:gauss}. The limit is uniform
since it holds along every admissible sequence.

For both targets, requiring sampled agreement can only decrease $p_{\rm cut}$. We use
\eqref{eq:sampleclt} on the unrestricted sample from each such record.
For $\ell=\ell_{\rm obs}$ the quantities $\sqrt t\,n^{-1/3}\ln n$ and $\sqrt t(t+v)/n$
tend to zero. Substituting \eqref{eq:obs} in \eqref{eq:cutoffsample} bounds $p_{\rm cut}$
in the limit by $\Prob\{(g'(S_0)/4)\mathcal N(0,\tau^2)>-z\}=\Phi(z/\sigma)$. This proves
the observed upper bound by \eqref{eq:sampleerrors}.

For a fixed target with $z<0$ the parties keep the sampled agreement and frequency tests,
use the centered score and require $\widehat S\ge S_0+\tau\Phi^{-1}(\alpha)/\sqrt t$.
The benchmark then has limiting attainment $1-\alpha$. For $\ell=\ell_{\rm fix}$ the
cutoff in \eqref{eq:cutoffsample} is $S_0+4z/(g'(S_0)\sqrt t)+o(1/\sqrt t)$. Below it, the
sample threshold requires $\sqrt t(\widehat S-S_{\rm pop})\ge
\tau\Phi^{-1}(\alpha)-4z/g'(S_0)+o(1)$. Thus \eqref{eq:sampleclt} bounds $p_{\rm cut}$
in the limit by $\Phi(z/\sigma-\Phi^{-1}(\alpha))$, giving \eqref{eq:fix} by
\eqref{eq:sampleerrors}.

For a fixed target with $z\ge0$ the parties can accept with probability $1-\alpha$ and
return a fixed common output. Its contribution to the unconditional error is at most the
passing probability.

\subsection{A spectral converse allowing interaction}

Conditional on the public questions, sample positions and sampled answers in
\eqref{eq:aligned}, the remaining $N$ unsampled $00$ bits are a common uniform word $x$.
The other outside registers can be discarded. The surviving vectors are
\[
 e_x=\sum_b(-1)^{x\cdot b}\sqrt{p(b)}\ket b,\qquad
 p=(p_+,p_-)^{\otimes N}.
\]
The same description holds when $c,d$ vary separately in \eqref{eq:aligned}. The next
lemma, including the truncated Gram estimate and the inverse-square-root filter, is the
interactive comparison of our sequential paper~\cite[v1.3.0, Q14--Q16]{zen:25858854}, with
slack $u$. We include its proof. Its use here couples attainment to the sample and to a
varying product family within the parallel experiment.

\begin{lemma}[Spectral comparison]\label{lem:spectral}
At fixed initial public data and requested length $\ell$, write $A$ for attainment. For
$u,\xi>0$ the conditional joint error satisfies
\begin{equation}\label{eq:spectral}
 e\ge\frac{\Prob(A)}{\sqrt{1+\xi}}\,
     \Prob_{b\sim p}\{N+\bits p(b)\le\ell-u\}
      -\sqrt{2^{-u}/\xi}.
\end{equation}
\end{lemma}
\begin{proof}
We denote the projection onto the spectral tail by $P$ and set $v_x=P e_x$. By character
orthogonality, $R=2^{-N}\sum_x\rank{v_x}$ is diagonal with entries from the truncated law
$p$. Every vector satisfies $\norm{v_x}^2=\tr R$. Use \eqref{eq:rect} on eligible records
$j$, splitting the local probabilities by output key $k$. Absorb $c_j$ into Alice's
$a_{xjk}$ exactly once and leave Bob's $b_{yjk}$ unchanged. With $a_{xj},b_{yj}$ their
respective sums over $k$, we have $\sum_j a_{xj}b_{yj}\le1$ even for $x\ne y$.

We define
\[
 C_{jk}=2^{-N}\sum_x a_{xjk}\rank{v_x},\qquad
 D_{jk}=2^{-N}\sum_y b_{yjk}\rank{v_y}
\]
and their sums $C_j,D_j$ over $k$. Expanding traces with nonnegative coefficients
$|\ip{v_x}{v_y}|^2$ gives
\[
 \sum_j\tr(C_jD_j)\le\tr R^2\le2^{-N+\ell-u}.
\]
The last inequality uses $\tr R\le1$ and the spectral cutoff. For $K_j$ possible keys and
$D=D_j$, we define on its support
\[
 T_{jk}=D^{1/2}
   [D^{1/2}(D+\xi K_j D_{jk})D^{1/2}]^{-1/2}D^{1/2},
\]
extending by the identity on its kernel. These are effects by order reversal.
Multiplication gives $T_{jk}(D+\xi K_jD_{jk})T_{jk}=D$, and hence $T_{jk}D_{jk}T_{jk}\le
D/(\xi K_j)$. Their mean over $k$ is at least $(1+\xi)^{-1/2}I$ by operator convexity of
inverse square root. Both power properties follow by integrating $(X+tI)^{-1}$ against
$\dif t/(\pi\sqrt t)$.

For equal eligible keys we use the effect $P T_{jk}P$. Its ideal expectation is at least
$\Prob(A)\tr R/\sqrt{1+\xi}$ by the mean bound and equality of the projected norms. For
the real expectation we apply scalar Cauchy--Schwarz with weights $2^{-N}a_{xjk}b_{xjk}$
of sum at most one. We extend the sum of squared pairings from $x=y$ to all pairs, since
the weights are nonnegative. The square of the real expectation is thus bounded by
\begin{align*}
 2^N\sum_{j,k}\tr(C_{jk}T_{jk}D_{jk}T_{jk})
 &\le\frac{2^N}{\xi}\sum_j K_j^{-1}\tr(C_jD_j)\\
 &\le2^{-u}/\xi ,
\end{align*}
since $K_j\ge2^\ell$. Subtracting the real bound from the ideal bound gives
\eqref{eq:spectral}.
\end{proof}

For the benchmark we take $u=n^{1/4}$ and $\xi=2^{-u/2}$. The spectral variable in
\eqref{eq:spectral} has conditional mean $N F(c)$ and variance $N v(c)$, where
\[
 v(c)=p_+p_-\bits^2(p_+/p_-).
\]
Since $N\sim\operatorname{Bin}(n-t,1/4)$, the spectral variable is $n
g(S_0)/4+O_{\Prob}(\sqrt n+t)$, a negligible deviation on the scale $n/\sqrt t$. The
averaged attainment factor loses at most the unconditional failure mass. The sample normal
limit and \eqref{eq:obs} therefore give the lower bound $\Phi(z/\sigma)$, also for
converging offsets. In particular every observed offset $z'\sqrt n$ gives limiting error
$1/2$. A fixed first-order backoff is attainable by truncation using \eqref{eq:pop},
whereas a fixed excess forces error one by \eqref{eq:spectral}. Thus the leading sifted
rate is $g(S_0)/4$.

\subsection{Optimality for fixed length}

To establish optimality for protocols using the full sample, we allow the angle to vary
independently in a nearby family. We write $T_0=1-d^2$ at the benchmark and vary $c,d$
along an affine path with parameter $h$ near zero and derivatives
\[
 \dot c=1/T_0,\qquad \dot d=T_0/\Uv.
\]
The last signed correlation is $c(1-d^2)-d^2$ with partial derivative $-2$ in $d$ at the
benchmark. Thus the four derivatives are $(1-C_q^2)/\Uv$, summing to one. Indeed the two
middle derivatives equal $T_0/\Uv$ and the last equals $1-2T_0/\Uv$. Also the derivative
of $F(c)$ along this path equals $g'(S_0)$ since the optimizing family has $\dif S/\dif
c=1-d^2$.

For a sampled observation with signed outcome $W=s/4$, the log likelihood derivative is
$(W-C_q)/\Uv$, zero on $00$. This follows by differentiating the probabilities $(1+W
C_q)/4$ of the individual answer pairs given the question. The derivative has variance
$1/(4\Uv)=1/\tau^2$ for the centered $\tau$. All remaining private data in this comparison
are common fair bits whose conditional law is independent of $h$. For $h=b/\sqrt t$ with
fixed $b<0$, the log likelihood ratio of the laboratories' classical data relative to the
benchmark satisfies, under the benchmark law,
\begin{equation}\label{eq:lan}
 (b/\tau)Z_t-b^2/(2\tau^2)+o_{\Prob}(1),
 \qquad Z_t=\sqrt t(\widehat S-S_0)/\tau ,
\end{equation}
using the centered score. The support is fixed and the finitely many positive
probabilities stay bounded away from zero. Twice differentiating their sum gives expected
second log derivative $-1/\tau^2$. Taylor's theorem and the law of large numbers prove
\eqref{eq:lan}. The likelihood ratios have bounded second moment, by multiplication of $t$
factors $1+O(b^2/t)$.

For any possibly randomized events $A$ whose benchmark probabilities have lower limit at
least $1-\alpha$, we have
\begin{equation}\label{eq:local}
 \liminf\Prob_h(A)\ge \Phi(b/\tau-\Phi^{-1}(\alpha)).
\end{equation}
For the proof we write $L_t$ for the likelihood ratio and use the positive threshold
$c_*=\exp[(b/\tau)\Phi^{-1}(\alpha)-b^2/(2\tau^2)]$. The pointwise product
$(L_t-c_*)(\ind_A-\ind_{\{L_t\le c_*\}})$ is nonnegative. The comparison event has
benchmark probability tending to $1-\alpha$ by \eqref{eq:lan}. Its probability under the
shifted law converges to the upper normal tail above $\Phi^{-1}(\alpha)$ weighted by
$\exp[(b/\tau)Z-b^2/(2\tau^2)]$. We integrate the inequality and complete the square to
obtain \eqref{eq:local}.

Whenever $b<\min\{0,4z/g'(S_0)\}$, the spectral mean on this path falls below
$\ell_{\mathrm{fix}}$ by a positive multiple of $n/\sqrt t$ with probability tending to
one. Indeed its first variation is $nbg'(S_0)/(4\sqrt t)$, with remainder $O_{\Prob}(\sqrt
n+t+n/t)=o_{\Prob}(n/\sqrt t)$. The conditional spectral fluctuations are $O_{\Prob}(\sqrt
n)$. Thus the spectral probability in \eqref{eq:spectral} tends to one on averaging. We
apply \eqref{eq:local} to attainment and let $b$ increase to its endpoint. This gives the
lower bound \eqref{eq:fix}. When honest failure vanishes, Cauchy--Schwarz and the bounded
second moment transfer this success to each fixed $b$. The lower limit then equals one,
completing the proof of \thm{thm:sample}.

\subsection{The effect of calibration}

Even for linear $t$ with $n-t$ of order $n$, require attainment tending to one at
$\floor{(n-t)g(S_0)/4+z\sqrt n}$. Shift the product score along the optimizing family to
$S_0-B/\sqrt n$, $B>0$ fixed. Each likelihood factor has second moment $1+O(B^2/n)$, so
the product has bounded second moment even with all $n$ observations. Attainment transfers
by Cauchy--Schwarz. The spectral mean drops by $(n-t)B g'(S_0)/(4\sqrt n)+O_B(1)$ while
variance stays $O(n)$ uniformly near the benchmark. Apply \eqref{eq:spectral} and
Chebyshev, then let $B$ grow. Worst-case error tends to one for each finite offset.
Uniform first-order achievability for linear $t$ remains open.

For security only on the known product source \eqref{eq:aligned}, the variance per
unsampled position is the fixed-flag variance of \cite[v1.3.0, Q6]{zen:25858854} at
$\kappa=1/4$, with the overlap parametrized here by $g(S_0)=F(c)$.
\begin{equation}\label{eq:cal}
 V_{\mathrm{cal}}=v(c)/4+3g(S_0)^2/16 .
\end{equation}
Indeed a position contributes zero with probability $3/4$ and otherwise $1+\bits p_\pm$
with weights $p_\pm$. The normal limit in \eqref{eq:spectral} proves the converse at
length $\floor{(n-t)g(S_0)/4+z\sqrt{n-t}}$. For achievability we condition on the public
data and split the vector $2^{-N/2}e_x$ at $N+\bits p(b)\ge\ell+u$. At most $2^{N-\ell-u}$
spectral coordinates remain since each weighs at least $2^{-N+\ell+u}$. At a test vector
$y$, Cauchy--Schwarz bounds the squared pairing by $2^{-N}2^{N-\ell-u}\sum_b p(b)|y_b|^2$.
Thus take $\lambda=2^{-\ell-u}$ and $\omega=\operatorname{diag}(p)$ in the vector
statement of \lem{lem:hash}. With $u=n^{1/4}$ the error is at most the discarded squared
mass plus $2^{-u/2}$. Averaging gives the matching limit
$\Phi(z/\sqrt{V_{\mathrm{cal}}})$. This calculation relies on calibration to one product
source.

As a first-order check at the aligned endpoint $S=5/2$ (see also~\cite[Appendix~B,
Theorem~2]{Quintino}), the honest all-answer mutual information per pair is $1-\tfrac34
h_2(1/4)=0.39154\ldots$, while $f(5/2)=1-h_2(7/8)=0.45643\ldots$ (the rational checks in
\texttt{verify.py} give $0.45643<f(5/2)<0.45644$). The information density against
independent conditional answers is a sum of bounded independent variables on its support.
By \lem{lem:interactive} the first value bounds the all-answer rate from above at
vanishing error and high honest success. The ordinary CHSH privacy expression is per raw
bit and cannot by itself serve as the center for a key rate per pair.

\section{Coding and the location of the noise}\label{sec:coding}

Count $n$ logical cells, either all active or with a preknown common mask requiring no
noisy return. Each channel acts privately within one laboratory. Encoding and recovery are
ideal apart from the specified physical noise. In either construction $M=\ceil{2n/R}$.

\paragraph{Local simulation and transfer.}
For arbitrary devices a local recovery followed by a measurement, or a local decoding of
the full answer, defines a word POVM by pulling back the effects. Soundness needs no
trusted operation inside a device. For honest implementations couple to ideal logical play
on correct recovery at both ports. A union bound on the two failure probabilities bounds
the change in total variation and in attainment. On independent return wires the received
symbols can also be simulated from logical answers and local coins, preserving the
all-answer key converse. For Pauli recovery the successful operation restores the logical
state itself. Thus the prescribed classical comparisons, including expansion restricted to
decoded shared readings, transfer up to the failure mass.

\subsection{Classical return wires}

Each port encodes its two free bits per cell by a binary linear code of dimension $2n$.
Wires flip independently with probability $q<1/2$. Use deterministic nearest-neighbor
decoding with fixed ties. We choose $0<R<1-h_2(q)$ and then $q<p<1/2$ with $R<1-h_2(p)$. A
uniform binary generator maps each nonzero difference to a uniform word. For any given
input, the probability over codes and noise that the noise weight exceeds $pM$ or another
codeword lies within this radius is at most
\begin{equation}\label{eq:wire}
 e^{-2M(p-q)^2}+2^{2n-M(1-h_2(p))}.
\end{equation}
We use the tail bound for bounded independent variables, a union bound over differences
and \eqref{eq:ball}. For each matrix, translation invariance makes the event of a
competing difference independent of the transmitted message. A matrix with nonzero kernel
has a competitor for every noise word within the radius. Thus a deterministic full-rank
choice with exponentially small uniform error exists for all large $n$. One can even sum
the competing fractions over the at most $M+1$ individual noise weight layers up to $pM$
and minimize that sum. Its expectation is bounded by $M+1$ times the second term of
\eqref{eq:wire}, yielding a choice valid simultaneously for every flip rate up to $q$.

For arbitrary substitutions on at most a fraction $q<1/4$ of an encoded answer, it
suffices to have minimum distance above $2qM$. The same difference bound for a ball around
zero proves existence at every $0<R<1-h_2(2q)$. This protects the transmitted symbols.
Encoding an already incorrect logical answer cannot certify the intended measurement
outcome.

At $\lambda=1$ the fixed-rate expression per $M$ two-wire time slots becomes
\[
 (R/2)\mu M+\sqrt{RV/2}\,\Phi^{-1}(\eps)\sqrt M+o(\sqrt M)
\]
for logical per-cell mean $\mu$ and variance $V$. This change of units fixes the code
rate, with no optimization over codes.

\subsection{Independent Pauli faults before the measurements}

We now consider independent Pauli faults at one port between encoding and ideal recovery,
with law $P$ on $I,X,Z,Y$. We write $H_2(P)$ for Shannon entropy in bits. At any fixed
$0<R<1-H_2(P)$ the port uses $M=\ceil{2n/R}$ physical qubits for its $2n$ logical qubits.
We derive the rate by a stabilizer counting argument~\cite{Gottesman}.

Modulo phase, Pauli words are binary pairs $(u,v)$ of length $M$ each, with commutator
sign determined by $u\cdot v'+u'\cdot v$ modulo two. We draw an isotropic subspace $S$ of
dimension $M-2n$ uniformly in this symplectic space. Such subspaces exist even within the
first half. For each nonzero vector $w$,
\[
 \Prob\{w\in S^\perp\}
 =\frac{2^{M+2n}-1}{2^{2M}-1}\le2^{-M+2n}.
\]
Any nonzero vector extends to a symplectic basis. We choose a partner of pairing one and
repeat the construction on the nonsingular orthogonal complement of their span. This
proves transitivity on nonzero vectors. Counting those in $S^\perp$ then gives the stated
probability.

We choose commuting Hermitian Pauli representatives for the vectors in a basis of $S$. For
each assignment of eigenvalue signs the joint projection is the product of the
corresponding $(I\pm P_j)/2$ and has trace $2^{2n}$. By independence only the identity
term has nonzero trace. We encode into the common positive eigenspace. A Pauli word maps
this whole eigenspace to the sector specified by its commutator signs. A projective
measurement reads the signs without resolving the encoded state. Two words give the same
signs precisely when their difference lies in $S^\perp$.

We fix $\gamma>0$ with $R+H_2(P)+\gamma<1$. The set of errors of self-information at most
$M(H_2(P)+\gamma)$ contains at most $2^{M(H_2(P)+\gamma)}$ elements. The tail bound for
bounded independent variables on the positive support leaves only exponentially small mass
outside the set. For each error in the set, the probability over $S$ of a collision with
another member is at most $2^{M(H_2(P)+\gamma)-M+2n}$. We can therefore fix a subspace for
which the same bound holds on average over errors. Recovery inverts the listed error when
it is unique and uses a fixed operation on all other sectors. Every correctly identified
error restores the entire encoded state, including its entanglement with the other port.

A deterministic Pauli law permits exact inversion. For total nonidentity probability $p$,
entropy is at most $h_2(p)+p\bits3$, so the low-noise interval includes $p=0.189$. Binary
dephasing allows every $p<1/2$. Applying the local simulation above at both ports gives
exponentially small change of the honest logical law.

\section*{Reproducibility and attribution}
The accompanying \texttt{verify.py} runs 22 groups of finite checks. They include exact
line and conditional laws, block indices, code moments, polynomial coefficients, all 625
support patterns in a four-index ordered example and rational rate enclosures. The matrix
diagnostics also use 95-digit decimal arithmetic. The illustrative tape bound assumes
$L_0\le16$. The logarithmic degrees use assumed growth orders and the tensor scaling uses
qubit traces. Finite probability grids test overlap inequalities. General sharpness,
operator estimates, uniform security and normal limits rest on the proofs.

The authors adapted the arguments identified in \secname{sec:intro} from their companion
works~\cite{zen:25858541} and~\cite{zen:25858854} (reproducing the spectral comparison
and specializing the calibration from \cite{zen:25858854}) under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. All proofs are supplied
in the forms used here.

\section*{AI Disclosure}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.


\begin{thebibliography}{99}

\bibitem{zen:25858541}
Q.~Peng and P.~Wu. \newblock Parallel device-independent quantum key distribution and net
randomness expansion with public questions in the commuting-operator model. \newblock
Zenodo, v2.1.0, January 1, 2027.
\href{https://doi.org/10.5281/zenodo.25858541}{10.5281/zenodo.25858541} (concept DOI
\href{https://doi.org/10.5281/zenodo.25855272}{10.5281/zenodo.25855272}).

\bibitem{zen:25858854}
Q.~Peng and P.~Wu. \newblock Sequential device-independent key distribution and randomness
expansion in the commuting-operator model. \newblock Zenodo, v1.3.0, December 31, 2026
(revised January 1, 2027), Q6 and Q14--Q16.
\href{https://doi.org/10.5281/zenodo.25858854}{10.5281/zenodo.25858854} (concept DOI
\href{https://doi.org/10.5281/zenodo.25841966}{10.5281/zenodo.25841966}).

\bibitem{CHSH}
J.~F. Clauser, M.~A. Horne, A.~Shimony and R.~A. Holt. \newblock
\href{https://doi.org/10.1103/PhysRevLett.23.880}{Proposed experiment to test local
hidden-variable theories}. \newblock \emph{Physical Review Letters} \textbf{23} (1969),
880--884.

\bibitem{Mermin}
N.~D. Mermin. \newblock \href{https://doi.org/10.1103/PhysRevLett.65.3373}{Simple unified
form for the major no-hidden-variables theorems}. \newblock \emph{Physical Review Letters}
\textbf{65} (1990), 3373--3376.

\bibitem{Peres}
A.~Peres. \newblock \href{https://doi.org/10.1016/0375-9601(90)90172-K}{Incompatible
results of quantum measurements}. \newblock \emph{Physics Letters A} \textbf{151} (1990),
107--108.

\bibitem{Pironio}
S.~Pironio, A.~Ac\'in, N.~Brunner, N.~Gisin, S.~Massar and V.~Scarani. \newblock
\href{https://doi.org/10.1088/1367-2630/11/4/045021}{Device-independent quantum key
distribution secure against collective attacks}. \newblock \emph{New Journal of Physics}
\textbf{11} (2009), 045021.

\bibitem{VV}
U.~Vazirani and T.~Vidick. \newblock
\href{https://doi.org/10.1103/PhysRevLett.113.140501}{Fully device-independent quantum key
distribution}. \newblock \emph{Physical Review Letters} \textbf{113} (2014), 140501.

\bibitem{DFR}
F.~Dupuis, O.~Fawzi and R.~Renner. \newblock
\href{https://doi.org/10.1007/s00220-020-03839-5}{Entropy accumulation}. \newblock
\emph{Communications in Mathematical Physics} \textbf{379} (2020), 867--913.

\bibitem{MS}
C.~A. Miller and Y.~Shi. \newblock \href{https://doi.org/10.1145/2885493}{Robust Protocols
for Securely Expanding Randomness and Distributing Keys Using Untrusted Quantum Devices}.
\newblock \emph{Journal of the ACM} \textbf{63} (2016), article 33.

\bibitem{AFR}
R.~Arnon-Friedman, R.~Renner and T.~Vidick. \newblock
\href{https://doi.org/10.1137/18M1174726}{Simple and Tight Device-Independent Security
Proofs}. \newblock \emph{SIAM Journal on Computing} \textbf{48} (2019), 181--225.
\href{https://arxiv.org/abs/1607.01797v3}{arXiv:1607.01797v3}.

\bibitem{JMS}
R.~Jain, C.~A. Miller and Y.~Shi. \newblock
\href{https://doi.org/10.1109/TIT.2020.2986740}{Parallel device-independent quantum key
distribution}. \newblock \emph{IEEE Transactions on Information Theory} \textbf{66}
(2020), 5567--5584.

\bibitem{Vidick}
T.~Vidick. \newblock Parallel DIQKD from parallel repetition. \newblock
\href{https://arxiv.org/abs/1703.08508v1}{arXiv:1703.08508v1}, March 24, 2017.

\bibitem{KT}
S.~Kundu and E.~Y.-Z. Tan. \newblock
\href{https://doi.org/10.22331/q-2023-07-06-1047}{Composably secure device-independent
encryption with certified deletion}. \newblock \emph{Quantum} \textbf{7} (2023), 1047.
\href{https://arxiv.org/abs/2011.12704v3}{arXiv:2011.12704v3}.

\bibitem{JK}
R.~Jain and S.~Kundu. \newblock \href{https://doi.org/10.1137/23M1549353}{A Direct Product
Theorem for Quantum Communication Complexity with Applications to Device-Independent
Cryptography}. \newblock \emph{SIAM Journal on Computing} \textbf{54} (2025), 964--1020.

\bibitem{Goel}
Dave Goel. \newblock Cubic Threshold Concentration Breaks the Fifth-Power Barrier in
Commuting-Operator Parallel Repetition. \newblock Zenodo preprint, v1.16, December 16,
2026. \href{https://doi.org/10.5281/zenodo.25314933}{10.5281/zenodo.25314933}. \newblock
\href{https://hexagonmath.org/2612.03250v2}{hexagon:2612.03250v2}.

\bibitem{MD}
A.~Marwah and F.~Dupuis. \newblock Security proof for parallel DIQKD. \newblock
\href{https://arxiv.org/abs/2507.03991v1}{arXiv:2507.03991v1}, July 5, 2025.

\bibitem{Koss}
G.~Ko\ss mann, R.~Schwonnek, P.-C. Liu and H.-C. Cheng. \newblock Device-independent
Quantum Key Distribution in the commuting operator framework. \newblock
\href{https://arxiv.org/abs/2607.03579v1}{arXiv:2607.03579v1}, July 3, 2026.

\bibitem{SR}
M.~Sandfuchs and R.~Renner. \newblock Device-independent quantum key distribution secure
against memory effects. \newblock
\href{https://arxiv.org/abs/2612.45487v1}{arXiv:2612.45487v1}, December 28, 2026.

\bibitem{CN}
M.~Coudron and A.~Natarajan. \newblock The Parallel-Repeated Magic Square Game is Rigid.
\newblock \href{https://arxiv.org/abs/1609.06306v1}{arXiv:1609.06306v1}, September 20,
2016.

\bibitem{Zhen}
Y.-Z. Zhen, Y.~Mao, Y.-Z. Zhang, F.~Xu and B.~C. Sanders. \newblock
\href{https://doi.org/10.1103/PhysRevLett.131.080801}{Device-Independent Quantum Key
Distribution Based on the Mermin-Peres Magic Square Game}. \newblock \emph{Physical Review
Letters} \textbf{131} (2023), 080801.

\bibitem{CM}
E.~Cervero-Mart\'in and M.~Tomamichel. \newblock
\href{https://doi.org/10.22331/q-2025-03-05-1652}{Device independent security of quantum
key distribution from monogamy-of-entanglement games}. \newblock \emph{Quantum} \textbf{9}
(2025), 1652.

\bibitem{KPS}
S.-J. Kim, V.~I. Paulsen and C.~Schafhauser. \newblock
\href{https://doi.org/10.1063/1.4996867}{A synchronous game for binary constraint
systems}. \newblock \emph{Journal of Mathematical Physics} \textbf{59} (2018), 032201.
\href{https://arxiv.org/abs/1707.01016v1}{arXiv:1707.01016v1}.

\bibitem{MW}
U.~Maurer and S.~Wolf. \newblock \href{https://doi.org/10.1109/18.748999}{Unconditionally
secure key agreement and the intrinsic conditional information}. \newblock \emph{IEEE
Transactions on Information Theory} \textbf{45} (1999), 499--514.

\bibitem{Farkas}
M.~Farkas, M.~Balanz\'o-Juand\'o, K.~{\L}ukanowski, J.~Ko{\l}ody\'nski and A.~Ac\'in.
\newblock \href{https://doi.org/10.1103/PhysRevLett.127.050503}{Bell nonlocality is not
sufficient for the security of standard device-independent quantum key distribution
protocols}. \newblock \emph{Physical Review Letters} \textbf{127} (2021), 050503.

\bibitem{Lukanowski}
K.~{\L}ukanowski, M.~Balanz\'o-Juand\'o, M.~Farkas, A.~Ac\'in and J.~Ko{\l}ody\'nski.
\newblock \href{https://doi.org/10.22331/q-2023-12-06-1199}{Upper bounds on key rates in
device-independent quantum key distribution based on convex-combination attacks}.
\newblock \emph{Quantum} \textbf{7} (2023), 1199.
\href{https://arxiv.org/abs/2206.06245}{arXiv:2206.06245}.

\bibitem{WBC}
L.~Wooltorton, P.~Brown and R.~Colbeck. \newblock
\href{https://doi.org/10.1103/PhysRevLett.132.210802}{Device-Independent Quantum Key
Distribution with Arbitrarily Small Nonlocality}. \newblock \emph{Physical Review Letters}
\textbf{132} (2024), 210802.
\href{https://arxiv.org/abs/2309.09650v3}{arXiv:2309.09650v3}.

\bibitem{TW}
H.~Tyagi and S.~Watanabe. \newblock
\href{https://doi.org/10.1109/TIT.2015.2457926}{Converses For Secret Key Agreement and
Secure Computing}. \newblock \emph{IEEE Transactions on Information Theory} \textbf{61}
(2015), 4809--4827.

\bibitem{HTW}
M.~Hayashi, H.~Tyagi and S.~Watanabe. \newblock
\href{https://doi.org/10.1109/TIT.2016.2567440}{Secret Key Agreement: General Capacity and
Second-Order Asymptotics}. \newblock \emph{IEEE Transactions on Information Theory}
\textbf{62} (2016), 3796--3810.
\href{https://arxiv.org/abs/1411.0735v3}{arXiv:1411.0735v3}.

\bibitem{Khatri}
S.~Khatri, E.~Kaur, S.~Guha and M.~M. Wilde. \newblock Second-order coding rates for key
distillation in quantum key distribution. \newblock
\href{https://arxiv.org/abs/1910.03883v2}{arXiv:1910.03883v2}, July 26, 2021.

\bibitem{SGC}
Y.-C. Shen, L.~Gao and H.-C. Cheng. \newblock
\href{https://doi.org/10.1109/TIT.2024.3351963}{Optimal Second-Order Rates for Quantum
Soft Covering and Privacy Amplification}. \newblock \emph{IEEE Transactions on Information
Theory} \textbf{70} (2024), 5077--5091.

\bibitem{RT}
B.~Regula and M.~Tomamichel. \newblock Rethinking quantum smooth entropies: Tight one-shot
analysis of quantum privacy amplification. \newblock
\href{https://arxiv.org/abs/2603.04493v5}{arXiv:2603.04493v5}, December 2, 2026.

\bibitem{BFS}
M.~Berta, F.~Furrer and V.~B. Scholz. \newblock
\href{https://doi.org/10.1063/1.4936405}{The smooth entropy formalism for von Neumann
algebras}. \newblock \emph{Journal of Mathematical Physics} \textbf{57} (2016), 015213.
\href{https://arxiv.org/abs/1107.5460v3}{arXiv:1107.5460v3}.

\bibitem{Trevisan}
L.~Trevisan. \newblock \href{https://doi.org/10.1145/502090.502099}{Extractors and
pseudorandom generators}. \newblock \emph{Journal of the ACM} \textbf{48} (2001),
860--879.

\bibitem{DPVR}
A.~De, C.~Portmann, T.~Vidick and R.~Renner. \newblock
\href{https://doi.org/10.1137/100813683}{Trevisan's extractor in the presence of quantum
side information}. \newblock \emph{SIAM Journal on Computing} \textbf{41} (2012),
915--940.

\bibitem{RRV}
R.~Raz, O.~Reingold and S.~Vadhan. \newblock
\href{https://doi.org/10.1006/jcss.2002.1824}{Extracting all the Randomness and Reducing
the Error in Trevisan's Extractors}. \newblock \emph{Journal of Computer and System
Sciences} \textbf{65} (2002), 97--128.

\bibitem{TSSR}
M.~Tomamichel, C.~Schaffner, A.~Smith and R.~Renner. \newblock
\href{https://doi.org/10.1109/TIT.2011.2158473}{Leftover Hashing Against Quantum Side
Information}. \newblock \emph{IEEE Transactions on Information Theory} \textbf{57} (2011),
5524--5535. \href{https://arxiv.org/abs/1002.2436v1}{arXiv:1002.2436v1}.

\bibitem{Araki}
H.~Araki. \newblock \href{https://doi.org/10.2977/prims/1195191148}{Relative entropy of
states of von Neumann algebras}. \newblock \emph{Publications of the Research Institute
for Mathematical Sciences} \textbf{11} (1975/76), 809--833.

\bibitem{ArakiII}
H.~Araki. \newblock \href{https://doi.org/10.2977/prims/1195190105}{Relative entropy for
states of von Neumann algebras II}. \newblock \emph{Publications of the Research Institute
for Mathematical Sciences} \textbf{13} (1977), 173--192.

\bibitem{Uhlmann}
A.~Uhlmann. \newblock \href{https://doi.org/10.1007/BF01609834}{Relative entropy and the
Wigner--Yanase--Dyson--Lieb concavity in an interpolation theory}. \newblock
\emph{Communications in Mathematical Physics} \textbf{54} (1977), 21--32.

\bibitem{Donald}
M.~J. Donald. \newblock \href{https://doi.org/10.1007/BF01212339}{On the relative
entropy}. \newblock \emph{Communications in Mathematical Physics} \textbf{105} (1986),
13--34.

\bibitem{OP}
M.~Ohya and D.~Petz. \newblock
\href{https://link.springer.com/book/9783540208068}{\emph{Quantum Entropy and Its Use}}.
\newblock Springer, Berlin, 1993, paperback 2004.

\bibitem{Hiai}
F.~Hiai. Quantum $f$-divergences in von Neumann algebras. I. Standard $f$-divergences.
\newblock \href{https://arxiv.org/abs/1805.02050}{arXiv:1805.02050}, Proposition~2.3 and
Theorem~4.1.

\bibitem{HiaiVN}
F.~Hiai. \emph{Concise lectures on selected topics of von Neumann algebras}. \newblock
\href{https://arxiv.org/abs/2004.02383}{arXiv:2004.02383}, Propositions~9.6(3) and~12.11.

\bibitem{Takesaki}
M.~Takesaki. \newblock \href{https://doi.org/10.1007/BFb0065832}{\emph{Tomita's Theory of
Modular Hilbert Algebras and its Applications}}. \newblock Lecture Notes in Mathematics
128, Springer, 1970.

\bibitem{Hoeffding}
W.~Hoeffding. \newblock \href{https://doi.org/10.1080/01621459.1963.10500830}{Probability
inequalities for sums of bounded random variables}. \newblock \emph{Journal of the
American Statistical Association} \textbf{58} (1963), 13--30.

\bibitem{Quintino}
M.~T. Quintino, M.~Ara\'ujo, D.~Cavalcanti, M.~F. Santos and M.~T. Cunha. \newblock
\href{https://doi.org/10.1088/1751-8113/45/21/215308}{Maximal violations and efficiency
requirements for Bell tests with photodetection and homodyne measurements}. \newblock
\emph{Journal of Physics A: Mathematical and Theoretical} \textbf{45} (2012), 215308.
\href{https://arxiv.org/abs/1106.2486v3}{arXiv:1106.2486v3}.

\bibitem{Gottesman}
D.~Gottesman. \newblock \emph{Stabilizer Codes and Quantum Error Correction}. \newblock
Ph.D. thesis, California Institute of Technology, 1997. \newblock
\href{https://arxiv.org/abs/quant-ph/9705052}{arXiv:quant-ph/9705052}.

\end{thebibliography}
\end{document}